\documentclass[11pt,reqno]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,enumitem,xcolor,booktabs}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype,tabularx,tikz,fancyhdr}
\definecolor{deepteal}{RGB}{4,85,84}
\colorlet{softink}{black!70}
\usepackage[colorlinks=true,linkcolor=teal!55!black,urlcolor=teal!55!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An upper bound for diagonal two-colour Ramsey numbers of triples},pdfsubject={AI-generated and checked preprint, 13 December 2026.},
pdfauthor={Codex (GPT-6.3 Astra Persistent). Ryan Alweiss (submitting contributor)},
pdfcreator={Codex (GPT-6.3 Astra Persistent) with LaTeX}}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev]{cleveref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\kl}{\operatorname{D}}
\newcommand{\tc}{\operatorname{TC}}
\newcommand{\ve}{\varnothing}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\Pcal}{\mathcal P}

\newcommand{\Gcal}{\mathcal G}

\newcommand{\Vcal}{\mathcal V}
\newcommand{\Xcal}{\mathcal X}
\newcommand{\sse}{\subseteq}
\title{An upper bound for diagonal two-colour Ramsey numbers of triples}
\author{Ryan Alweiss \textit{(submitting contributor)}}
\date{13 December 2026}
\begin{document}
\thispagestyle{plain}
\begingroup
\centering
\vspace*{-24pt}
{\Large\bfseries An upper bound for diagonal two-colour\\[3pt]
Ramsey numbers of triples\par}
\vspace{8pt}
{\normalsize Ryan Alweiss \textit{(submitting contributor)}\par}
\vspace{3pt}
{\small 100\% AI-generated with internal checks by Codex (GPT-6.3 Astra Persistent)\enspace\textperiodcentered\enspace
Preprint\enspace\textperiodcentered\enspace 13 December 2026\par}
\endgroup
\begin{abstract}
We present a proposed proof that $\log\log r_3(n,n)\le C(\log n)^3$ for an absolute $C$. This gives a negative answer to the question of a double exponential lower bound with a positive power of $n$ in the top exponent. Our main lemma splits graphs of pairs into classes where one can extend red cliques and classes where red cliques are rare, with a small set of pairs left over. The estimates hold under changes of the sampling laws and allow weights on pairs to pass from one split to another. We prove the lemma by counting products of nonnegative weights under one-sided tests and using an entropy minimization on overlapping sets of variables.
\end{abstract}

\section{A refinement of pair classes}\label{sec:intro}

Write $r_3(n,n)$ for the least $N$ for which every red/blue colouring of
$\binom{[N]}3$ has a monochromatic set of size $n$. All logarithms in the proof are natural unless a base is displayed.
Erd\H{o}s, Hajnal and Rado~\cite[p.~140, after (16.4)]{EHR}
asked whether the diagonal two-colour triple Ramsey number admits
a double-exponential lower bound. The power-in-the-exponent
formulation is recorded in \cite[Conjecture~2.6]{CFS};
see also the problem index~\cite{Bloom564}. This manuscript presents
an AI-generated proposed argument. The deduction rests on the
uniform Splitting Lemma below; the argument has not been independently
verified by a mathematician or checked by a proof assistant.

\begin{theorem}\label{th:main}
For an absolute $C$ and all sufficiently large $n$,
\[
 \log\log r_3(n,n)\le C(\log n)^3 .
\]
\end{theorem}
For any fixed $c>0$ the logarithm taken twice of $2^{2^{n^c}}$ is $(\log 2)n^c+\log\log 2$. This eventually exceeds the right side of \cref{th:main}. Thus for every fixed $c>0$ we have $r_3(n,n)<2^{2^{n^c}}$ for all sufficiently large $n$.

We give the main lemma and the complete deduction of the theorem from it. The remainder of the proof establishes the lemma. We will use two trees. One is the refinement of pair classes used in this deduction. The other, introduced in \cref{sec:assembly}, keeps separate copies of probability laws in the proof of a single split.

\subsection{A uniform splitting lemma}
A pair class $E$ is a simple graph on the vertices of the colouring. A red $E$-clique is a list of distinct vertices having all its pairs in $E$ and all its triples red. This includes the vacuous triple condition on two vertices. We use the same terminology for sets, and similarly for blue. Probabilities on vertices need not be uniform. Graph events for an ordered pair require distinct entries, and domination of measures includes the assertion on supports.

During the argument we will use lists of vertices with a product of pair weights in the measure. For two laws $\sigma,\tau$ we will have a family $\mathcal W_u(\sigma,\tau)$ of nonnegative functions of a pair with those laws as bases. The parameter $u\ge1$ controls which weights can be used. The families are increasing in $u$ and contain the constant 1. On a list with laws $\lambda_1,\ldots,\lambda_k$, a product of pair weights at $u$ means
\begin{equation}\label{eq:productweights}
 \prod_{1\le i<j\le k} w_{ij}(x_i,x_j),\qquad
 w_{ij}\in\mathcal W_u(\lambda_i,\lambda_j).
\end{equation}
We use such products as densities without normalizing. We can require weights just on specified pairs, using 1 elsewhere. The lemma needs only the existence of the families. We construct them in \cref{sec:weights}.

\begin{lemma}[Splitting]\label{lem:split}
Suppose $N\ge n\ge3$ and the colouring on $[N]$ has no blue $n$-set. Take integers $q\ge1,\ t\ge(100nq)^{10}$ and numbers $d_*,H_*,R_*\ge1$. There is a choice of the families $\mathcal W_u$ as above, common to all the following splits. All weights are bounded above by $e^{\Lambda_*}$. With an absolute constant $C$ we use
\begin{align}
 \Lambda_*&=(100+t+d_*)^C,\qquad B_{\rm ext}(d)=n^C d+t^C,\label{eq:Bext}\\
 B_{\rm law}(R)&=R\big(100+t+d_*+H_*+\log(2+R_*)\big)^C .
 \label{eq:Blaw}
\end{align}
For each split, take a list of at most $q$ pair classes and an integer $2\le a\le n$. Take a probability $\pi$ on $[N]$ and $1\le d\le d_*$, $1\le R\le R_*$.

There is a probability $\mu$ on $[N]$ and a partition of each $E$ into a set of active pairs and at most $n$ children, each designated as extension or sparse. Empty parts are allowed. For each extension child there are $a$ probabilities $\rho_1,\ldots,\rho_a$ on $[N]$. Call a law $\lambda$ admissible if $\lambda\le e^R\mu$. We have the following.
\begin{enumerate}[label=(\roman*)]
\item The law $\mu$ and all the $\rho_i$ are bounded above by $e^{B_{\rm law}(R)}\pi$.
\item For every admissible $\lambda$, the active pairs of each $E$ have $\lambda^{\otimes 2}$-probability at most $(100t)^{-100}$.
\item For each sparse child $E'$ of $E$, take any list of admissible laws $\lambda_1,\ldots,\lambda_a$ and any product $W$ of pair weights on this list at $d$. Then
\[
 \int  \one_{\{x\ \mathrm{is\ a\ red}\ E'\text{-clique}\}}W(x)\,
                         d\Big(\bigotimes_{j=1}^a\lambda_j\Big)(x)\le e^{-d}.
\]
\item For each extension child $E'$ of $E$, take any list of admissible laws $\lambda_1,\ldots,\lambda_a$. There is a product $W(x,z)$ of pair weights at $B_{\rm ext}(d)$ on the list
\[
 \lambda_1,\ldots,\lambda_a,\rho_1,\ldots,\rho_a ,
\]
using only pairs with at least one of the $a$ new positions. Draw the $x_j$ independently with laws $\lambda_j$. Except on an event of probability at most $e^{-H_*}$ the following implication holds. If $x$ is a red $E'$-clique then
\[
 \int \one_{\{(x,z)\ \mathrm{is\ a\ red}\ E\text{-clique}\}}
                     W(x,z)\,d\Big(\bigotimes_{i=1}^a\rho_i\Big)(z)
       \ge e^{-B_{\rm ext}(d)} .
\]
\end{enumerate}
\end{lemma}

All the $\rho_i$ are specified at the split. The weights in (iv) can depend on the list of laws. The exceptional probability in (iv) is measured before conditioning on a red clique, using the independent laws. The purpose of the weights is to have a cost $B_{\rm ext}(d)$ that is linear in $1+d$, even when the logarithms of the weights can be much larger. The other cost $B_{\rm law}(R)$ grows only linearly in $R$ at fixed $R_*$.

\subsection{The refinement schedule}

It suffices to prove the theorem for powers of two. Indeed we can
increase $n$ to the next power of two, at most $2n$, and use
monotonicity. Fix $n=2^{p+1}$ with $p\ge1$, and assume the colouring
on $N$ vertices has neither a red nor a blue $n$-set.
Start at depth 0 with the class of all pairs. At step $i$ split all
the classes at depth $i-1$ to produce the classes at depth $i$.
Use the following sizes and parameters.
\begin{equation}\label{eq:schedule}
 a_i=n/2^i\quad(0\le i\le p),\qquad
 q=\sum_{i=0}^p n^i,\qquad t=(100nq)^{10}.
\end{equation}
In step $i$ use $a=a_i$. We want red cliques of size $a_i$
to be rare in \emph{every} class reached at depth $i$. In sparse
children this is immediate. In extension children the reason is
that a clique of size $a_i$ can be extended to one of size
$2a_i=a_{i-1}$ in the parent. After $p$ steps, the cliques we are
testing are just pairs. Since each class has at most $n$ children,
$q$ bounds the total number of classes at all depths.

Use the absolute constants of \cref{lem:split}. Starting with
$d_p=100\log(100t)$, let
\begin{equation}\label{eq:drec}
 d_{i-1}=d_i+B_{\rm ext}(d_i)+\log 2\quad (1\le i\le p),\qquad
 d_*=d_0,\qquad H_*=t^2\Lambda_*+d_*+\log 2 .
\end{equation}
Thus
\[
 \log(100+t+d_*+H_*)=O(\log t+p\log n)
\]
because $t^C+1+d_{i-1}\le(3+n^C)(t^C+1+d_i)$ and $\Lambda_*$ is polynomial
in $t+d_*$. Put
\[
 V=(100+t+d_*+H_*)^{C_2},\qquad
 R_i=V^{2(p-i)}\quad(0\le i\le p),\qquad R_*=R_0 .
\]
For a sufficiently large absolute $C_2$ we have
$B_{\rm law}(R_i)\le V R_i$ for all $i$, since
$\log(2+R_*)\le 2+2p\log V$ and $p\le t$.
Use the common families of weights supplied by the lemma.

Start with $\mu_0$ uniform on $[N]$. In step $i$ apply the lemma
with input law $\pi=\mu_{i-1}$, $d=d_i$ and $R=R_i$.
Denote the resulting law by $\mu_i$. With no classes to split
use $\mu_i=\mu_{i-1}$. Call $\lambda$ admissible at depth $i$
if $\lambda\le e^{R_i}\mu_i$. For $i\ge1$ such a law, as well as
every extension law $\rho_j$ from step $i$, is admissible at depth
$i-1$. Indeed, by (i) the log density against $\mu_{i-1}$ is at most
\[
 R_i+B_{\rm law}(R_i)\le (1+V)R_i\le R_{i-1}.
\]

\subsection{Induction on the depth}\label{sec:terminal}
For a class $E$ at depth $i$, take \emph{any} list of $a_i$ laws
admissible at that depth, with product measure $\lambda$, and any
product $W$ of pair weights on this list at $d_i$. We claim that
\begin{equation}\label{eq:rare}
 \int \one_{\{x\ \mathrm{is\ a\ red}\ E\text{-clique}\}}
                  W(x)\,d\lambda(x)\le e^{-d_i}.
\end{equation}
At depth 0 this follows from the absence of a red $n$-set. At depth
$i\ge1$ a sparse child satisfies the claim by (iii).

For an extension child $E'$ of $E$, write $a=a_i$. Apply (iv) to
the given list for $E'$, obtaining weights $W_1(x,z)$ for the added
positions with base $\rho=\bigotimes_{j=1}^a\rho_j$. The concatenated
list has $2a=a_{i-1}$ entries, all admissible at depth $i-1$, and
$W(x)W_1(x,z)$ is a product of weights at $d_{i-1}$ by
\eqref{eq:drec} and monotonicity. Apply \eqref{eq:rare} to the
parent with this product.

On the nonexceptional red $E'$-cliques, (iv)
gives an integral of at least $e^{-B_{\rm ext}(d_i)}$ in $\rho$
for a red $E$-clique. Multiply by $W(x)$ and integrate.
The parent bound controls the resulting double integral, since
we may drop the restriction on $x$ to nonexceptional child cliques
for an upper bound. The exception in (iv) costs at most
$e^{t^2\Lambda_*-H_*}$ after including $W$. Hence the left side of
\eqref{eq:rare} for the child is at most
\[
 e^{B_{\rm ext}(d_i)-d_{i-1}}+e^{t^2\Lambda_*-H_*}\le e^{-d_i},
\]
proving the induction.

Draw two vertices independently from $\mu_p$. This law is
admissible at every depth. In any class at depth $p$, every pair
in the class is a red clique of size two. Applying \eqref{eq:rare}
with the unit weight shows that the probability of this class is
at most $e^{-d_p}$. Each distinct pair is either active
at some split or in a class at depth $p$. Thus by (ii) the probability
of being distinct is at most
\[
 q\big((100t)^{-100}+e^{-d_p}\big)<1/10 .
\]
On the other hand, $\mu_p$ has log density against the uniform law
at most $R_0$ by admissibility. Its largest atom is at most $1/10$
as soon as $N\ge10e^{R_0}$, giving a contradiction. We conclude that
$r_3(n,n)\le\lceil10e^{R_0}\rceil$. Since $p=O(\log n)$ and
$\log t=O((\log n)^2)$,
\[
 \log R_0=2p\log V=O(p\log t+p^2\log n)=O((\log n)^3).
\]
This proves \cref{th:main} subject only to \cref{lem:split}.

\subsection{How a class splits}
We turn to the proof of \cref{lem:split}. Its input list of classes, the size $a$ and the input law $\pi$ stay fixed. We describe the construction to explain the roles of the estimates below. Full rules and the proof that they can be carried out are given in \cref{sec:assembly,sec:scales}.
A local problem has several future positions and a number of old
positions. Its conditions are imposed on the old positions with
each future separately. For a one-future test write $Y$ for the
future position being used.
An old role of class $E$ has $a$ individual positions, called tags. Picking one tag from each role of that class together with $Y$ must always give a blue $E$-clique. Hence there can be fewer than $n$ such roles. Old positions and the future are variables with separate reference laws. A role can carry a certificate requiring that its tags form a red $E$-clique admitted by the future. Here admission means that every pair from the tags forms a red triple with $Y$ and every tag is joined to $Y$ in $E$.

A pair of future values $y,z$ is tested against an old tag $i$ by measuring blue triples $(x_i,y,z)$ with two incident weights, one to each future value. For a certified role we can use any tag. For an uncertified one we designate a tag. If every role of the class responds with sufficient blue mass, the pair is active. Many such pairs let us add a role of $a$ old tags. These use the future law and are tested against each of the remaining futures. When a pair is inactive, assign it to a role that failed the test. This defines a child class. For a certified role, the common-neighbourhood estimates allow the attachment of the $a$ tags to an entire red clique in the child. For an uncertified role failure of sparsity gives a large weighted mass of red $a$-cliques of future values. We interchange the functions of the two ends of the incident pair. The same attachment estimate, now using inactivity to obtain admission by the new future, allows us to install a certificate there.

There are two consistency problems. The old positions used in different tests must work together, and a previously stored problem must still be usable when approached with an altered law on the shared pair. We use explicit auxiliary copies of positions, products of pair and triple weights, and a variational quantity that can be transported through an experiment on the pairs. All changes with a substantial cost either increase a bounded discrete count or are offset by a decrease of that variational quantity. The resulting construction takes place on a tree. Its total running time will not enter the estimate on $N$.

\subsection{Structure of the proof}
Here is a guide to the analytic steps. They all concern finite probability spaces. The letters $O,Y$ stand for the tuple of old positions and the future, respectively. In a comparison of several problems we use $X$ for the future of the central one.

\paragraph{From one distribution to many tests.}
The hard conditions on $(O,Y)$ are the requirements on cliques and certain individual pairs. We minimize a function of a probability $Q$ supported on these conditions. From a minimizer we obtain a product measure $\nu$ and weights $K_e$ on pairs and $F_f$ on triples. The measure
\[
                 \nu\prod_e K_e\prod_f F_f
\]
has mass close to one. For example, its projection on any three positions containing at most one future approximates the corresponding marginal of $Q$. The point of the product representation is that it can also be used on different lists of positions, including copies of a position. A copy has its own independently sampled argument in the base measure.

\Cref{sec:counts} proves the underlying count. It needs upper bounds against products of masks on smaller sets of variables, and lower bounds only on individual means. We will use it when the weights have very large upper bounds. For pairs, an odd moment argument gives lower bounds on typical common neighbourhoods. For triples, the corresponding argument uses singular values, repeated independent positions, and two trace estimates in \cref{sec:matrix,sec:triplestar}. We will need a separate error term that preserves the means of the singleton masks. This allows the tolerances for the triple tests to be set before the bounds on the pair weights are known.

\paragraph{The quantity being minimized.}
In \cref{sec:opt} it is useful to count $m$ copies of the future, independent given $O$. We decrease $m$ when making some of those copies old. The energy in \eqref{eq:value} measures how much dependence remains after fitting pair weights. It includes a charge for changing the marginal law of each position and a subtraction for dependence that can be accounted for on individual pairs. The fit uses all positions together, with fields at singletons
and pairs meeting at most one future. At a minimum the futures
are independent given $O$, although their laws may differ. \Cref{sec:inverse} supplies the accuracy needed to convert the minimizing conditions into the upper tests for $K_e,F_f$. In particular the logarithmic upper bound for $F_f$ in \cref{lem:face} depends on the energy bound and can be chosen independently of the pair bounds.

\paragraph{Changing which position is the future.}
To try to install a certificate select one future per block and
compare two problems sharing a pair $XY$. The first has $X$ as its selected future and $Y$ as an old tag. In the second the assignments are reversed. We need the two laws on this pair to be close, and must do this simultaneously for many neighbours of one central problem. \Cref{sec:graph} gives a procedure using only queries on single positions and pairs. In \cref{sec:star} we apply it to the overlapping problems, controlling the cost of changing the pair weights. \Cref{sec:transfer} then constructs comparison laws agreeing exactly on each shared pair, at small increase in the \emph{sum} of energies. The first experiment uses just the old positions at the centre.
The second uses all the positions of the overlapping blocks, with one
selected future per block. Both experiments act on laws carrying
the hard conditions. An entropy inequality for the resulting conditional
laws controls the errors at both stages. The final pair marginals
determine the new prices. We then take copies of the selected future
conditionally on the old positions, using a fit with prescribed old
marginal to estimate the cost. A small penalty for moving away from those pair laws gives a choice between a decrease in one problem and sufficiently good agreement of the new minimizers. We can act on a decrease at any one problem without adopting the other changes.

\paragraph{Changing the number or requirements of the roles.}
In \cref{sec:pressure} a comparison can replace an entire role by copies of one tag. In the absence of a cheaper comparison, a bound on a sum of scores holds for every choice of representatives, simultaneously. It is enough to make comparisons changing at most three roles at a time because each summand involves at most three roles. This permits installation of a certificate in \cref{sec:insert} and addition of a role in \cref{sec:activate}. \Cref{sec:arrival} supplies the reverse problem when an end of a newly created pair is used for the first time. In each operation the previous energy enters the upper bound on the new energy with coefficient one. This permits a polynomial bound on the energy over many operations. To control the cost of an extension more precisely, we bound scores involving two tags of one role by the cost of replacing just that role. When paying for a red clique at insertion, we sample the clique once for all the futures.

\paragraph{Using the estimates together.}
\Cref{sec:block} proves that a failure of the active or sparse bound in \cref{lem:split}, even on one choice of admissible laws and weights, permits a change. The extension estimate also proved there retains pair weights with costs that can be paid in \cref{sec:insert}. \Cref{sec:assembly} describes all changes and proves termination. Finally \cref{sec:scales} chooses parameters satisfying the earlier requirements and proves \cref{lem:split}(i) with the stated dependence on the inputs.

\subsection{Conventions on measures and estimates}\label{sec:notation}
All spaces are finite. We suppress points of zero reference measure. A product base measure has independent coordinates, also when several factors are copies with the same distribution. A mask is a function with values in $[0,1]$. A projection or marginal of a measure $P$ on a set of positions $I$ is denoted $P_I$. We also write $P(f)=\int f\,dP$. We multiply measures by densities and use their ratios on the required supports, with the usual zero conventions. Write $\norm{\cdot}_1$ for total mass of absolute value, including on signed measures. Relative entropy is $\kl(P\Vert R)=\int\log(P/R)\,dP$ for probabilities, infinite if $P\not\ll R$. For a finite unnormalized comparison $R$, the same expression is bounded below by $-\log R(1)$ by Jensen. We use the entropy inequality
\[
 \kl(P\Vert R)\ge \int f\,dP-\log\int e^f\,dR .
\]
We use the elementary chain rule for relative entropy, and Pinsker's inequality $\norm{P-R}_1^2\le2\kl(P\Vert R)$ for probabilities. The latter follows by projecting to the positive set of $P-R$ and using the lower bound 4 on the second derivative in the first argument of binary relative entropy.

Agreement of two finite measures up to a multiplier and additive mass
means the two measure inequalities in opposite directions. In each
inequality the multiplier applies to the measure on the right and
the additive error is a nonnegative measure of at most the specified mass.

A log cap $D$ on a nonnegative function means the upper bound $e^D$.
We denote by $\poly(u_1,\ldots,u_s)$ upper bounds of the form
$C(2+\sum u_i)^C$ for absolute $C$, possibly different at each occurrence.
In uses with a list of length depending on a parameter, the number of entries is also counted. A requirement that a number be sufficiently large polynomially in given data means that some such bound suffices as a lower threshold. Likewise an inverse polynomial tolerance can be attained with reciprocal at most such a bound. We use these conventions for inequalities, never to assert a limit without a bound. We track separately the parameters for the multiplier $1+\delta$ in upper bounds and for the logarithms of additive errors. Products of polynomially many multiplier losses are estimated using $(1+\delta)^k\le e^{k\delta}$. Unless a dependence is explicitly allowed in a scale specification, the polynomial powers are absolute and uniform in all the other data, in particular the sizes of the probability spaces.

We use the following elementary fact about such choices. Suppose a fixed finite list of quantities $u_i\ge 2$ has lower requirements of the form
\[
 u_i\ge \poly\big(U,\ (u_j)_{j<i},\ (\log u_j)_{1\le j\le k}\big)
\]
with $U\ge2$ and the individual polynomials fixed. Then for large $U$ all the $u_i$ can be taken bounded by fixed powers of $U$. Indeed replace each logarithm provisionally by $U$, and take $u_i=U^{c_i}$ in order, with fixed $c_i$ sufficiently large. For all sufficiently large $U$ the provisional bounds hold since $c_i\log U\le U$. Bounded $U$ can be handled by increasing the input to a large constant. We will check the ordering of the requirements that involve whole quantities, including which ones have to be independent of the upper bounds on individual weights.

\subsection{Principal notation}
The following symbols recur across sections. Other letters, particularly numerical bounds in individual proofs, are local to their definitions. Subscripts on a measure denote projections unless they label one of a specified list of laws. We identify a position with its coordinate index, so that, for example, $e\sse O$ for a pair $e$ means that both positions of the pair are old.

\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Symbols}&\textbf{Meaning}\\
\midrule
$E,a$ & A pair class and the role size used when splitting it, given in \eqref{eq:schedule}. In energy estimates $E$ denotes the value of the energy instead.\\
$\mathcal W_u,w$ & A family of pair weights at cost $u$, and one such weight. The definition in \cref{sec:weights} uses a bound on rectangles and a charge on positive entries.\\
$q,t$ & A bound on the number of input classes in \cref{lem:split}, and a common bound on local sizes.\\
$O,Y,m$ & Old positions, a specified future position, and the number of futures. An arm joins an old position to the future.\\
$\pi_v,\Pi$ & A prior at one position and the product of the priors.\\
$Q,\widetilde Q,\nu_v$ & A minimizing law, its independent coordinate refreshment, and the refreshed marginal at $v$. Write $\nu=\bigotimes_v\nu_v$.\\
$W$ & The fitted law for the objective of \cref{sec:opt}.\\
$K_e,F_f,\Gamma_S$ & A pair weight, a triple weight, and the product of the pair weights within $S$ times their base $\nu_S$.\\
$B,H$ & Exponents in the two additive errors in \eqref{eq:fu}. In products of several arms we also use $B$ with arguments to denote their product.\\
$M_e,c_e,L_e$ & A template giving price $c_e\log M_e$ and the upper bound $L_e$ on $\log M_e$.\\
$\beta,g,\alpha_v$ & The weights in the energy and prices, as in \eqref{eq:price} and \eqref{eq:value}.\\
$D,\Lambda,D_F$ & An energy bound and upper bounds on $\log K_e,\log F_f$.\\
$R_X,\xi$ & An allowed log density increase at a specified position and a changed probability law there.\\
$d,H_*,R$ & In \cref{lem:split}, exponents for the sparse test, the exception in the extension test and the admissible laws. In the energy estimates $R$ instead denotes a residual.\\
\bottomrule
\end{tabularx}
\end{center}

\clearpage
\pdfbookmark[1]{Contents}{toc}
\tableofcontents
\clearpage
\section{Products with one-sided upper tests}\label{sec:counts}

Use independent probability measures $\nu_i$ on $s$ positions. When fewer than three are needed one can pad with trivial positions and unit weights. Throughout take $0<\delta<1/10$. On each pair $e=ij$ put a function $0\le K_e\le e^L$, and on each triple $f=ijk$ a function $0\le F_f\le e^D$, where $L,D\ge1$. Functions depend only on the stated variables. For a set $I$ of positions put
\[
 K[I]=\prod_{e\sse I}K_e,\qquad
 P[I]=K[I]\prod_{f\sse I}F_f.
\]
Unspecified weights are 1. Integrals without a displayed base are against the independent laws. The tests, for masks $u_i$ on positions and $v_e$ on pairs, are
\begin{align}
 \int K_{ij}u_i u_j
    &\le (1+\delta)\nu_i(u_i)\nu_j(u_j)+e^{-H}, \label{eq:ku}\\
 \int K[f] F_f \Phi
    &\le (1+\delta)\int K[f]\Phi
      +e^{-B}\prod_{i\in f}\nu_i(u_i)+e^{-H},\qquad
 \Phi=\prod_{i\in f}u_i\prod_{e\sse f}v_e .\label{eq:fu}
\end{align}
We call $H$ the sharp exponent and $B$ the middle exponent. In \eqref{eq:fu} the middle error involves the means of the singleton masks, which include any products of incident pair weights exposed by freezing other positions. In both tests one may use nonnegative bounded weights, by scaling. Each additive error is then multiplied by the product of the suprema of the factors not already charged at their means. Indicator tests suffice by integration over level sets.

\begin{theorem}[Product estimate]\label{th:product}
Suppose \eqref{eq:ku}, \eqref{eq:fu} hold for the included factors, with
\begin{equation}\label{eq:means}
 \int K_e\ge1-\delta,\qquad
 \int K[f]F_f\ge1-\delta .
\end{equation}
There is an absolute $C$ such that for $s\ge3,\ 0<\eps<1/10$ we have
\[
 \left|\int P[[s]]-1\right|\le\eps
\]
provided
\begin{equation}\label{eq:countscales}
 \delta\le(\eps/s)^C,\qquad
 B\ge(sD/\eps)^C,\qquad H\ge(s(D+L)/\eps)^C.
\end{equation}
The conclusion still holds on subsets with any triple factors omitted.
The triple means in \eqref{eq:means} are needed only for the triple factors used.
\end{theorem}

\subsection{Upper estimates and stars of pairs}\label{sec:deletion}

We record precisely how to integrate out nonnegative factors. On $p$ positions we call a product simple if each pair and triple occurs at most once, and each triple in the product has its three host pairs present. Unit factors are allowed. Repeated variables in constructions below mean fresh independent positions of the same type, so distinct occurrences of a function are allowed when their scopes are different. We can delete a triple factor $F_f$ by applying \eqref{eq:fu} after fixing the other variables. Every other triple gives a proper mask on $f$. Every pair intersecting $f$ in just one position gives a singleton weight. Allow also a mask on any retained set of roots provided $f$ has a position outside the roots. In the main term the deletion costs a multiplier $1+\delta$. In the middle error, bound the other triple factors by $e^D$ each and integrate the products of the exposed singleton weights. The integral that remains is bounded by a graph product with the three pairs inside $f$ deleted. For a graph one can delete its pairs one by one by \eqref{eq:ku}, each with multiplier $1+\delta$ and additive error at most $e^{p^2L-H}$. An arbitrary mask on retained roots is allowed when deleting edges having a position off those roots. Thus any graph product has integral at most
\[
 U_p=e^{\delta p^2}\big(1+p^2 e^{p^2 L-H}\big).
\]
The additive cost of one triple deletion is at most
\[
 e^{p^3D-B}U_p+e^{p^3D+p^2L-H}.
\]
Indeed the middle term in \eqref{eq:fu} after scaling is bounded by $e^{p^3 D-B}$ times the product of the three integrals of the crossing pair weights, one integral for each position of $f$. These three integrals can be expanded with independent coordinates, yielding exactly the graph with the three host pairs removed, with any remaining masks dropped. This explains why the large bound on the pair weights enters that cost only through $U_p$.

Consequently for any $R\ge1$ one can make the total additive cost of at most $2p^3$ deletions, triples first, at most $e^{-R}$ by taking
$B\ge\poly(p,D,R)$ and $H\ge\poly(p,D,L,R)$. Graph-only deletions may use parameters depending polynomially on $L$ with no condition on $B$. These bounds include the effect of accumulated multipliers. For example, for $p\ge1$ one can use
\[
 B\ge R+100(p+1)^3(D+1),\qquad
 H\ge R+100(p+1)^3(D+1)+100(p+1)^2(L+1).
\] The main multiplier is at most $(1+\delta)^d$ for $d$ deletions. The proof also permits extra masks meeting each deleted scope properly, provided they separate into singleton masks at each pair deletion. Bounded rescalings of the masks are paid in the errors as in the tests. In particular, upper estimates for the projection to any roots hold against \emph{every} mask of the roots.

Here and later we use a lower estimate for a star of pairs, including stars with repeated leaf types. At a centre with probability $\pi$ let $T_i(w,x_i)$ be nonnegative kernels of log cap $L$ to independent leaves of laws $\nu_i$, satisfying \eqref{eq:ku} with their respective bases. Put
\[
 Z_I(x_I)=\int\prod_{i\in I}T_i(w,x_i)\,d\pi(w).
\]
\begin{lemma}[Pair stars]\label{lem:pair-star}
For any one list $I$ of at most $s$ leaves and $R\ge1$, except on a set of leaf probability at most $e^{-R}$, we have
\[
 Z_I\le1+b,\qquad
 |Z_I-1|\le (10s)^5 b\quad\text{if } Z_{\{i\}}\ge1-b\quad(i\in I).
\]
Here $0<b<1/10$, $\delta\le b/(100s)$ and $H$ can be chosen polynomially large in $s,L,R,1/b$. The same conclusion holds if, for all lists of at most $2s$ leaves including copies, the following inequality holds for every mask $M$ of all listed leaves,
\begin{equation}\label{eq:starmask}
 \int M Z_I\,d\nu_I\le (1+b/2)\nu_I(M)+e^{-H_0},\quad
 H_0\ge \poly(s,L,R,\log(1/b)).
\end{equation}
In \eqref{eq:starmask} a choice $H_0=C(R+s+1)(sL+\log(2s/b))$ with an absolute $C$ suffices.
\end{lemma}
\begin{proof}
The pair tests imply \eqref{eq:starmask} by deletion. Testing the upper tail gives the first assertion with exception at most $2e^{-H_0}/b$. For the other assertion split a list into balanced halves until singletons. At each merge of lists $A,C$ write $A+C$ for their concatenation, using independent copies even when both lists have the same types. Use the larger child tolerance $a\ge b$ and restrict to the two sets on which the corresponding $Z$ is within $a$ of 1. Take the disjoint union of these sets with half of the original measure on each, without renormalization. Attach to a tuple in either set the vector $\prod_{i\in A}T_i-1$ or $\prod_{i\in C}T_i-1$ in $L^2(\pi)$. Its Gram entries are
\[
 Z_{A+C}-Z_A-Z_C+1
\]
and the corresponding expressions on two independent copies of either half. They are at most $3a$ except for the upper exceptions, and everywhere bounded in absolute value by $4e^{2sL}$. The integral of their pointwise $p$th power is nonnegative for every odd $p$, being the squared norm of the integral of the $p$th tensor powers. If $Z_{A+C}<1-10a$ on good halves the entry is below $-8a$. Its exceptional probability is thus at most
\[
 4(3/8)^p + \frac{8e^{-H_0}}{b}\left(\frac{4e^{2sL}}{8b}\right)^p .
\]
Take $p$ odd between $10(R+s+1)$ and $10(R+s+1)+2$ and sum over the fewer than $2s$ nodes. The depth is at most $\lceil\log_2 s\rceil$. This proves the assertion.
\end{proof}

For kernels of degree one in both directions the lemma also gives a signed estimate. If a single multiplier $f$ with $|f|\le1$ depends on the centre and one of the leaves, the marked integral differs from its integral with just that leaf by at most $\poly(s)b$ off a set of probability $e^{-R}$, after a polynomial increase of $H$. For a multiplier on the centre only, start with no leaves. Indeed add leaves one at a time. Apply the upper test to the new leaf against the preceding product times $1\pm f$. For each fixed preceding list and each sign, except on a new leaf set of mass at most $e^{-H+sL}/b$, its integral is at most $(1+\delta)$ times the previous integral plus $b$. The unsigned prefix integrals are all $1\pm(10s)^5 b$ off the exceptions of \cref{lem:pair-star}. Subtract the unsigned terms to bound the signed increment, and sum. We use these observations also with unit kernels for absent pairs. As one consequence, if the graph weights have both degrees 1, the integral of the graph on any fixed root set extended by further positions is within $1\pm\eps$ of its retained graph density in the following sense. Conditional on the roots, integrate the product of all factors meeting the extra positions, with no root-only factors. This integral is $1\pm\eps$ off a set of independent root mass $e^{-R}$ at cost $\delta\le\eps/\poly(s)$ and $H\ge\poly(s,L,R,1/\eps)$. Integrate extra variables successively, applying the star bound to each and paying the other caps on its exceptional set, then use Markov on the resulting error. In particular graph triangles have mean $1\pm\eps$.

\subsection{A matrix estimate}\label{sec:matrix}

For a kernel $W$ on two finite measured spaces write $m(W)$ for
its unnormalized integral. As an operator, $W$ maps the second
$L^2$ space into the first by integration. Let $T(W)$ be the sum of
the cubes of its singular values. For compatible kernels we have
\begin{equation}\label{eq:holder3}
 |\tr(ABC)|\le[T(A)T(B)T(C)]^{1/3}.
\end{equation}
For example, write a real singular value decomposition of $A$
with singular values $\sigma_i$ and left and right vectors $f_i,g_i$.
Bound the trace by $\sum_i\sigma_i\norm{B^*g_i}\norm{Cf_i}$
and use H\"older on these three lists of factors.
To bound $\sum_i\norm{B^*g_i}^3$ by $T(B)$, and likewise for $C$,
we use
\[
 \sum_i\langle Pe_i,e_i\rangle^{3/2}\le\tr(P^{3/2})
\]
for a positive semidefinite $P$ and an orthonormal family. This
follows by scalar convexity in an eigenbasis of $P$.

For $W(\sigma)=\sum_S(\prod_{i\in S}\sigma_i)A_S$ with independent
uniform signs we have
\begin{equation}\label{eq:signcoefficients}
 \E T(W)\ge\tr\Big(\big(\sum_S A_S^*A_S\big)^{3/2}\Big)
 \ge\sum_S T(A_S).
\end{equation}
For the first inequality apply the diagonal bound to $W^*W$ in an
eigenbasis of $\E W^*W=\sum_S A_S^*A_S$ and use Jensen.
For the second stack the $A_S$ vertically as a matrix $A$. The nonzero
eigenvalues of $A^*A$ and $AA^*$ coincide. Apply the diagonal bound
to $AA^*$ in the union of eigenbases of its diagonal blocks $A_S A_S^*$.
If $n$ of the Gram matrices $A_S^*A_S$ coincide with $G$, the middle expression is also
at least $n^{3/2}\tr(G^{3/2})$ by the diagonal bound in an eigenbasis of $G$.

For $W\ge0$ define $W'(x,y,y')=W(x,y)W(x,y')$ with an independent column copy,
and $W''$ similarly with the row doubled. We have
\begin{equation}\label{eq:double}
 T(W)^5\le m(W)^3 T(W') T(W'').
\end{equation}
With the same notation for a singular value decomposition of $W$, put $u_x=(\sigma_i f_i(x))_i$,
$v_y=(\sigma_i g_i(y))_i$ and $D_0(x,y)=\langle u_x,v_y\rangle$.
Let $U,V$ have rows $u_x^{\otimes 2},v_y^{\otimes 2}$.
By Cauchy--Schwarz and \eqref{eq:holder3},
\[
 T(W)^2=\left(\int W D_0\right)^2
 \le m(W)\int W D_0^2\le m(W)[T(W)T(U)T(V)]^{1/3},
\]
since the pointwise square $D_0^2$ is $UV^*$.
Both $UU^*$ and $W'(W')^*$ are the pointwise square of $WW^*$.
Thus $T(U)=T(W')$ and likewise $T(V)=T(W'')$, proving \eqref{eq:double}.

Group any simple product into an outside tuple $z$, row tuple $x$
and column tuple $y$. Put factors on $z$ into its measure $\pi$.
At fixed $z$ put the remaining factors missing $y$ into the row measure
and those missing $x$ into the column measure. The others form $W$.
For products with at most $M$ positions and $M$ factors, with $M$
a positive integer, we claim
\begin{equation}\label{eq:Tav}
 \int T(W)\,d\pi\le e^{3\delta M+\theta}
\end{equation}
at cost $B\ge\poly(M,D,1/\theta)$ and
$H\ge\poly(M,D,L,1/\theta)$ for $0<\theta<1/10$.

Set $a=\theta/(20M^{5/4})$. For every integer size bound $j\ge1$
on both positions and factors we show
\[
 \int m(W)\,d\pi\le e^{\delta j+aj^{5/4}},\qquad
 \int T(W)\,d\pi\le e^{3\delta j+20aj^{5/4}}.
\]
For $j\ge (10(D+L)/a)^4$ both follow by the caps and
$T(W)\le(\int W^2)^{3/2}$, since each measure and the kernel
are bounded in mass or supremum by $e^{j(D+L)}$. For example the
resulting bound for the integrated $T$ is $e^{7j(D+L)}$.
Below this cutoff the first bound follows by deletion with additive
cost $a/2$. In the range $j\ge(2D/a)^4$ first bound the triples by $e^{jD}$
and apply deletion only to the graph. This suffices since
$jD+a/2\le aj^{5/4}$ there. Thus only sizes polynomial in $M,D,1/\theta$
enter the requirement on $B$.

For the second bound descend in $j$.
Doubling either side gives a simple product at size bound $2j$,
as all factors meeting that side use fresh positions in the copy,
with their hosts present. Apply \eqref{eq:double} and H\"older in $z$.
This bounds the logarithm for $T$ by
\[
 \frac35(\delta j+aj^{5/4})+\frac25(6\delta j+20a(2j)^{5/4})
 \le 3\delta j+20aj^{5/4},
\]
since $3+40\cdot2^{5/4}<100$.
Taking $j=M$ proves \eqref{eq:Tav}.

\subsection{Stars of triples}\label{sec:triplestar}
\begin{proof}[Proof of \cref{th:product}]
Set $b=\eps(10s)^{-200}$ and take $\delta\le b/(10^5s^3)$.
Use deletion on at most $s$ positions with additive cost at most $b/10$
and multiplier at most $1+b/10$. For a centre $x$ and a list $I$
of other positions define the leaf measure and the star
\[
 d\mu_I=P[I]\,d\nu_I,\qquad
 S=\int \prod_{i\in I}K_{xi}\prod_{ij\sse I}F_{xij}\,d\nu_x .
\]
Allow any omissions of the triple factors in $S$ and keep
the same leaf factors throughout. For each sublist use just the
leaf factors internal to the sublist. We bound
$E(S)=\int\min(1,|S-1|)\,d\mu_I$ by induction on $t=|I|$.
Always $\mu_I(1)\le1+b/5$.
For $t=1$ or $t=2$ with its triple present, $\int S\,d\mu_I\ge1-\delta$
by \eqref{eq:means} and $\int(S-1)_+\,d\mu_I\le b/2$
by deleting the centre factors against the positive set.
Hence $E(S)\le 2b$. For $t=0$ it is zero.

Split $I$ as evenly as possible into $A,B,C$, using $A=\ve$ for
$t=2$ with the triple absent. Here $B$ also denotes a block locally.
Write $u,v,w$ for the products in $S$ internal to the respective
blocks including the incident pairs, and $G,Q,N$ for the products
of the triples across $AB,AC,BC$ respectively, always including $x$.
Use either row, permuting blocks as necessary,
\[
\begin{array}{ccll}
 q&\text{condition}&p&(V_1,\ldots,V_q)\\
 \hline
 2&N=1&u&(vG,wQ)\\
 3&\text{any}&uvw&(G,Q,N)
\end{array}
\qquad S_J=\int p\prod_{\ell\in J}V_\ell\,d\nu_x
 \quad(J\sse[q]).
\]
Thus $S_{[q]}=S$. Each $S_J$ uses its own leaf list, omitting whole
blocks absent from this expression. In particular for $q=2$ and
proper $J$ it uses at most $4t/5$ leaves. For $q=3$ and proper $J$
it misses a whole cross term. We claim
\begin{equation}\label{eq:meanrec}
 E(S)\le2\cdot10^7\max\bigl(b,\max_{J\subsetneq[q]} E(S_J)\bigr).
\end{equation}

Write $Z=\int p\prod_{\ell}(V_\ell-1)\,d\nu_x$ and
$m_\ell=(S_\ve+S_{\{\ell\}})/2$.
Take $h$ the least even integer at least $s^3D+\log(1/b)+2$.
For $b\le\alpha\le10^{-6}$ put $r=\lceil h/\alpha\rceil$,
$k=h+qr$, $M=100s^3 k$.
With $d\rho_I=K[I]\,d\nu_I$, we prove
\begin{equation}\label{eq:svtrace}
 \int (Z/2^q)^h\prod_\ell m_\ell^r\,d\rho_I
 \le e^{3\delta M+b}\binom{h+r}{h}^{-1}.
\end{equation}
Take $X=(x_i)_{i=1}^k$ independent and partition its indices into
a common set $H_0$ of size $h$ and $q$ private sets $H_\ell$ of
size $r$. Put
\[
 U_\ell=\prod_{i\in H_0}\frac{V_\ell(x_i)-1}2
 \prod_{i\in H_\ell}\frac{V_\ell(x_i)+1}2 ,
\]
suppressing leaf arguments. Write $K_{AB}$ for all pairs across
$AB$ multiplied together, and similarly for the other blocks.
The left side of \eqref{eq:svtrace} is the integrated trace around
a triangle with the following measures and kernels.
\begin{itemize}
\item For $q=2$, condition on $A$ with measure $\rho_A$. The
vertices $X,B,C$ have measures $\bigotimes_i(u(x_i,A)d\nu_x(x_i))$,
$K_{AB}\,d\rho_B$, $K_{AC}\,d\rho_C$.
The edges $XB,XC,BC$ carry $U_1,U_2,K_{BC}$.
\item For $q=3$, condition on $X$ with law $\nu_x^{\otimes k}$.
The vertices $A,B,C$ have measures $d\rho_A\prod_i u(x_i,A)$
and its versions with $v,w$. The edges $AB,AC,BC$ carry
$K_{AB}U_1,K_{AC}U_2,K_{BC}U_3$.
\end{itemize}
Indeed each common index gives $Z/2^q$ and each private one
gives its $m_\ell$.

In any one marked kernel replace each factor of $U_\ell$ by
$V_\ell(x_i)$ or $1$ according to an independent uniform sign.
Every choice has integrated $T$ at most $e^{3\delta M+b}$ by
\eqref{eq:Tav}, as does the unmarked kernel for $q=2$.
The exterior and two vertex measures together with the entry give
a simple product. Choosing 1 omits just triples for $q=3$,
and for $q=2$ also omits pairs from $x_i$ to the corresponding
block together with every triple using them.

Encoding $V_\ell(x_i)$ by $+1$, the desired kernel is the sign coefficient on $H_0$.
All $n=\binom{h+r}h$ coefficients of order $h$ have equal integrated
$T$ by permutation of $X$, giving a gain $n^{-1}$ by
\eqref{eq:signcoefficients}. For $q=2$, take $X$ as row space.
The same permutations give identical Gram matrices on the column
space at each $A$,
improving the gain to $n^{-3/2}$. Thus each marked kernel gains
$n^{-3/q}$, proving \eqref{eq:svtrace} by \eqref{eq:holder3} and
H\"older in the exterior variable.

Put $C_*=10^6$. Where $|S_J-1|\le\alpha$ for all proper $J$ but
$|S-1|>C_*\alpha$, expansion gives $|Z|>(C_*-7)\alpha$ and
$m_\ell\ge1-\alpha$. Since $d\mu_I\le e^{s^3D}d\rho_I$,
$3\delta M+b\le h$, $(1-\alpha)^{-qr}\le e^{7h}$ and
$\binom{h+r}h\ge\alpha^{-h}$, \eqref{eq:svtrace} bounds the
$\mu_I$-mass of this event by
$(8e^9/(C_*-7))^h\le b$. Evenness of $h$ ensures positivity.
For each proper $J$ the $\mu_I$-mass of its failure is at most
twice the mass under its own leaf measure plus $b$, by deletion.
Integrate this union bound in $\alpha$ from $b$ to $1/C_*$.
The identity $E(S)=\int_0^1\mu_I\{|S-1|>u\}\,du$ gives
\[
 E(S)\le2C_*b+8b+2C_*\sum_{J\subsetneq[q]}E(S_J),
\]
which proves \eqref{eq:meanrec}.

Use $q=2$ for a missing cross term and $q=3$ otherwise.
After a $q=3$ step keep the same partition and permute the blocks
to use $q=2$ at each proper substar. Every two steps therefore reduce
the leaf count by a factor at most $4/5$,
and a two-leaf star missing its triple needs just the $q=2$ step.
Thus $E(S)\le 2b(2\cdot10^7)^{3+2\log_{5/4}s}
\le(10s)^{190}b$.
Eliminating the centre costs at most $E(S)$ for a lower bound
since $S\ge1-\min(1,|S-1|)$. Sum over at most $s$ eliminations
and use deletion for the upper bound.
All applications of \eqref{eq:Tav} have $M\le\poly(s,D,1/b)$
and $\theta=b$, exactly within \eqref{eq:countscales}.
\end{proof}

\subsection{Attaching a tuple to many leaves}\label{sec:packet}

We next need a conclusion with a very small exceptional probability
in the independent leaf laws. The same estimate will be used twice,
once to enlarge red cliques and once to change the requirements of
a block. In the second application the leaves themselves will be
sampled with a large weight.

We take $t\ge10$ and use the following constants in both applications.
\begin{equation}\label{eq:smallconstants}
 b=(1000t)^{-8},\qquad p_0=1/(10^4t^3).
\end{equation}
Let $z=(z_i)_{i\in I}$ be a tuple of at most $t$ positions with product
base $\nu_I$, and write $G(z)=P[I]$. A leaf $x$ has incident product
\[
 U(z,x)=\prod_{i\in I}K_{ix}(z_i,x)
         \prod_{\{i,j\}\sse I}F_{ijx}(z_i,z_j,x).
\]
Use $k\le t$ independent leaves $x_s$ of laws $\lambda_s$. In these
formulas $x$ can be any one of the leaves, with the same functions
for each leaf. All the kernels on $I$ and on $I$ together with any
one leaf have the upper tests \eqref{eq:ku}, \eqref{eq:fu} and
log caps $L,D$. There is no factor containing two leaves.

Let $h(z),c(z,x)$ be masks and $T(z,x)=U(z,x)c(z,x)$. For each
$i$ in some subset $I'\sse I$ let $H_i(z_i,x,x')$ be a forbidden
event indicator. Write
\begin{equation}\label{eq:blueaverage}
 p_i(x,x')=\int K_{ix}(z_i,x)K_{ix}(z_i,x')
                         H_i(z_i,x,x')\,d\nu_i(z_i).
\end{equation}

\begin{lemma}[Attachment]\label{lem:attach}
Let $R\ge1$. Suppose
\[
 \left|\int Gh\,d\nu_I-1\right|\le b,\qquad
 \int G(z)h(z)T(z,x)\,d\nu_I(z)\ge1-b
\]
at every $x$ in the leaf supports. Except on leaf probability at most
$e^{-R}$, if all the $p_i(x_s,x_{s'})$ are at most $5p_0$ for
$i\in I'$ and $s<s'$, then
\begin{equation}\label{eq:attach}
 \int G(z)h(z)\prod_s T(z,x_s)
     \prod_{s<s',\,i\in I'}(1-H_i(z_i,x_s,x_{s'}))\,d\nu_I(z)
 \ge 1/2 .
\end{equation}
It suffices that $\delta$ be small enough inverse polynomially in
$t$, $B$ sufficiently large polynomially in $t,D$, and $H$
sufficiently large polynomially in $t,D,L,R$.
\end{lemma}

\begin{proof}
For at most $2t$ leaves, including independent copies with the
same laws, write $\E$ for their product expectation and $M$ for
an arbitrary mask of all leaves. We have
\begin{align}
 \E M\int Gh\prod_s T(z,x_s)\,d\nu_I
 &\le \left((1+b)\int Gh\,d\nu_I+b\right)\E M+e^{-H_0},
 \label{eq:packupper}\\
 \E M\int Gh H_i(z_i,x_s,x_{s'})\prod_j T(z,x_j)\,d\nu_I
 &\le (1+b)\E[M p_i(x_s,x_{s'})]+b\E M+e^{-H_0}.
 \label{eq:markupper}
\end{align}
Here $H_0$ can be made as large as any required polynomial in
$t,D,L,R$. In \eqref{eq:packupper} drop the $c$ masks, then
delete all triples and pairs meeting a leaf. The mask $h$ meets
these triples in at most two positions and the pairs in at most one.
In \eqref{eq:markupper} drop $h,c$ and delete all triples and all
pairs except the two in $p_i$. The indicator $H_i$ meets every
deleted triple properly and every deleted pair in at most one
position.

In both estimates $M$ is scalar or unary at every deletion. In each
middle error keep this mask and pay all the remaining triples at their
caps. The graph left after removing the three host pairs has integral
against $M$ at most $2\E M$ plus a sharp error by graph deletion,
since there is no leaf-leaf edge. Thus the middle errors cost at most
$b\E M$ plus sharp errors with $B$ as stated. All sharp errors can
pay the full caps and the requested $H_0$. This proves the estimates.

Normalize $Gh\,d\nu_I$ to a probability on a single centre $z$.
The one-leaf means of $T$ are at least $1-2b$ in it. The log cap
of $T$ is at most $1+tL+t^2D$. Dividing \eqref{eq:packupper}
by the normalizer gives \eqref{eq:starmask} with tolerance $10b$
and exponent $H_0-1$. By \cref{lem:pair-star} with $s=t$, the
integral in \eqref{eq:attach} before forbidding any events is at
least $.99$ except on probability at most $e^{-R-10}$, taking
$H_0$ as in that lemma. In \eqref{eq:markupper} test the set where
$p_i\le 5p_0$ and the integral there exceeds $10p_0+2b$.
Its probability is at most $e^{-H_0}/b$. There are at most $t^3$
such tests and $t^3(10p_0+2b)<.01$. A union bound and subtraction
give \eqref{eq:attach}.
\end{proof}

\section{Fitting pair weights to prescribed marginals}\label{sec:inverse}

The pair product is already close to the prescribed marginals on
most points. We need much smaller \emph{total} errors than the
multiplier tolerance in \eqref{eq:ku} gives directly. We allow
a small uniform correction to the logarithm of the product.

There are $s\ge 1$ positions with product base $\nu$. A set $O$ of them
is fixed, with prescribed joint probability $P$ and singleton marginals
$\nu_i$. Write $J$ for the remaining positions, called free. The case
$O=\ve$ means no fixed marginal. Specify allowed pairs $e$ meeting $J$
and kernels $K_e$ of both degrees one. Absent pairs meeting $J$ have
kernel 1. On pairs wholly in $O$ use $K_{ij}=P_{ij}/(\nu_i\nu_j)$.
All these kernels have log cap $L\ge1$ and satisfy \eqref{eq:ku}.
Put
\[
 K=\prod_{e\text{ allowed}}K_e,\qquad \sigma=P\otimes\nu_J .
\]
Assume $P\le e^{D_0}\nu_O$ on the fixed set, for $D_0\ge1$.
For $O=\ve$ this assumption is void and $D_0$ can be 1.

\begin{lemma}\label{lem:fit}
Let $0<\eps<1/10$ and $R\ge1$. There is a probability
\[
 A=\sigma K e^V,\qquad
 V=h_O+\sum_{i\in J}a_i+\sum_{e\text{ allowed}}b_e
\]
with sum of supremum norms of the indicated functions at most
$\eps$, whose marginals on $O$, free singletons and allowed pairs
are within $e^{-R}$ in $L^1$ of $P$, $\nu_i$ and $K_{ij}\nu_i\nu_j$,
respectively. A term on the empty set is a constant.
It suffices that $\delta\le(\eps/(s+1))^C$ for an absolute $C$
and $H\ge\poly(s,L,R,1/\eps,D_0)$.
\end{lemma}

\begin{proof}
Use as roots $\mathcal S$ the sets $\ve,O$, all singletons and the
allowed pairs. Put $\mu_S=\sigma_S$ except at allowed pairs, where
$\mu_e=K_e\sigma_e$. The measures $\mu_S$ are consistent on
intersections by the degree assumptions. Define
\[
 D_S f=\E_\sigma\left[f\prod_{e\not\sse S}K_e\mid S\right],
 \qquad
 P_{ST} f=\E_{\mu_T}[f\mid S\cap T],
\]
where the product is over allowed pairs only. For $S=T$ we use
$P_{SS}f=f$ also at null entries of $\mu_S$, since a pair kernel
can vanish at a point of positive $\sigma_S$-mass. Thus $fK\sigma$
projects to $(D_S f)\mu_S$. We first show that for any $S,T\in
\mathcal S$ and any fixed $|f|\le1$ on $T$,
\begin{equation}\label{eq:unifiedlinear}
 D_S f=P_{ST} f\pm\theta
 \quad\text{off $\sigma_S$-mass at most $e^{-U}$},
\end{equation}
with $0<\theta<1/10,U\ge1$ in place of $\eps,R$ in the costs.
The exceptional set can depend on $f$.

For $0\le f\le1$ the upper estimate follows by deletion against
a mask of $S$. Retain $K_T$ if $T$ is an allowed pair not contained in $S$.
The test mask, $f$ and $P/\nu_O$ each meet every deleted pair in at
most one position. The last density costs $e^{D_0}$ in the sharp
errors. If $T$ is a singleton or an allowed pair with old endpoint $j$ outside
$S$ and $S$ contains one old position $i$, the remaining conditional
law of $j$ is $K_{ij}\nu_j$. Delete $K_{ij}$ too, as the retained
$T$-terms meet this edge only at $j$. The resulting integral is
that of $P_{ST} f$ against the mask in $\sigma_S$. Testing the
upper tail gives error $\theta/10$ off mass $e^{-2U-10}$ at the
stated costs. Applying this to $(1\pm f)/2$ leaves only the lower
bound $D_S1\ge1-\theta/10$ with the same exception allowance.

Put $h=\theta/(10^4(10s)^5)$ and
$W=100(U+D_0+(s+1)^2(L+1)+\log(1/h))$.
It suffices to show that $D_S1$ has average at least $1-\theta/20$
on any set $E$ of $\sigma_S$-mass at least $e^{-2U-10}$. First
integrate all free positions outside $S$ by the rooted graph
estimate after \cref{lem:pair-star}, retaining $O\cup S$. This
gives $1\pm h$ off $\nu_{O\cup S}$-mass $e^{-W}$. In the average
on $E$ we can pay $e^{2U+10+D_0+s^2 L}$ on this exception,
including all remaining caps. This proves the lower bound if
$S=O$ or $O=\ve$.

Otherwise let $B=S\cap O$, of size at most one, and $F=S\setminus O$.
In the average on $E$ the remaining integral uses $x_B$ with law
$(\sigma_S\mid E)_B$, followed independently by $P(\cdot\mid x_B)$
on the other old positions and by the conditional law $\omega_B$
on $F$ under $\sigma_S\mid E$. Write $\E_B$ for this first average.
The remaining product is $\prod_{j\in O\setminus B}H_j$ with
\[
 H_j=\prod_{i\in F}K_{ij},\qquad
 p_j=P(j\mid x_B)=K_{Bj}\nu_j,\qquad
 d_j(x_B,x_j)=\int H_j\,d\omega_B .
\]
Here $K_{Bj}=1$ for empty $B$. If $F=\ve$ the product is one.
We claim
\[
 \E_B p_j(d_j)\ge1-2h^2,\qquad
 \E_B p_j((d_j-1)_+)\le2h^2 .
\]
For the first, $p_j(H_j)$ lies within $h^2$ of one off $\nu_S$-mass
$e^{-W}$ by \cref{lem:pair-star} at centre $j$ with leaves $S$.
For the second, in
$\E_B p_j(d_j\one_{d_j>1})$ delete the edges of $H_j$ against
the masks $\one_E$ and $\one_{d_j>1}$, retaining $K_{Bj}$.
Each mask meets each deleted pair in at most one position. This
gives at most $\E_B p_j(\one_{d_j>1})+2h^2$ after paying the
normalization by $\sigma_S(E)$ in the additive errors. Hence
$\E_B p_j(d_j<1-h)\le4h$.

Sections of $E$ of $\nu_F$-mass below $e^{-W/4}$ have total
conditional cost at most $e^{2U+10-W/4}$. At every other $x_B$,
$H_j$ has the pair upper test between $\omega_B$ and $\nu_j$ by
deleting its one or two edges, paying $e^{W/4}$ in the sharp
errors. Apply \cref{lem:pair-star} at centre $\omega_B$ with
independent leaves $\nu_j$. When all $d_j\ge1-h$ the integral of
the product is at least $1-(10s)^5h$ off independent old mass
$e^{-W}$. Under $P(\cdot\mid x_B)$ this exception costs at most
$e^{D_0-W}$ since $B$ is empty or a singleton of marginal $\nu_B$.
The low degrees cost at most $4sh$ on average by the preceding
calculation. Including the free integration proves the required
lower bound. Only the sharp exponents in these estimates use $W$.

We now iteratively correct the marginal errors. For a current field
$V$ put $m_S=D_S(e^V)-1$. Each $m_S\mu_S$ is the discrepancy of
the $S$-projection of the same measure against $\mu_S$, so
$P_{ST}m_T=m_{S\cap T}$ in $\mu_S$. Collect the integer coefficients
$c_T$ in
\[
 \sum_{T\in\mathcal S}c_T m_T
  =m_O+\sum_{i\in J}(m_i-m_\ve)
   +\sum_{e=ij\ {\rm allowed}}(m_e-m_i-m_j+m_\ve).
\]
Applying $P_{ST}$ to each term on its own scope gives the exact identity
\begin{equation}\label{eq:consistency}
 \sum_T c_T P_{ST}m_T=m_S .
\end{equation}
Indeed the old term gives $m_{S\cap O}$, each free singleton in $S$
adds $m_i-m_\ve$, and only edges contained in $S$ give a nonzero
pair contribution.

Put $r=1+|\mathcal S|+\sum_T|c_T|$, $b=\eps/(100r^2)$ and
$R'=R+\log(1/\eps)$, $U=100(R'+10)(r+(s+1)^2(L+1)+10)$. Use \eqref{eq:unifiedlinear}
at $\theta=b$. Start with $V_0=0$. At step $n$ clip each discrepancy
$m_T^{(n)}$ for $V_n$ to the interval $[-b_n,b_n]$ with
$b_n=2^{-n}b$, obtaining $u_T^{(n)}$. Set
\[
 H_n=\sum_T c_T u_T^{(n)},\qquad V_{n+1}=V_n-H_n,\qquad
 e_n=\max_S\|m_S^{(n)}-u_S^{(n)}\|_{L^1(\mu_S)} .
\]
The sum of field norms in $V_n$ is at most $2rb$ and
$\|H_n\|_\infty\le rb_n$. For each $S$ off $\mu_S$-mass at most
$r e^{L-U}$, \eqref{eq:unifiedlinear} gives $D_S1\le2$ and
\[
 D_SH_n=\sum_T c_TP_{ST}u_T^{(n)}\pm r b b_n .
\]
There Taylor's estimate gives
$m_S^{(n+1)}=m_S^{(n)}-D_S H_n\pm20r^2 b b_n$, since
$|e^{V_n}(e^{-H_n}-1)+H_n|\le10r^2 b b_n$.
The total of these two errors is at most $b_{n+1}$. Thus by
\eqref{eq:consistency}, the excess of $|m_S^{(n+1)}|$ over
$b_{n+1}$ on this good set is bounded by
$\sum_T |c_T|P_{ST}|m_T^{(n)}-u_T^{(n)}|$.
The operators $P_{ST}$ contract $L^1$ from $\mu_T$ to $\mu_S$.
Every discrepancy is bounded by $1+e^{1+s^2 L}$ everywhere,
so
\[
 e_{n+1}\le r e_n+4r e^{s^2 L+L-U},\qquad
 e_0\le 4r e^{s^2 L+L-U}.
\]
The initial estimate follows from \eqref{eq:unifiedlinear} with $f=1$.
With $N=\lceil2R'+10\rceil$, we have
$e_N\le4r(N+1)r^N e^{s^2 L+L-U}$, giving
$e_N+b_N\le e^{-R'}/10$ by the choices above.

In particular the mass differs from one by at most $e_N+b_N$.
Normalizing changes each marginal by at most this amount in $L^1$.
The change in the constant term of the field is at most $2(e_N+b_N)$.
Thus the sum of all correction norms, including normalization,
is at most $\eps$. Absorb constants and old singleton
terms into $h_O$. This proves the lemma.
\end{proof}

\subsection{Comparing a fit with other fields}\label{sec:thin}

We give one comparison for several uses. Here the scopes $S$ are
$O$, the free singletons and the allowed pairs, and $A$ is the law
of \cref{lem:fit}. Suppose $Q$ is a probability with $Q_O\le2P$,
$Q_i\le2\nu_i$ on free singletons and $Q_e\le2K_e\nu_i\nu_j$ on
allowed pairs. Let $\Pi=\pi_O\otimes\bigotimes_{i\in J}\pi_i$ be
a probability dominating $\sigma$ in the sense $\sigma\ll\Pi$.
Allow a field $\ell=\sum_S\ell_S$ with values in $[-\infty,\infty)$,
finite on the support of $Q$, such that
\[
 Q(\ell_S>T+u)\le e^{-u}\qquad (u\ge0)
\]
for some $T\ge0$. Put $Z=\int e^\ell d\Pi$ and $W=\Pi e^\ell/Z$.

Thin the fit to a submeasure
\[
 B=A\prod_S\min(1,Q_S/A_S),\qquad m=B(1),\qquad d=1-m,
\]
using factor 1 at zeros of $A_S$. Then $B_S\le Q_S$ for each
scope, and $d\le\sum_S\norm{Q_S-A_S}_1$ by the union bound.
In particular $B\ll W$ since $B$ avoids all forbidden field
entries. Also $Q\ll A$ because the prescribed marginal supports
force $K>0$ and $\sigma>0$ on the support of $Q$. For $m>0$ we have
\begin{equation}\label{eq:thincompare}
\begin{aligned}
 m\kl(B/m\Vert W)&\le Q(\log(A/\Pi))-Q(\ell)+m\log Z\\
 &\qquad+10(s+1)^2d(1+T+\log(2/d)),
\end{aligned}
\end{equation}
with zero error when $d=0$. Indeed $B\le A$ gives the upper bound
\[
 B(\log(A/\Pi))-B(\ell)+m\log Z-m\log m .
\]
In switching the first two integrals to $Q$, each $Q_S-B_S$ is
nonnegative of mass $d$. This costs at most $d(T+1+\log(1/d))$
per term of $\ell$ by the positive tail bound, and at most $d\eps$
in total on $V$. For $f$ equal to $\log(P/\pi_O)$,
$\log(\nu_i/\pi_i)$ or $\log K_e$ on its scope,
$Q(f<-z)\le2e^{-z}$ for $z\ge0$. Thus the loss per such term
is at most $\int_0^\infty\min(d,2e^{-z})\,dz=d\log(2e/d)$.
Finally $-m\log m\le d$, proving \eqref{eq:thincompare}.

In particular take a probability $Q$ with \emph{exactly} the specified
marginals on the scopes, and $\Pi=\sigma$. For every such field $\ell$
with $\int e^\ell d\sigma\le1$ we have
\begin{equation}\label{eq:givenfields}
 Q(\ell)\le \sum_{e=ij\text{ allowed}} I_Q(i;j)+\eps,\qquad
 I_Q(i;j)=\kl(Q_e\Vert Q_i Q_j).
\end{equation}
Indeed use \cref{lem:fit} at correction size $\eps/3$. Then
$Q(\log(A/\sigma))=\sum_e I_Q(i;j)+Q(V)$ and $d\le(s+1)^2e^{-R}$.
The error in \eqref{eq:thincompare} is at most $\eps/3$ for
$R$ sufficiently large polynomially in $s,1/\eps,\log(2+T)$.
This requires inverse multiplier tolerance polynomial in $s,1/\eps$
alone and sharp exponent polynomial in $s,1/\eps,L,D_0,\log(2+T)$.

\section{The optimization on one block}\label{sec:opt}

\subsection{The objective}
A block has old positions $O$ and $m\ge2$ future positions $Y_1,\ldots,Y_m$,
with $|O|+m+1\le t$. These are distinct positions, which may take equal
values when permitted by the conditions. A pair or triple is allowed
if it meets at most one future position. An allowed pair or triple
is mixed if it meets a future, and old otherwise. A mixed pair is also
called an arm. The same old position is used on its arms to all
the futures.

All hard conditions are on single positions and allowed pairs or
triples. The conditions involving a future are identical at every
future. There is a product of priors $\Pi=\bigotimes_v\pi_v$ on
the positions. These may differ, even between futures in a single
block. We assume a nonempty hard support $\Omega$ within the
supports of the priors.

For a probability $Q$ on $\Omega$ put
\begin{equation}\label{eq:fit0}
 D_0=\kl(Q\Vert\Pi),\qquad
 G_0=\sup_{\ell}\{Q(\ell)-(1-\eta)\log Z\},
 \qquad Z=\int e^\ell d\Pi,
\end{equation}
where $0<\eta<1/10$ and the field $\ell$ is a sum of nonpositive
functions of individual positions and allowed pairs. Write $R=D_0-G_0$.
It is nonnegative by the entropy inequality and $\log Z\le0$.

Fix $0<\beta<1/4$, $0<g<\beta/2$, and $0<\alpha_v<\beta/2$.
Use the same $\alpha_v$ at all futures in the block. For an old
pair $e$ use $c_e=\beta-g$ and for an arm use $c_e=\beta$.
At each incidence use $b_{ve}=\alpha_v/t$. A price on $e=uv$ is $a_e=c_e\log M_e$ with $0\le M_e\le e^{L_e}$ and
\begin{equation}\label{eq:price}
 P(a_e)\le c_e I_P(u;v)+b_{ue}\kl(P_u\Vert\pi_u)+b_{ve}\kl(P_v\Vert\pi_v)
 \quad\text{for every probability $P$ on $e$}.
\end{equation}
We use a common $L_e=B_{\rm o}$ on old pairs and individual $0\le L_e\le L$ on arms. All arms from one old position
have the same allowance, although their templates can differ. Without the pointwise cap the price condition is equivalent to
\begin{equation}\label{eq:pricenorm}
 \int M_e p^{1-b_{ue}/c_e} q^{1-b_{ve}/c_e}\,d\pi_u d\pi_v\le 1
\end{equation}
for all probability densities $p,q$ on the respective priors. Indeed, apply the entropy variational identity to the logarithm of the integrand, with the two priors as base, and optimize $p,q$ at the two marginal densities of $P$. The identity follows by normalizing the integrand and using nonnegativity of relative entropy, with zero integrals handled directly. In particular a price remains admissible if $M_e$ is decreased. The choice $M_e=1$ works for every pair.

The energy is
\begin{align}
 \Vcal(Q,M)&=(1-\beta)R(Q)+\beta\tc_Q
       +\sum_v\alpha_v\kl(Q_v\Vert\pi_v)-\sum_e Q(a_e) \label{eq:value}\\
 &=D_0-(1-\beta)G_0-\sum_v(\beta-\alpha_v)\kl(Q_v\Vert\pi_v)
       -\sum_e Q(a_e),\label{eq:value2}
\end{align}
where $\tc_Q=\kl(Q\Vert\bigotimes_v Q_v)$ and the sums use just
the allowed pairs. The first term of \eqref{eq:value} charges for
dependence left after fitting the pair weights. A price allows
credit for dependence on its own pair subject to \eqref{eq:price}.
The difference $g$ on old pairs will leave a small positive charge
for their mutual information.

We minimize jointly over $Q$ supported on $\Omega$ and the admissible templates $M_e$. For temporary comparisons we allow minimization with an added penalty
\begin{equation}\label{eq:prox}
 U(Q)=\omega\sum_{e\in\mathcal I}\sum_z
         \frac{(Q_e(z)-T_e(z))^2}{Q_e(z)+T_e(z)}
\end{equation}
where $\mathcal I$ is a subset of the allowed pairs, $T_e$ are specified target laws, and $0/0=0$. It is at least $\frac12\omega\sum_{\mathcal I}\norm{Q_e-T_e}_1^2$ by Cauchy--Schwarz, at most $2t^2\omega$, and admits one-sided coordinate derivatives bounded by $3\omega$ per pair. In either minimization we always write $E=\Vcal(Q,M)$, excluding the penalty. Put $u_0=20t^2\omega$, with $\omega=0$ in the ordinary case.

The supremum in \eqref{eq:fit0} is attained, allowing $-\infty$
at entries of vanishing marginal mass. Indeed the entropy upper bound
on the score improves to $D_0+\eta\log Z$. Along any sequence of
near maximizing fields for probabilities tending to $Q$, the
normalizers are therefore bounded below, and entries with positive
limiting marginal mass are bounded below. Pass to a subsequence in
the extended nonpositive intervals. The disappearing entries contribute
nonpositively to the upper limit. This proves attainment and upper
semicontinuity in $Q$. Lower semicontinuity follows using finite fields.
The price domains are compact by \eqref{eq:pricenorm}, and $-Q(a_e)$
is lower semicontinuous with zero contribution at $Q_e=M_e=0$.
Thus a minimum exists and $M_e>0$ at every positive $Q_e$ entry.

An important property of every minimum is
\begin{equation}\label{eq:independent}
 Q=Q_O\prod_{a=1}^m Q(dY_a\mid O).
\end{equation}
Indeed replacing $Q$ by the right hand side preserves all one-future
projections and the support conditions. Thus in \eqref{eq:value2}
and the penalty only $D_0$ can change. It decreases by the divergence
of $Q$ against that right hand side, proving the identity.
No equality between the different conditional probabilities is assumed.

\subsection{Variation and tests}
Fix a minimum and maximizing fields. The associated law $W=\Pi e^\ell/Z$
charges every positive $Q$ point. Differentiating at each allowed
field entry gives
\begin{equation}\label{eq:dualupper}
 (1-\eta) W_S\le Q_S \qquad(S\text{ a singleton or allowed pair}).
\end{equation}
The derivative vanishes at a negative finite entry, is nonnegative
at zero, and a $-\infty$ entry gives zero mass.

Assume $E\le D$, $D\ge2$, $u_0\le1$ and $t\eta\le1/10$.
Put
\[
 C_0=D+3+\sum_e c_e L_e,\qquad \Lambda=20(C_0+1)/\beta,
 \]\[
 r_v=Q_v/\pi_v,\qquad \tau=-\log Z,\qquad
 \Pi_*=\Pi\prod_v r_v^{1-\alpha_v/\beta}.
\]
The last measure has mass at most one. On the positive support of $Q$,
\begin{equation}\label{eq:euler}
 Q e^{(1-\beta)\eta\tau}
    =\exp(E+\textstyle\sum_e a_e+\lambda) W^{1-\beta}\Pi_*^\beta,
 \qquad |\lambda|\le u_0 .
\end{equation}
Indeed hold the fields and prices fixed to give a touching upper
bound on the function being minimized. The derivative on the positive
support, after adding the penalty derivative $U'$ and dropping constants,
is the sum
\[
 \log(Q/\Pi)-(1-\beta)(\log(W/\Pi)-\eta\tau)
       -\sum_v(\beta-\alpha_v)\log r_v-\sum_e a_e+U'.
\]
It is constant there. Taking its mean gives \eqref{eq:euler} with
$\lambda=Q(U')-U'$. In upper bounds the identity extends by inequality
to zeros of $Q$.

Integrating by H\"older gives
$\tau\le C_0/((1-\beta)\eta)$. Projecting instead on a singleton
or allowed pair and using \eqref{eq:dualupper} gives
\begin{equation}\label{eq:density}
 \log r_v\le(C_0+2\eta)/\alpha_v,\qquad
 \frac{Q_e}{\pi_i\pi_j}
 \le e^{(C_0+2\eta)/\beta}
      \prod_{v\in e} r_v^{1-\alpha_v/\beta},\qquad e=ij.
\end{equation}
For a product $\Phi$ of indicators on allowed pairs and singletons,
with $Q(\Phi)>0$, write $L_P=\log(1/P(\Phi))$ and
$D_v^\Phi=\kl((Q\mid\Phi)_v\Vert Q_v)$. Put
$\kappa=1-(1-\beta)(1-\eta)$. We have
\begin{equation}\label{eq:mask}
 L_Q+u_0\ge(1-\kappa)L_W+\sum_v(\beta-\alpha_v)D_v^\Phi .
\end{equation}
Indeed at $Q\mid\Phi$ the linear changes with fixed fields cancel by
stationarity, including the penalty derivative. The penalty remainder
is at most $u_0$ and the divergence remainders are
$L_Q-\sum_v(\beta-\alpha_v)D_v^\Phi$. Improve the field by excluding
all failures of the indicator masks. This gains $(1-\eta)L_W$ in $G_0$.
Minimality proves \eqref{eq:mask}.

Writing $A_v$ for the singleton restrictions, the whole set when
absent, we obtain
\begin{equation}\label{eq:oldmask}
 Q(\Phi)\le e^{u_0} W(\Phi)^{1-\kappa}
                         \prod_v Q_v(A_v)^{\beta-\alpha_v}.
\end{equation}
For a rectangle on an allowed pair $e=ij$, \eqref{eq:dualupper}
thus gives
\begin{equation}\label{eq:mixedmask}
 Q_e(A_i\times A_j)\le e^{(u_0+2\eta)/\kappa}
               \prod_{v\in e}Q_v(A_v)^{(\beta-\alpha_v)/\kappa}.
\end{equation}
The deficits of the exponents from one are at most
$(\alpha_v+\eta)/\beta$.

Independently refresh each coordinate of $Q$ from its prior with probability $\gamma\in(0,1/10)$. Write $\widetilde Q$ for this law, $\nu_v=(1-\gamma)Q_v+\gamma\pi_v$, $\nu=\bigotimes_v\nu_v$ and
\[
 K_e=\frac{\widetilde Q_e}{\nu_i\nu_j},\qquad
 \Gamma_S=\bigotimes_{v\in S}\nu_v\prod_{e\sse S}K_e.
\]
Only allowed pairs occur. Write $\Gamma$ for the full $\Gamma_S$. All degrees of $K_e$ are 1, and $Q_e\le(1-\gamma)^{-2}\widetilde Q_e$. The refreshment puts at least $\gamma^2\pi_i\pi_j$ in every pair marginal and prevents a tiny value of $Q_i/\pi_i$ from causing a large uncontrolled log cap. When $\alpha_v\log(1/\gamma)\le\beta$, \eqref{eq:density} gives log cap $\Lambda$ on $K_e$. Use $x^{1-a}/((1-\gamma)x+\gamma)\le(1-\gamma)^{-1}\gamma^{-a}$ for $0\le a\le1$ by splitting at $\gamma$, and bound the refreshed terms by the matching product terms. The rectangle powers above pass to $\widetilde Q_e$ with the new marginals on the right, by independence of the two refresh decisions and separate concavity in the two masses.

We will sometimes allow a change of law of a single position $X$, old or future, with log density at most $R_X\ge0$ against $\nu_X$. Put $R_v=0$ elsewhere. For any $H\ge1$ and $0<\rho<1/10$, if
\begin{equation}\label{eq:recthyp}
 u_0+t\eta\le \beta\rho/(10^4t),\qquad
 (\alpha_v+\eta)(H+R_v+1)\le\beta\rho/(10^4t)
\end{equation}
the pair bound \eqref{eq:ku} holds with multiplier $1+\rho$ and exponent $H$. On incident edges the additive term can be taken to be
\begin{equation}\label{eq:ku-shift}
 e^{-H}\nu_X(u_X)+e^{-H-R_X}
\end{equation}
where $u_X$ is the test at $X$. Indeed use the powers for indicators with masses at least $e^{-4H-R_v}$. Below this at $X$ use its marginal. If only the ordinary endpoint falls below threshold, its power is at most $e^{-3H}$, and the exceptional power is at most $1+\rho$ times its mass. The unshifted case also follows by using marginal bounds in the small cases. Layer indicators to obtain the result for masks. In particular changing $\nu_X$ to any probability $\xi\le e^{R_X}\nu_X$ costs at most $2e^{-H}$ in the additive term.

\subsection{Comparing the fitted law with the graph product}\label{sec:calibration}
\begin{lemma}\label{lem:calibrate}
Given $0<\eps<1/10$ and $P\ge1$, we can ensure the following at
every minimum with $E\le D$.
\begin{enumerate}[label=(\alph*)]
\item The kernels have log cap $\Lambda$ and satisfy \eqref{eq:ku},
including \eqref{eq:ku-shift}, at multiplier $1+\eps$ and exponent $P$.
\item The measures $W$ and $\Gamma$ agree up to multiplier $1+\eps$
and additive mass $e^{-P}$ in both directions.
\item For the optimized score,
\begin{equation}\label{eq:Gcomp}
 |G_0-Q(\log(\Gamma/\Pi))|\le\eps .
\end{equation}
\end{enumerate}
The required input multiplier in \eqref{eq:recthyp} has reciprocal
polynomial in $t,1/\eps$ alone. The required $H,\log(1/\eta)$ and
$\log(1/\gamma)$ can all be taken polynomial in
\begin{equation}\label{eq:calpars}
 t,\Lambda,1/\eps,P,\quad
 \Xi\ge1+\max_v\log(1/\alpha_v)+\log(1+R_X).
\end{equation}
One can include any additional lower bounds on $\log(1/\eta)$ in
these data. The coefficients must satisfy \eqref{eq:recthyp} at the
required inputs and $\alpha_v\log(1/\gamma)\le\beta$.
\end{lemma}
\begin{proof}
Part (a) follows from the rectangle estimates. Take
\[
 \log(1/\eta)\ge 100(P+t+\Lambda+\Xi+\log(1/\eps)+1),
 \qquad \gamma=\eta^3 .
\]
Use \cref{lem:fit} with no fixed positions, correction size at most
$\eps/100$ and marginal error $\gamma$, obtaining $A=\Gamma e^V$.
All its relevant marginals are within $5\gamma$ of those of $Q$
by refreshment. Apply \eqref{eq:thincompare} with $T=0$,
using $Q_i\le2\nu_i$ and $Q_e\le2\widetilde Q_e$.
Then $d\le 5t^2\gamma\le\eta^2$. Since $m\ge1-\eta$
and $\log Z\le0$, it follows that
\[
 m\kl(B/m\Vert W)\le Q(\log(A/\Pi))-G_0+100(t+1)^2\eta .
\]
In the other direction, the fields in $\log(A/\Pi)$ can be
shifted down to be nonpositive using total shift at most
\[
 C=10(t+1)^2(\Lambda+1)(1+e^\Xi)
\]
by \eqref{eq:density}. Testing them in \eqref{eq:fit0} gives
$Q(\log(A/\Pi))-G_0\le\eta C$. Thus
$\norm{A-W}_1\le 2d+\sqrt{2\kl(B/m\Vert W)}\le e^{-P}/2$
by Pinsker and the choice of $\eta$. The bound on $V$ gives both (b)
and (c). In particular the factor $e^{\eps/100}$ in passing back
from $A$ to $\Gamma$ leaves the additive error in (b) below $e^{-P}$.
Take $\log(1/\eta)$ at the stated threshold, increased to meet any
extra lower bound. The required inverse multiplier tolerance uses
only $t,1/\eps$, and the sharp exponent in the fit is polynomial
in the displayed data by \cref{lem:fit}.
\end{proof}

\subsection{Energy, caps and prices}\label{sec:discount}

On changing priors from $\pi_v$ to $\sigma_v\ll\pi_v$, we will use the templates
\begin{equation}\label{eq:rebase}
 M_e^\sigma=M_e\prod_{v\in e}(\sigma_v/\pi_v)^{-b_{ve}/c_e}.
\end{equation}
Condition \eqref{eq:price} follows with the new priors by substitution. After division by $c_e$ it is clear that the new ratios $b_{ve}/c_e$ may also be increased. If $\sigma_v/\pi_v\ge e^{-H_v}$ on the new support, the log cap increases by at most $\sum_{v\in e}(b_{ve}/c_e)H_v$. Dividing by the exponential of this amount restores the cap and preserves the price condition. We write $M_e^\dagger=M_e^\nu$.

Write $s_v=\nu_v/\pi_v$, $b_v=\sum_{e\ni v}b_{ve}\le\alpha_v$ and
$K_e^0=Q_e/(Q_i Q_j)$ on the positive support of $Q$.
Define the score
\begin{equation}\label{eq:pairscore}
 d_e=\beta\log K_e-c_e\log M_e^\dagger
     =c_e\log(K_e/M_e^\dagger)+(\beta-c_e)\log K_e .
\end{equation}
We write $\log^+x=\max(\log x,0)$ and $\log^-x=\max(-\log x,0)$.
Three variables have the same lower-tail estimate. For
\[
 z_e\in\{\log K_e,\ \log(K_e/M_e^\dagger),\ d_e/\beta\}
\]
we have
\begin{equation}\label{eq:scoretail}
 \widetilde Q_e(e^{-z_e})\le1,\qquad
 Q(e^{-z_e})\le(1-\gamma)^{-2},\qquad
 Q(z_e)\ge-4\gamma,\qquad Q((z_e)_-)\le2 .
\end{equation}
Indeed integrating $e^{-z_e}$ in $\widetilde Q_e$ amounts to
integrating $1,M_e^\dagger$ or $(M_e^\dagger)^{c_e/\beta}$
in $\nu_i\nu_j$. Use \eqref{eq:pricenorm} with unit densities,
then concavity since $c_e\le\beta$. Domination of $Q_e$ by
$(1-\gamma)^{-2}\widetilde Q_e$, Jensen and the elementary bound
$(z_e)_-\le e^{-z_e}$ give the rest. On positive kernel entries
with zero template we interpret the score as $+\infty$.

\begin{lemma}\label{lem:discount}
For any $0<\epsilon_0<1/10$, taking \cref{lem:calibrate} at sufficiently small inverse polynomial accuracy in $t,1/\epsilon_0$, we have
\begin{align}
 E &\ge R+\sum_e Q(d_e)-\epsilon_0,\label{eq:lowerprice}\\
 R+g\sum_{e\sse O} Q(\log^+K_e)&\le E+2t^2g+\epsilon_0.\label{eq:lowerold}
\end{align}
For $0<\tau_*<1/10$ there is a $C_1=\poly(t,D,1/\beta,1/\tau_*)$ such that, except on $Q$-mass at most $\tau_*$, simultaneously
\begin{equation}\label{eq:inputcaps}
 \max(\log K_e,\log K_e^0)\le L_e+C_1 \quad(e\text{ mixed}),\qquad
 \sum_{e\sse O}\log^+K_e\le C_1/g .
\end{equation}
\end{lemma}

\begin{proof}
Subtract $R$ in \eqref{eq:value2}. By \eqref{eq:Gcomp}, replacing
$G_0$ in the resulting $\beta G_0$ by $Q(\log(\Gamma/\Pi))$
costs at most $\beta\eps$. Substituting \eqref{eq:rebase} and
using $Q(\log s_v)=\kl(Q_v\Vert\pi_v)-\kl(Q_v\Vert\nu_v)$ gives
\[
 E-R=\sum_e Q(d_e)+
 \sum_v\big[(\alpha_v-b_v)\kl(Q_v\Vert\pi_v)
        -(\beta-b_v)\kl(Q_v\Vert\nu_v)\big]\pm\beta\eps .
\]
Since $\kl(Q_v\Vert\nu_v)\le2\gamma$, this gives
\eqref{eq:lowerprice}, using half the target tolerance.
In \eqref{eq:pairscore} the coefficient $\beta-c_e$ is $g$
on old pairs and zero on arms. Apply \eqref{eq:scoretail} to the
log ratio and to $\log K_e$ to obtain \eqref{eq:lowerold}.

Also \eqref{eq:lowerprice} and \eqref{eq:scoretail} imply
$\sum_e Q((d_e)_+)\le D+1+2t^2\beta$. On each arm
\[
 \log K_e\le L_e+2+(d_e)_+/\beta,\qquad
 \log K_e^0\le\log K_e-2\log(1-\gamma)
                     +\sum_{v\in e}\log^+(\nu_v/Q_v).
\]
For the first bound use $\log M_e^\dagger\le L_e+2$ by
\eqref{eq:rebase} and $\alpha_v\log(1/\gamma)\le\beta$.
The second follows from $Q_e\le(1-\gamma)^{-2}\widetilde Q_e$.
Each displayed singleton term has expectation at most one under $Q$.
Apply Markov to their sum, the sum of positive scores, and the old
sum in \eqref{eq:lowerold}. This proves \eqref{eq:inputcaps}, for
example with $C_1=10^4t^5(D+2)/(\beta\tau_*)$.
\end{proof}

\subsection{Triple factors and a single change of law}\label{sec:factors}
We require an upper bound on the triple factors with a log cap independent of all the price caps.
\begin{lemma}\label{lem:face}
Fix $0<\delta<1/10$, $H\ge1$, and a middle exponent $B$. Suppose
\begin{equation}\label{eq:betareq}
 B\ge 100(D+\log(100t/\delta)),\qquad
 \beta t^3 B\le 10^{-6}\delta.
\end{equation}
For any allowed triple $f$ set
\[
 F_f=\min\{Q_f/\Gamma_f,e^{D_F}\},\qquad D_F=4D+40 ,
\]
with value zero at zeros of $\Gamma_f$. With the accuracy choices below, $\Gamma_f F_f\le Q_f$ and $\Gamma_f(F_f)\ge1-\delta$. Each $F_f$ satisfies \eqref{eq:fu} at parameters $\delta,B,H$. For a specified position $X$ there is a set $\Xcal_1$ of $\nu_X$-mass at least $1-\delta$ such that on incident triples, if the mask at $X$ is supported there, the final term of \eqref{eq:fu} can be replaced by \eqref{eq:ku-shift}. In particular the upper tests hold after changing $\nu_X$ to any $\xi\le e^{R_X}\nu_X$ on that set, losing at most a factor 2 on the last error. These assertions use \cref{lem:calibrate} and \eqref{eq:recthyp} with multiplier reciprocals polynomial in $t,1/\delta$ and ordinary exponents polynomial in $t,1/\delta,H,B,\Lambda$ in addition to the data of \eqref{eq:calpars}.
\end{lemma}

\begin{proof}
First we show the upper tests for $Q_f$ itself. Take
\[
 P_0=100\big(H+t^2(\Lambda+1)+B+\log(10t/\delta)\big),\qquad
 \rho=\delta/(10^6 t^3).
\]
Use \cref{lem:calibrate} at multiplier excess at most $\rho$ and exponent $100P_0$, and \eqref{eq:recthyp} at these targets as well. In the upper comparison of $W$ with $\Gamma$, remove the $X$ rows where
the additive error mass exceeds $e^{-40P_0}\nu_X(x)$. This costs
at most $e^{-60P_0}$ and gives the set $\Xcal_1$. To prove the shifted
test take a triple $f$ containing $X$, indicator masks on its
singletons and pairs with product $\Phi$, and the $X$ restriction
inside this set. Write $a_v=\nu_v(A_v)$ for the singleton masses
and $a=\prod_{v\in f}a_v$. We have
\[
 W(\Phi)\le (1+\rho)^{t^2+1}\Gamma_f(\Phi)+
             e^{-35P_0}a_X+e^{-R_X-35P_0}.
\]
Indeed delete every edge outside $f$, preserving $\Phi$ as a root
mask. For edges containing $X$ retain its unary mask and use
\eqref{eq:ku-shift}. For other edges integrate the sharp error
against that unary mask. The graph caps cost at most $e^{t^2\Lambda}$.
We also run the argument on every allowed triple without a screen
using the ordinary sharp error alone and $R_X=0$.

In \eqref{eq:oldmask} each $Q_v(A_v)\le a_v/(1-\gamma)$.
Increase each $a_v$ to $a_v'=\max(a_v,e^{-30P_0-R_v})$.
Replacing its exponent $\beta-\alpha_v$ by $\kappa$ costs a factor
at most $\exp((\alpha_v+\eta)(30P_0+R_v))$. Put $a'=\prod_{v\in f}a_v'$.
Use
\[
 u^{1-\kappa}(a')^\kappa\le e^{5B\kappa}(u+e^{-5B}a'),
\]
by splitting at $u=e^{-5B}a'$. The multiplier cost is within
the tolerance by \eqref{eq:betareq} and \eqref{eq:recthyp}, and
$a'-a\le 3e^{-30P_0}a_X+e^{-R_X-30P_0}$. This proves \eqref{eq:fu}
for $Q_f$ with the stated sharp terms. Layering gives general masks.

It remains to control the mass lost to the cap on $F_f$. Set
$J=20\log(100t/\delta)$. Off a set of $Q$-mass at most
$2(t^2+t)e^{-J}\le\delta/4$, we have simultaneously
$d_e\ge-\beta J$ and $s_v\ge e^{-J}$ by \eqref{eq:scoretail}
and $Q_v\le2\nu_v$. Call the good set $\Gcal$. There
\[
 \exp\Big(\sum_e a_e\Big)\Pi_*^\beta
 =\Gamma^\beta e^{-\sum_e d_e}
    \prod_v s_v^{\,b_v-\alpha_v}(Q_v/\nu_v)^{\beta-\alpha_v}
 \le e^2\Gamma^\beta .
\]
The last step uses \eqref{eq:betareq}, $\alpha_v<\beta/2$ and
$Q_v/\nu_v\le2$. Thus by \eqref{eq:euler} and weighted
arithmetic--geometric mean,
\[
 \one_{\Gcal}Q\le e^{D+3} W^{1-\beta}\Gamma^\beta
 \le e^{D+3}((1-\beta)W+\beta\Gamma).
\]
Use the ordinary upper comparison in \cref{lem:calibrate}(b).
Project onto $f$ and delete every pair outside $f$, retaining an
arbitrary mask there. The multiplier is at most $(1+\rho)^{t^2+1}$
and the additive mass before the factor $e^{D+3}$ is at most
$2e^{-35P_0}$. Restoring the discarded set therefore gives
$Q_f\le e^{D+5}\Gamma_f$ up to additive mass at most $\delta$.
Since $D_F\ge D+5$, truncation loses at most this mass.
All mask upper bounds pass to the smaller measure.
Inserting $d\xi/d\nu_X$ into the unary mask proves the assertion
on a change of law.
\end{proof}

In applying \cref{lem:face}, we can also ensure that the mean of every incident triple remains at least $1-\epsilon_1$ after the change of law, by refining $\Xcal_1$ at arbitrarily small prescribed inverse polynomial cost. Indeed the projection of $\Gamma_f F_f$ on $X$ is close to $\nu_X$ in $L^1$, by its domination by $Q_f$ and the mass lower bound. Apply Markov to its density minus one in absolute value, decreasing $\delta$ if needed. Each incident pair has mean exactly one after the shift by its degree in the other position.

\section{An experiment using only pairs}\label{sec:graph}

\subsection{Controlling the change at each position}
The following procedure is used on several different input laws. We distinguish the law initiating an experiment from any other law carried through its queries. There is a fixed graph of allowed pairs on at most $t$ positions. A query has binary outcomes with likelihoods given by masks on a single position or an allowed pair, chosen using the preceding outcomes alone. A transcript is a complete list of outcomes. Its likelihood is the product of their masks, with constants included. All transcript likelihoods, including those of rejected transcripts, sum to 1 pointwise. Terminate any transcript of zero probability with immediate rejection. Conditional probabilities at null arguments of a position can be assigned arbitrarily as probability vectors. On an empty set of positions use the deterministic empty experiment with all requirements on positions vacuous and the minimum of an empty list of deficits taken to be 1. A posterior is the input probability times the likelihood divided by the probability of the transcript so far.

For a probability $P$ write $q=\bigotimes P_i$ and $K_e^P=P_e/(P_i P_j)$ on an allowed pair $e=ij$. We say it satisfies the power bounds at $\rho,d_i$ if for every allowed pair and rectangle
\begin{equation}\label{eq:powers}
 P_{ij}(U\times V)\le(1+\rho)P_i(U)^{1-d_i}P_j(V)^{1-d_j}.
\end{equation}

\begin{lemma}[Pair experiment]\label{lem:graph}
Let $P^0$ be a probability with $P^0\le e^b\pi$, where $\pi$ is a product of specified probabilities and $b\ge1$. Fix $0<\rho,\tau<1/100$ and $0<d_i\le\rho/1000$ on the positions. There is a finite experiment rejecting with probability at most $\tau$, on whose accepted transcripts the posterior $P$ satisfies \eqref{eq:powers} and
\begin{equation}\label{eq:pcaps}
 P\le e^{b+C}q,\qquad
 P_i\le e^{A/d_i}\pi_i,\qquad
 \Prb(\text{transcript})\ge e^{-A/d_{\min}},
 \quad d_{\min}=\min_i d_i .
\end{equation}
Here $C=\poly(t,1/\rho,\log(1/\tau))$ and $A=\poly(b,t,1/\rho,\log(1/\tau))$. If $P^0\le e^a V\pi$ also for a fixed nonnegative $V$, then $P\le e^{a+C} Vq$.
\end{lemma}

\begin{proof}
Make deterministic choices at all ties. At each decision use the current posterior for all probabilities
in that step. At a violation choose on a violating pair $ij$ a rectangle $E=U\times V'$ maximizing the ratio of the two sides of \eqref{eq:powers} over rectangles with positive marginal masses. Write $P$ temporarily for the current posterior and put $p=P(E)$, $u=P_i(U)$, $v=P_j(V')$, $p_i=P(E\mid x_i)$ and $p_j=P(E\mid x_j)$. On the two respective sides we have
\begin{equation}\label{eq:rowsuccess}
 p_i\ge(1-d_i)p/u,\qquad p_j\ge(1-d_j)p/v.
\end{equation}
Indeed removing a row of mass $w$ with smaller conditional probability would strictly improve the ratio, since $(1-w/u)^{1-d_i}\le1-(1-d_i)w/u$. If $w=u$, that row already has conditional probability $p/u$. The column calculation is identical. An ordinary query has success likelihood $k\one_E$, where $k=\rho/10^4$. The other kind of query, a trim, reveals an indicator exactly and rejects on success.

To describe the trims consider a point drawn from $P^0$ and the path it produces, including the randomization on ordinary queries. For each edge $e$ let $N_e$ count its ordinary successes, and at its ordinary queries sum
\[
 B_e=\sum k p,\qquad D_e=\sum k\one_E,\qquad
 A_{e,i}=\sum k p_i,\qquad A_{e,j}=\sum k p_j .
\]
Write $p(y)$ for the predictive probability of an actual next outcome $y$ at any query and $p(y\mid x_i)$ for this probability conditional also on $x_i$. Put $V_i=\sum \log(p(y)/p(y\mid x_i))$, omitting only ordinary queries on pairs incident to $i$. Set $C_*=100k^{-1}\log(100(t+1)^2/\tau)$. Throughout the experiment require
\begin{align}
 (1-k)N_e-C_* &\le B_e\le(1+k)N_e+C_*,&
 D_e&\ge(1-k)N_e-C_*,\notag\\
 A_{e,i},A_{e,j}&\le(1+k)N_e+C_*,&
 V_i&\le C_* ,\label{eq:monitors}\\
 \sum_{\text{retained trims}}-\log p(y)&\le C_*,&
 P_i^0(x_i)&\ge e^{-C_*}\pi_i(x_i).\notag
\end{align}
A condition involving only the transcript can be enforced by rejection. Any other failing condition concerns only a singleton or an allowed pair. Before an ordinary query or successful termination, if such a failure is possible with positive probability, query its indicator by a trim, repeating as necessary. Thus all these conditions hold everywhere on the posterior support at each ordinary decision or acceptance.

For the probability bound, an adapted Bernoulli sum $N$ with sum of conditional means $M$ has
$\exp(zN-(e^z-1)M)$ a nonnegative supermartingale for every real $z$. This follows by conditioning one step and using $1+x\le e^x$. Stopping at the first violation, with $z=\pm k/2$, implies $(1-k)N-C_*\le M\le(1+k)N+C_*$ at all times except with probability at most $2e^{-k C_*/10}$. Here $|z/(e^z-1)-1|\le k$ and $|e^z-1|\ge k/4$. Apply this at the chosen pair's queries with past outcomes exposed, and with the full point or one endpoint additionally exposed for $D_e$ or $A_{e,i}$. Other queries may use zero increments. Also $\exp(V_i)$ is a nonnegative supermartingale with $x_i$ exposed. The product of the reciprocal retained trim probabilities, killed upon trim rejection, is a nonnegative supermartingale in the path alone. These statements follow by summing conditional outcome probabilities, omitting zero-probability outcomes. The last condition of \eqref{eq:monitors} fails initially with probability at most $te^{-C_*}$. The union bound proves the rejection estimate. Stopping arguments can first be used to any finite depth.

At any surviving point the log increment of $P/q$ at a query is the log likelihood of the outcome at the full point divided by $p(y)$, plus the increments $\log(p(y)/p(y\mid x_i))$ for all slots. The same is true for $P/(Vq)$ when used. The $V_i$ terms and the full-point terms at trims cost at most $(t+1)C_*$ in total. The remaining factor at an ordinary query on $e=ij$ is
\[
 J_e(y)=\frac{p(y\mid x_i,x_j)p(y)}{p(y\mid x_i)p(y\mid x_j)} .
\]
At success, by \eqref{eq:rowsuccess},
\[
 \log J_e(y)=\log(p/(p_i p_j))\le\log(uv/p)-\log(1-d_i)-\log(1-d_j)\le-\rho/2.
\]
At failure its logarithm is bounded by $-k\one_E-kp+(1+2k)k(p_i+p_j)$. Summing this last bound at all failures on $e$, extending the sums to successes at cost $2kN_e$, gives
\[
 -D_e-B_e+(1+2k)(A_{e,i}+A_{e,j})+2kN_e
       \le(\rho/10)N_e+10 C_* .
\]
In particular, at the decisions where \eqref{eq:monitors} holds,
\begin{equation}\label{eq:Je}
 \sum_{\text{ordinary on }e}\log J_e(y)\le 10 C_*-\rho N_e/4 .
\end{equation}
Starting with $q^0=\bigotimes P_i^0$ costs at most $tC_*$ above the bound against $\pi$ on retained points. Hence the new log cap is at most $b+C-\rho N/4$, where $C=20(t+1)^2 C_*$ and $N=\sum N_e$, and the same comparison holds starting from $a$ relative to $V$. The bound on $N$ is $4(b+C)/\rho$, since a density against a probability cannot everywhere be less than 1. Also $\sum B_e$ is polynomially bounded by \eqref{eq:monitors}.

Before any ordinary query the current cap implies $p\le e^{b+C}uv$, so $u^{d_i}v^{d_j}\ge e^{-b-C}$. Therefore $p\ge uv\ge e^{-2(b+C)/d_{\min}}$. This and the bound on $\sum B_e$ give a finite upper bound on the number of ordinary queries. Between them each continuing trim eliminates at least one point of the finite support. These size bounds also prove finite termination, since there is at most one further outcome before checking again, even on a branch ending in rejection. The total log cost of failures is at most $2\sum B_e+C_*$, and each success has cost at most $2(b+C)/d_{\min}+\log(1/k)$. This proves the probability bound. For the individual position bound, a success raises the marginal at $i$ by a factor at most $e^{b+C} v/p\le e^{b+C+(b+C)/d_i}$, by integrating the density bound on the rectangle. At a third position the increase factor is at most $e^{b+C}uv/p\le e^{b+C}$. Include the starting bound $P_i^0\le e^b\pi_i$ and the same failure costs. This proves \eqref{eq:pcaps}.

\end{proof}

There are three uses of the power bounds. First, for $d_i\le\rho/(10H)$ they imply \eqref{eq:ku} at multiplier excess $2\rho$ and exponent $H$, by using the marginal bound on sides smaller than $e^{-H}$. Second, for probabilities $q_i'\le e^{U_i}P_i$, $q_j'\le e^{U_j}P_j$, layering these densities and using concavity on intervals of lengths $e^{U_i},e^{U_j}$ gives
\begin{equation}\label{eq:powershift}
 \int K_e^P\,dq_i'dq_j'\le(1+\rho)\exp(d_i U_i+d_j U_j).
\end{equation}
Third, $K_e^P/(1+2\rho)$ satisfies the price norm \eqref{eq:pricenorm} against $P_i,P_j$ whenever $b_{ve}/c_e\ge2d_v$ on its two positions. Indeed for a probability density $f$ at one endpoint with nonincreasing rearrangement $f^*$ on $(0,1)$ and $b'=b_{ve}/c_e<1$, layer cake with measure $(1-d_v)u^{-d_v}du$ gives
\[
 \int_0^\infty P_v(f^{1-b'}>r)^{1-d_v}dr
 =(1-d_v)\int_0^1 f^*(u)^{1-b'}u^{-d_v}du
 \le (1-d_v)(1-d_v/b')^{-b'}\le e^{2d_v}
\]
by H\"older. Apply \eqref{eq:powers} under both layer integrals.

\subsection{Controlling a product across a partition}\label{sec:cuts}

For a partition $\mathcal P$ of the positions, let $\partial\mathcal P$ consist of allowed pairs crossing between its parts. We will use the following consequence of the likelihood calculation in \cref{lem:graph} when isolating a position.

\begin{lemma}\label{lem:partition}
Suppose that, in addition to the hypotheses of \cref{lem:graph},
\[
 P^0\le c\prod_{e\in\partial\mathcal P} H_e
                \bigotimes_{S\in\mathcal P}R_S^0
\]
for nonnegative pair factors and finite measures on the parts. Take $K\ge1$. On accepted transcripts, outside a further event of probability at most $t/K$, there are measures $R_S$ on these parts such that
\begin{equation}\label{eq:partition}
 R_S(1)\le K R_S^0(1),\qquad
 P^\omega\le c e^{C_0'} \prod_{e\in\partial\mathcal P} H_e
                         \bigotimes_{S\in\mathcal P} R_S,\qquad
 C_0'=(10t^2+1)C_* .
\end{equation}
\end{lemma}
\begin{proof}
Start $R_S$ at $R_S^0$. At a query entirely in $S$ multiply it by the probability of the observed outcome at the arguments of that query divided by the predictive probability $p(y)$. At an ordinary crossing query meeting $S$ at $i$, multiply by $p(y\mid x_i)/p(y)$. At a crossing trim, or a query disjoint from $S$, make no change. Conditional probabilities at null points are assigned as probability vectors. The mass of $R_S$ is a nonnegative supermartingale under the input path law, by summing over outcomes with positive predictive probability. This proves the mass bound with the stated exception. In the likelihood expansion of the posterior, an ordinary crossing leaves exactly $J_e$ after the two part updates. Each retained crossing trim costs at most $1/p(y)$. Apply \eqref{eq:Je} on crossing edges and the trim cost in \eqref{eq:monitors} to get \eqref{eq:partition}.
\end{proof}

\subsection{An entropy inequality for the retained paths}\label{sec:pathent}

We give a consequence of \eqref{eq:givenfields} that will be used
at two stages of an experiment. Use the scopes of \cref{sec:inverse},
including the option $O=\ve$. Let $A$ be the product of a probability
on $O$, a probability at each free position, and factors on the
allowed pairs of log cap $L$. We need no normalization of $A$.
Let $P\ll A$ be a probability. Suppose a family of probabilities
$P^\omega$ with positive weights $p_\omega$ satisfies
\[
 p_\omega P^\omega\le P\ell_\omega,\qquad
 \sum_\omega \ell_\omega\le1 ,
\]
where each $\ell_\omega$ is a product of masks on the scopes.
Write $\sigma^\omega$ for the product of the actual $P^\omega$
marginal on $O$ and its singleton marginals at the free positions. Write $K^\omega$
for the product of the allowed pair kernels, using only pairs that meet
a free position. Pairs inside $O$ are tested separately as hypotheses.

\begin{lemma}\label{lem:pathent}
Put $p=\sum p_\omega$ and $0<\zeta<1/10$. Then
\begin{equation}\label{eq:spent}
 \sum_\omega p_\omega P^\omega\Big(\log
       \frac{P^\omega}{\sigma^\omega K^\omega}\Big)
 \le \sum_\omega p_\omega P^\omega\Big(\log\frac{P}{A}\Big)
           + A(1)-p+2\zeta
\end{equation}
under the following assumptions. Each $P^\omega$ has log cap $B'$
against the product of all its singleton marginals. Its pair kernels,
including those inside $O$, satisfy \eqref{eq:ku} at their own
marginals with sufficiently small inverse polynomial multiplier
excess in $t,1/\zeta$, and sufficiently large sharp exponent
polynomial in
\[
 t,1/\zeta,L,B',\max_\omega\log(2+\log(1/p_\omega)).
\]
\end{lemma}
\begin{proof}
Set $w_\omega=A(\ell_\omega)+\zeta p_\omega$. Use
\eqref{eq:givenfields} at $P^\omega$ on the field
\[
 f=\log\frac{A\ell_\omega}{w_\omega\sigma^\omega}.
\]
It is finite on the support of $P^\omega$ and its exponential
has integral at most one under $\sigma^\omega$. Its terms, combined by
scope, use nonpositive log masks, log factors bounded above by $L$,
the constant $-\log w_\omega\le\log(1/(\zeta p_\omega))$, and one
log probability ratio at each base scope. Each such ratio has
denominator the corresponding marginal of $P^\omega$, so its
log exceeds $u\ge0$ on $P^\omega$-mass at most $e^{-u}$.
This gives the required field tails. The old and pair log caps
can both use $B'$ by projection. We obtain
\[
 P^\omega\Big(\log\frac{P^\omega}{\sigma^\omega K^\omega}\Big)
 \le P^\omega\Big(\log\frac{P^\omega}{\sigma^\omega}-f\Big)+\zeta
 \le P^\omega\Big(\log\frac{P}{A}\Big)
             +\log\frac{w_\omega}{p_\omega}+\zeta .
\]
Sum with weights $p_\omega$, using $\log u\le u-1$ and
$\sum w_\omega\le A(1)+\zeta p$.
\end{proof}

\section{Joint graph estimates for overlapping blocks}\label{sec:star}

\subsection{Inputs and conclusions}
Consider a centre block 0 with future $X$ and old positions
\[
 O_0=A\cup\{Y_i:1\le i\le r\}.
\]
Each further block $i$ has future $Y_i$ and old positions $O_i=\{X\}\cup B_i$. The private sets $A,B_i$ are disjoint, and do not contain the displayed shared positions. All allowed pairs are precisely the pairs in at least one block. We call $e_i=XY_i$ a separating pair. The old pairs of different blocks are disjoint. The mixed pairs are $aX$ for $a\in A$, the $e_i$, and $jY_i$ for $j\in B_i$. Write
\[
 B_*=\bigcup_i B_i,\qquad O_*=\{X\}\cup B_*.
\]
The sets $O_*,O_0$ partition the positions. The case $r=0$ gives a single block. Empty sets of private positions are allowed. The total number of positions and blocks is at most $t$. See \cref{fig:star} for an example.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  x=1.05cm,y=1cm,
  blockvertex/.style={circle,inner sep=1pt,minimum size=7.5mm,draw=softink,fill=white},
  original/.style={line width=.85pt,draw=black!75},
  incident/.style={line width=1.1pt,draw=deepteal,densely dashed}
]
\fill[teal!13] (-2,2.85) circle (0.72);
\node[blockvertex] (x) at (0,0) {$X$};
\node[blockvertex] (a) at (0,1.95) {$a$};
\node[blockvertex] (y1) at (-2,2.85) {$Y_1$};
\node[blockvertex] (y2) at (2,2.85) {$Y_2$};
\node[blockvertex] (b1) at (-3.9,0) {$b_1$};
\node[blockvertex] (b2) at (3.9,0) {$b_2$};
\draw[original] (y1) -- (a) -- (y2) -- (y1);
\draw[original] (b1) -- (x) -- (b2);
\draw[incident] (b1) -- (y1) -- (x) -- (y2) -- (b2);
\draw[incident] (a) -- (x);
\draw[original] (4.9,1.95) -- (5.7,1.95) node[right,black] {\small Old pair};
\draw[incident] (4.9,1.22) -- (5.7,1.22) node[right,black] {\small Mixed pair};
\end{tikzpicture}
\caption{Allowed pairs for two neighbours with $A=\{a\}$ and $B_i=\{b_i\}$. For the mixed pair $XY_1$ we isolate $Y_1$. The other edges at $Y_1$ will have strong upper tests, on old pairs by a preliminary experiment and on $Y_1b_1$ by a choice of coefficients. We also isolate $Y_1$ when estimating $Y_1b_1$.}
\label{fig:star}
\end{figure}

Use a product of probabilities $\sigma$ on the positions.
Use factors $H_e^l$ on the old pairs of block $l$ with product $H^l$,
and write $H=\prod_l H^l$. Use $U_e$ on each mixed pair.
Their product in block 0, including the separating pairs, is $U^0$.
In block $i>0$ let $U^i$ include only the arms $jY_i$, $j\in B_i$.
All factors are nonnegative with log caps at most $\Lambda_0\ge2$.

Abbreviate $O_0$ to $O$. Use a probability of the form
\[
 T=T_O T(dX\mid O)\prod_{i=1}^r T(dB_i\mid X,Y_i).
\]
Suppose that on a set $\Gcal$ we have the pointwise bounds
\begin{align}
 T_O&\le e^d \sigma_O H^0,\qquad
 T(dX\mid O)\le e^d \sigma_X U^0,\notag\\
 T(dB_i\mid X,Y_i)&\le e^d \sigma_{B_i} H^i U^i,\qquad
 \log U_e\le L_e+D_*\quad(e\text{ mixed}),\label{eq:starpoint}
\end{align}
with $0\le L_e\le L$ and $d,D_*\ge1$.
Require $\int H^0\,d\sigma_O\le2$, and on $\Gcal$ suppose
\begin{equation}\label{eq:omit0}
 \int H^i\,d\sigma_{B_i}\le2\quad(i>0),\qquad
 \int U^0_{-v}\,d\sigma_X\le2\quad(v\in O),
\end{equation}
where the subscript $-v$ omits factors meeting $v$.

To bound the new log price of a mixed edge $e$ we will isolate
its unique endpoint $v$ in $O$. For specified $0<a_z\le1$ on the
positions and a sufficiently large $P_{\rm mix}$ require the following
only if $r>0$, and only at mixed edges incident to some $Y_i$.
For $e=uz$ among them suppose
\begin{equation}\label{eq:privatepowers}
 \int_{A\times B} U_e\,d\sigma_u d\sigma_z
 \le 4\,\sigma_u(A)^{1-d_u}\sigma_z(B)^{1-d_z},\qquad
 0\le d_j\le a_j/P_{\rm mix}.
\end{equation}
These are the only cases where another mixed edge can meet the
isolated position.

\begin{lemma}\label{lem:finish}
Take $0<\chi,\zeta<1/100$ and $J\ge1$, and assume $T(\Gcal)\ge1-\chi$. Under the above assumptions there is a finite experiment with queries on the allowed positions and pairs. Write $\ell_\omega$ for transcript likelihoods. On certain transcripts it gives positive weights $p_\omega$ and probabilities $P^\omega$ with
\begin{equation}\label{eq:truepaths}
 p_\omega P^\omega\le\ell_\omega\one_{\Gcal} T,\qquad
 \sum p_\omega\ge1-4\chi.
\end{equation}
On each such path write $q=\bigotimes_v P^\omega_v$, $K'_e=P^\omega_e/q_e$ on the allowed pairs. Use as data
\begin{equation}\label{eq:stardata}
 t,1/\zeta,1/\chi,d,D_*,L,\Lambda_0,\log(1/\min_v a_v).
\end{equation}
Then we have the following.
\begin{enumerate}[label=(\alph*)]
\item $P^\omega/q$ has log cap $B'$ polynomial in \eqref{eq:stardata}, independently of $J$. The kernels satisfy \eqref{eq:ku} with excess $\zeta$ and exponent $J$, and \eqref{eq:powers} holds with $\rho\le\zeta/10$ and deficits at most $a_v/2$. We have
\[
 q_v\le\exp(P_*/a_v)\sigma_v,\qquad -\log p_\omega\le P_*/\min_v a_v ,
\]
where $P_*$ and the required $P_{\rm mix}$ are polynomial in \eqref{eq:stardata} and $J$.
\item On the support of $P^\omega$ there are nonnegative functions $b_e$ on mixed pairs and $b_{\rm o}$ on the whole system such that
\begin{align}
 P^\omega(b_e)&\le\zeta,\qquad P^\omega(b_{\rm o})\le\zeta,\notag\\
 \log K'_e&\le L_e+C_{\rm m}+b_e &&(e\text{ mixed}),\label{eq:mixfinal}\\
 \sum_{e\ \mathrm{old}}\log^+ K'_e&\le
          \log H+C_{\rm o}+b_{\rm o} .\label{eq:oldfinal}
\end{align}
The costs can be taken as
\[
 C_{\rm m}=\poly(t,1/\zeta,1/\chi,d,D_*),\qquad
 C_{\rm o}=\poly(t,1/\zeta,1/\chi,d,D_*,L).
\]
\end{enumerate}
\end{lemma}

\subsection{First use of the experiment}
\begin{proof}[Proof of \cref{lem:finish}]
First restrict $T$ to the event $T_O\le e^d\sigma_O H^0$, which
only concerns $O$ and holds on $\Gcal$. Apply \cref{lem:graph}
to its normalized projection on $O$ using all the pairs there,
rejection tolerance $\chi/100$ and starting log cap
$b=d+t^2\Lambda_0+1$ against $\sigma_O$. At accepted transcripts $h$
write $z_h$ for the probability including the original restriction,
$\ell_h$ for the likelihood and $P_h$ for the posterior on $O$.
The conditional law of the other positions is unchanged.
Write $s_h$ for the product of the singleton marginals of $P_h$,
and $G_h$ for the product of its pair kernels. We have
\[
 P_h\le e^{b+C}s_h,\qquad
 P_h\le e^{d+1+C}s_h H^0,\qquad
 C=\poly(t,\log(1/\chi)),
\]
by \cref{lem:graph}, using the optional bound with factor $H^0$.

For $O=\ve$ this preliminary experiment has a single path, with
both products equal to one. In general apply \cref{lem:pathent}
on the old positions, with no fixed positions,
input the normalized old law just used and $A=\sigma_O H^0$.
Use tolerance $1/20$ and require also $\int G_h\,ds_h\le2$
by graph deletion. Thus
\[
 \sum_h z_h P_h\Big(\log^+\frac{P_h}{s_h G_h}\Big)\le d+6.
\]
Indeed use the path probabilities conditional on the initial
restriction and multiply the bound by its probability. The input
log ratio is at most $d+1$, the mass $A(1)$ is at most 2, and
the negative part has mean at most 2 on each path.
We specify the precisions below.

At $h$ retain the points of $\Gcal$ also satisfying
\[
 P_h\le e^{d_1}s_hG_h,\qquad d_1=100(d+6)/\chi .
\]
For a path losing more than half its mass in these restrictions
discard the whole path. The initial restriction and the losses
from $\Gcal^c$ over all paths together cost at most $\chi$ before
discarding these paths. The loss from the last displayed test is
at most $\chi/100$. Discarding the indicated paths at most doubles
these losses. On each remaining path write $P_h^0$ for the normalized
law of the retained points, including $X$ and the private positions.
In particular
\begin{equation}\label{eq:prestart}
 P_h^0\le2\one_{\Gcal}\,P_h T(dX\mid O)
                                \prod_i T(dB_i\mid X,Y_i).
\end{equation}

\subsection{The experiment on all positions}\label{sec:source}

Run \cref{lem:graph} on $P_h^0$ using all allowed pairs, with
$\rho=\zeta/10$, rejection tolerance $\chi/10$ and starting product
reference $\sigma^h=s_h\otimes\sigma_X\otimes\bigotimes_i\sigma_{B_i}$.
Write $u$ for the transcript with likelihood $k_u$.
Use the resulting posterior $P^\omega$ at $\omega=(h,u)$, weighted
by the probability $p_\omega$ including all restrictions, and
$\ell_\omega=\ell_h k_u$. Thus $p_\omega P^\omega$ equals
$T\ell_\omega$ restricted to the points retained at $h$.
This gives \eqref{eq:truepaths}, even after the further rejection
of conditional probability at most $\chi/10$ below. The point
restrictions in \eqref{eq:prestart} need not be queries. The
decision tree at $h$ is determined by $h$ and the original data,
so all its likelihoods can be used on the entire space, with sum
one when rejections are included.

By \eqref{eq:starpoint}, \eqref{eq:prestart} the starting log cap
against $\sigma^h$, and hence the final cap $B'$ against $q$,
are polynomial in \eqref{eq:stardata} independently of the power
deficits. Take $L'$ above these bounds and all pair log caps,
including those of $K'_e$ and the factors of $G_h$. Put
\[
 T_0=10(B'+1+\log(1/\zeta)),\qquad K_0=100(t+1)^2/\chi .
\]
Take $H'$ sufficiently large polynomially in $t,L',T_0$ that graph
upper deletions with at most $t^2$ factors of log cap $L'$ and two
additional masks scaled by $e^{T_0}$ have total additive cost at most
one with multiplier 10 per deletion. Use deficits
$\rho a_v/(1000(H'+J+1))$ in this last experiment. Thus the $K'_e$
have the stated tests and also tests at exponent $H'$. The log costs
of $q_v$ against $\sigma_v^h$ are at most $P_1/a_v$ with $P_1$
polynomial in \eqref{eq:stardata} and $J$.

In the first experiment take the multiplier excess sufficiently small
inverse polynomially in $t$ for \cref{lem:pathent} and graph deletion.
Use deficits $a_v/F$ with $F\ge100(P_1+H'+10)$ sufficiently large
for these applications as well. By \eqref{eq:pcaps} the log of
one plus the negative log transcript probability adds at most a
polynomial in the stated data and $\log F$ to the sharp requirements.
Thus a polynomial $F$ suffices. This proves the remaining assertions
of (a) by \eqref{eq:pcaps} in both experiments, since we kept at
least half the mass at each retained $h$.

At the final marginals $q$ the factors of $G_h$ have graph upper
tests with multiplier 10 and exponent $H'$. Indeed layer the two
restricted density changes as in \eqref{eq:powershift}, retaining
the powers of the new set masses and incurring an extra multiplier
at most $\exp(2P_1/F)$. Split at side masses $e^{-2H'-10}$,
using the powers also on the small sides. For
$P_{\rm mix}\ge 100(P_*+H'+10)$ this argument gives the same
tests for the factors in \eqref{eq:privatepowers}, using the entire
change from $\sigma$ to $q$.

\subsection{Bounding the price increases}

For the old edges, \eqref{eq:prestart}, the bound on $P_h$
using $H^0$, and \eqref{eq:starpoint} give
\[
 P_h^0\le \exp(10(t+1)^2(1+d+C+L+D_*))\sigma^h H.
\]
Apply the optional estimate of \cref{lem:graph} with $V=H$ to get
\[
 P^\omega\le e^{C_1} qH,\qquad C_1=\poly(t,1/\zeta,1/\chi,d,D_*,L).
\]
Put
\[
 W=\prod_{e\ \mathrm{old}}\max(1,K'_e),\qquad
 C_{\rm o}=C_1+10(t+1)^2+\log(1/\zeta),\qquad
 b_{\rm o}=(\log W-\log H-C_{\rm o})_+.
\]
By expanding $\prod_{e\ \mathrm{old}}(1+K'_e)$ and using graph upper deletion we have $\int W\,dq\le 2^{t^2}(10^{t^2}+1)$. Since $b_{\rm o}H\le e^{-C_{\rm o}} W$ on the support of $P^\omega$, this gives $P^\omega(b_{\rm o})\le\zeta$ and proves \eqref{eq:oldfinal}.

For a mixed edge $e$ take its endpoint $v$ in $O$.
Use \cref{lem:partition} in the last experiment, separating $v$
from the other positions. To give the starting upper bound, use
\eqref{eq:prestart}, $P_h\le e^{d_1}s_h G_h$ on the retained
points and \eqref{eq:starpoint} for $X$. Use \eqref{eq:starpoint}
also for the private variables of neighbour $i$ if $v=Y_i$.
Leave all other private conditionals unchanged.
The crossing factors $A_f$ are now the factors of $G_h$ incident
with $v$ and the $U_f$ incident with $v$. The initial measure at
$v$ is $s_{h,v}$. On the other side start with
\[
 s_{h,-v}G_{h,-v}\one_{\{\int U^0_{-v}d\sigma_X\le2\}}\,
                     \sigma_X U^0_{-v}
\]
times the unchanged conditional probabilities. If $v=Y_i$ include
also $\one_{\{\int H^i d\sigma_{B_i}\le2\}}\sigma_{B_i} H^i$.
These two indicators are valid on the retained support by
\eqref{eq:omit0}. The complementary mass is at most 8 by integrating
first the private variables, then $X$, then the remaining graph
on the old positions by upper deletion. The starting constant is
at most $2e^{d_1+2d}$. Use $K=K_0/8$ in \cref{lem:partition}.
Outside total conditional probability at most $\chi/10$ over
the indicated partitions, we get, with $\partial$ their respective
boundaries,
\begin{equation}\label{eq:isolate}
 P^\omega\le e^{C_3}\Big(\prod_{f\in\partial} A_f\Big)(R_1\otimes R_2),
 \qquad R_1(1),R_2(1)\le K_0 ,
\end{equation}
where $C_3=\poly(t,1/\zeta,1/\chi,d)$.

First restrict each $R_i$ in \eqref{eq:isolate} to the support of the corresponding part of $q$, which preserves the bound since $P^\omega\ll q$. Next restrict to points where both densities against these parts are at most $e^{T_0}K_0$. The loss in $P^\omega$ is at most $2e^{B'-T_0}$ by Markov in $q$. Take
\[
 b_e=(\log K'_e-L_e-C_{\rm m})_+,\qquad
 C_{\rm m}=C_3+D_*+10(t+1)^2+2\log K_0+\log(10/\zeta).
\]
The omitted points cost at most $2B'e^{B'-T_0}$ in $P^\omega(b_e)$. On the retained support $b_e U_e\le e^{D_*-C_{\rm m}}K'_e$ by \eqref{eq:starpoint}. In the resulting integral against $R_1\otimes R_2$ delete $K'_e$ and all the $A_f$ on the other crossing edges. Each has the specified test in $q$, since the other crossing edges are old or covered by \eqref{eq:privatepowers}. For clarity, use as the two extra masks the restricted densities of $R_1,R_2$ divided by $K_0$, of integral at most 1 and bounded above by $e^{T_0}$. Each crossing edge meets each mask in just one position. The integral is therefore at most $K_0^2(10^{t^2}+1)$. Thus
\[
 P^\omega(b_e)\le 2B'e^{B'-T_0}+
       e^{C_3+D_*-C_{\rm m}} K_0^2(10^{t^2}+1)\le\zeta .
\]
This proves \eqref{eq:mixfinal} and the lemma.
\end{proof}

\section{Transferring the energy}\label{sec:transfer}

\subsection{What a transfer must achieve}
At the input a block of \cref{sec:opt} contributes its old
positions and one selected future to the system of \cref{sec:star}.
We select the future once per block by a rule depending only on
its unpenalized minimum. In this section $Q$ denotes the projection
of that minimum on the old positions and this one future. The full
minimum is denoted $\mathfrak Q$ and its energy by $E$. We use
$X$ and $Y_i$ as in \cref{sec:star} for the selected futures.
At the output we construct full trials by taking $m$ independent
copies of the selected future conditionally on the old positions,
with equal priors on all copies. The first future of each trial is
used for the subsequent pair comparison.

All blocks have common $\beta,g,\eta$ and $B_{\rm o}$, with $m_l\ge 2$. Each has energy $E_l\le D$ at an unpenalized minimum. The bounds on $t$ include the sum of the multiplicities. A shared arm can use the larger of the two endpoint log allowances $L_e$. We always identify shared positions in the same underlying space, although the laws on it need not initially be the same.

We call a subset of values of a pair or a position a screen if subsequent applications are required to use only values in the subset. We give a rule assigning to each arm at its selected future a screen determined by that block alone. These screens are stored for subsequent use when that block is a neighbour. A transfer allows prescribed new coefficients $0<\alpha'_v<\beta/2$ on each slot, identical at a shared position in the target blocks, and equal on all futures within a block. It uses the new incidence allocations $\alpha'_v/t$ and leaves the multiplicities unchanged. The new priors are chosen in the transfer. A trial consists of a probability supported on the given hard conditions with any indicated additions, together with admissible price templates at the new priors. In a simultaneous transfer the priors on shared positions agree.

\begin{proposition}[Transfer]\label{prop:transfer}
Fix $0<\Delta,\epsilon_{\rm one},u<1/100$. The following assertions hold for the scales given below.
\begin{enumerate}[label=(\alph*)]
\item In a single block there is a trial at the new coefficients and new priors with energy at most $E+\epsilon_{\rm one}$.
\item For a block designated as centre, either there is a new single-block trial of energy at most $E_0-\Delta_0$ at \emph{unchanged} coefficients, or each specified arm screen has failure mass at most $u$ in its $Q_{0,e}$ law. In fact the screens in the latter case have combined failure at most $2t u_*$ for the $u_*$ specified in the proof, small enough for (c). Here $\Delta_0>0$ and $1/\Delta_0$ is polynomial in $t,D,1/\beta,1/\Delta,1/u$.
\item In the latter case suppose each $Q_{0,e_i}$ is supported on the stored screen of neighbour $i$ at $e_i$. Suppose also that
\begin{equation}\label{eq:incoming}
 Q_{0,Y_i}\le e^{R_i}\nu^i_{Y_i}
\end{equation}
for the smoothed future reference of that neighbour, and its input rectangle tests allow an exceptional change at that future of size $R_i+10$. Then there are simultaneous trials with sum of energies at most $\sum_l E_l+\Delta$. Their probability marginals on each $e_i$ agree exactly across the two blocks. The trial at $i$ additionally satisfies the new screen of the centre on $e_i$. The only additional hard conditions required at the neighbour are this pair screen between its tag $X$ and every one of its futures.
\end{enumerate}
In all three cases the mixed log allowances may be increased by an additive $C_{\rm inc}$ per affected edge. The old log cap stays fixed. For (a),(b) the new priors at each $v$ are bounded above by $\exp(P/\alpha'_v)\nu_v$, using $\alpha'_v=\alpha_v$ in (b). In (c) this holds using the centre's $\nu_v$ on the centre positions, including all the shared ones, and the respective neighbour's $\nu_v$ on its private positions. All prior bounds at a future apply to every output copy, relative to the same indicated input law.

Here are the scale conventions for the proposition. Put
\[
 \mathcal R=(t,D,1/\beta,1/\Delta,1/\epsilon_{\rm one},1/u).
\]
One can take $C_{\rm inc}=\poly(\mathcal R)$. The requirements on $g,B_{\rm o}$ can be met with $1/g,B_{\rm o}$ polynomial in $\mathcal R,L$, and one may require $g$ still smaller by a polynomial factor. More explicitly, it suffices that
\begin{equation}\label{eq:gchoice}
 g\le 1/\poly(\mathcal R,L),\qquad
 B_{\rm o}\ge \poly(\mathcal R,L)/g
\end{equation}
where $\Lambda$ bounds the absolute log caps of \cref{sec:opt}. The reciprocal multiplier tolerances for the input fits are polynomial in $\mathcal R$. The other ordinary accuracy exponents and $P$ can be taken polynomial in
\begin{equation}\label{eq:transferdata}
 \mathcal R,\Lambda,B_{\rm o},L,\ \max_{v}\log(1/(\alpha_v\alpha'_v)),\
 \max_i\log(2+R_i).
\end{equation}
Here maxima cover the relevant blocks, and an empty maximum may be replaced by 1. This uses \eqref{eq:recthyp} at the needed ordinary exponents and the stated exceptional changes. No bound on the change of the neighbour's old $X$ is required in \eqref{eq:incoming}. For (c) with at least one neighbour, we make the separation assumption at the centre positions, and on the private positions and selected future of each neighbour
\begin{equation}\label{eq:alphaenter}
 \alpha_v^i+\eta\le \beta\alpha'_v/P
 \qquad\big(i=0\ \text{or}\ (i>0\ \text{and}\ v\in B_i\cup\{Y_i\})\big)
\end{equation}
with $P$ sufficiently large polynomially in \eqref{eq:transferdata}. The superscript $i$ denotes the input coefficient in block $i$. The only incidence excluded among the positions in the joint experiment is the old $X$ in each neighbour.
\end{proposition}

We build a joint source by using the centre law and then the neighbours' conditional laws given the common pairs. An experiment on this source gives the new priors and trials. The main point of using the last experiment in \cref{sec:source} is that the new priors are the \emph{actual} singleton marginals of the trials and we have accurate upper tests for their actual pair kernels. Thus \eqref{eq:givenfields} bounds the expected log density for any product of fields with the indicated upper tails and normalization. We will apply it to the likelihood of the experiment times each of two measures built from the input.

\subsection{A score and the stored screens}
Suppress the block index. For the moment let $Y$ be any one
future and $Q=\mathfrak Q_{O,Y}$, with $\Gamma$ the graph product
on these positions only. Set
\[
 B_1=\prod_{i\in O}K_{iY},\qquad A_0=\Gamma,\qquad
 A_1=Q_O\,\nu_Y B_1,\qquad r_j=\log(Q/A_j),
 \]\[
 J_Q=r_0+(m-1)r_1+g\sum_{f\sse O,\ |f|=2}\log^+ K_f .
\]
These raw products may be unnormalized. We evaluate the logs on
the positive support of $Q$. Average $Q(J_Q)$ over the $m$ choices
of future. By \eqref{eq:independent} the result is exactly
\[
 \mathfrak Q(\log(\mathfrak Q/\Gamma_{\rm full}))
                  +g\mathfrak Q\Big(\sum_{f\sse O,\ |f|=2}\log^+ K_f\Big).
\]
Indeed the old log ratio $\log(\mathfrak Q_O/\Gamma_O)$ occurs
once in each summand, and the remaining conditional ratio $r_1$
occurs $m$ times. Select a future minimizing $Q(J_Q)$. This
one choice serves all its arms. Write $j_e=\E_Q[J_Q\mid e]$
on each such arm $e$. For an arbitrary inverse polynomial tolerance
$\epsilon_0$ we can ensure
\begin{equation}\label{eq:Jmean}
 Q(J_Q)\le E+2t^2 g+\epsilon_0,\qquad Q_e((j_e)_-)\le\epsilon_0 .
\end{equation}
The first inequality follows from \eqref{eq:Gcomp} and
\eqref{eq:lowerold} on the full block.

For the second inequality we verify that $\norm{(A_j)_e-Q_e}_1$
can be made as small as required. For $A_0$ use the rooted graph
estimate after \cref{lem:pair-star} and smoothing. For $A_1$, take
any mask $f$ on $e=iY$. The signed estimate after
\cref{lem:pair-star} with centre $Y$ and leaves $O$, starting with
$i$, gives
\[
 \left|\int f B_1\,d\nu_Y-\int f K_{iY}\,d\nu_Y\right|\le\delta
\]
outside a set $U$ of $\nu_O$-mass $e^{-J}$, for any required small
$\delta$ and large $J$. By integrating \eqref{eq:euler} and using
\cref{lem:calibrate}(b) we have
\[
 \mathfrak Q(U)\le e^{C_0}W(U)^{1-\beta}
 \le e^{C_0}(2e^{t^2\Lambda-J}+e^{-J})^{1-\beta}
\]
at ordinary precision $J$. Taking $J=100(C_0+t^2\Lambda+\log(1/\delta)+10)$
pays the cap $2e^{t\Lambda}$ on $U$. Integrate the signed estimate in
$Q_O$. The second integral averaged in $Q_i$ differs from its average
in $\nu_i$ by at most $2\gamma$ by the degree one property. Thus
$|(A_1)_e(f)-Q_e(f)|\le 2\delta+6\gamma$.
This works also with no old positions for the mass comparison,
when $A_1=\nu_Y$. In particular both $A_j$ have mass close to one.
The multiplier costs here depend only on $t,1/\delta$.
For the claimed bound on $(j_e)_-$, the conditional mean of $r_j$
is at least $-\log((A_j)_e/Q_e)$ by nonnegative conditional divergence.
The integral of the positive part of $\log((A_j)_e/Q_e)$ under $Q_e$
is at most the stated marginal distance.

The score test for an arm to be used later is
\[
 j_e\le E+s_*
\]
with $s_*$ chosen below. We first describe the argument with these tests already imposed at the neighbours. In part (c) use all the specified outgoing screens, allowing them total failure at most $\chi/10$ in $Q_0$ for a loss parameter $\chi\in(0,1/100)$. Write $Q_l$ for the input laws with block index $l$ and $S_i^{\rm sep}=Q_{0,e_i}$. Put
\begin{equation}\label{eq:T}
 T=Q_0\prod_{i=1}^r Q_i(dB_i\mid e_i),\qquad
 h_0=1,\qquad h_i=S_i^{\rm sep}/Q_{i,e_i}.
\end{equation}
The ratios are zero off the indicated denominator supports and the stored screens require $Q_{i,e_i}>0$. The marginal of $T$ in block $l$ is $h_l Q_l$.

We will prove for any required $0<\epsilon<1/100$ the existence of joint trials with
\begin{equation}\label{eq:targetsum}
 \sum_l \Vcal_l'(S_l,M_l')\le\sum_l (h_lQ_l)(J_{Q_l})+\epsilon,
\end{equation}
assuming each expectation on the right is at most $D+1$. We use this also for a single block with no neighbours or outgoing screens. Use $h_0=1$ for (a). For (b) take $T=h_0Q_0$, conditioning $Q_0$ on an event on just one arm with probability at least $p_0$ specified below. On this event we impose the tests (i)--(iii) below at that arm, but we need not assume the score test.

For \eqref{eq:targetsum} choose $\chi,\zeta$ sufficiently small inverse polynomially in $t,D,1/\epsilon$, using the allowances in \eqref{eq:maintrans} below. Include the following tests on a stored arm $e$, in addition to the score test. All of them together can have failure probability at most any required inverse polynomial $\delta_*$ under $Q_e$.
\begin{enumerate}[label=(\roman*)]
\item Require
\[
 Q_e>0,\qquad
 (A_0)_e,(A_1)_e\le(1+\zeta)Q_e,\qquad \widetilde Q_e\le2Q_e .
\]
These hold off small sets by the marginal estimates above. We will control the terms involving $h_l$ without an upper bound on this ratio.
\item Require the bounds \eqref{eq:inputcaps} for all the pairs of the one-future projection to hold except on conditional probability at most $\chi/(100t)$ given this pair value. Apply \cref{lem:discount} first with failure allowance $\delta_*\chi/(1000t)$ and then Markov.
\item In a neighbour's notation the arm joins $X$ to its future $Y_i$. The old product $H^i$ is the product of its old $K$ factors on $\{X\}\cup B_i$. Require
\[
 \int H^i\,d\nu_{B_i}\le2 .
\]
The measure on $B_i$ here and below is the neighbour's smoothed product law. The test follows off an arbitrarily small set from the rooted graph estimate after \cref{lem:pair-star} at root $X$, and $Q_{i,X}\le2\nu_X^i$.
\end{enumerate}

\subsection{The input to the experiment}
Take $\sigma$ to be the smoothed product references of the
centre on its positions and of the neighbours on their private
positions. For $H_e^l,U_e$ take the $K_e$ of the corresponding
block, using the centre kernel on $XY_i$. At a private arm $jY_i$
of a neighbour replace the factor by zero when
$\nu^0_{Y_i}>2Q_{0,Y_i}$. Superscript 0 denotes the centre.
Take $\Lambda_0=\Lambda$.

For \eqref{eq:privatepowers} on $XY_i$ use the smoothed powers after
\eqref{eq:mixedmask}. On $jY_i$ layer the restricted density of
$\nu^0_{Y_i}$ against $\nu^i_{Y_i}$. On the indicated restriction
this density is bounded by $2e^{R_i}$ by \eqref{eq:incoming}.
As in \eqref{eq:powershift} this keeps the powers of the new set
masses with extra multiplier at most
$\exp((\alpha^i_{Y_i}+\eta)(R_i+1)/\beta)\le2$
by \eqref{eq:recthyp}. The requirements on the deficits follow
from \eqref{eq:alphaenter} as checked below.

We verify \eqref{eq:starpoint}, \eqref{eq:omit0} on a set $\Gcal$
of $T$-mass at least $1-\chi$. Impose the indicated restrictions at
$Y_i$, costing $O(t\gamma)$, and all the outgoing screens.
Impose \eqref{eq:inputcaps} at every block, using (ii) in a
neighbour or in the conditioned single block and the unconditional
centre estimate with failure at most $\chi/100$ otherwise.
In particular
\begin{equation}\label{eq:oldH}
 \sum_l\sum_{e\sse O_l}\log^+ H^l_e\le B_{\rm o}/2
\end{equation}
if $B_{\rm o}\ge\poly(t,D,1/\beta,1/\chi,1/\delta_*)/g$.
The individual mixed bounds in \eqref{eq:starpoint} hold with $D_*$
polynomial in $t,D,1/\beta,1/\chi,1/\delta_*$.

In each block $\int h_l\,dA_j\le1+\zeta$ for $j=0,1$ by (i) and the
small errors at the centre. Thus $r_j$ in $h_l Q_l$ has negative
tail below $-z$ of mass at most $2e^{-z}$. Since
$(h_lQ_l)(J_{Q_l})\le D+1$, each positive part of $r_j$ has mean
at most $D+1+2m_l$. Require $|r_j|\le d_0$ simultaneously at all
these blocks. This costs at most $\chi/10$ in total for
$d_0=100t(D+2t+3)/\chi$.

At the centre write $O=O_0$. Then $r_0-r_1=\log(Q_{0,O}/\Gamma_O)$
and $r_1=\log(Q_0(dX\mid O)/(\sigma_X U^0))$.
In the conditioned single block let $h_O$ be the mean of $h_0$
given $O$ under $Q_0$. Require $h_O\ge\chi/100$ at additional
cost at most $\chi/100$ under $T$. This conditioning multiplies
the old law by $h_O$ and the conditional law by $h_0/h_O$,
both at most $100/(\chi p_0)$. Use $p_0=1$ in unconditioned
applications. At a neighbour divide $Q_i\le e^{d_0}\Gamma_i$
by $Q_{i,e_i}$. The base and factor on the separating pair
give $\widetilde Q_{i,e_i}\le 2 Q_{i,e_i}$ by (i).
This proves all the pointwise bounds in \eqref{eq:starpoint}
with $d=2d_0+\log(100/(\chi p_0))$.

Graph deletion gives $\int H^0\,d\sigma_O\le2$. In
\eqref{eq:omit0} the first bound holds by (iii). For each second
bound use graph deletion of the arms against the upper tail with $O$
retained. The failure mass in $\sigma_O$ can be made at most
$\exp(-10(d+t^2\Lambda+\log(10t/\chi)))$. The cost under $T$
on the preceding good event is below $\chi/(100t)$ by
\eqref{eq:starpoint} for $T_O$. This completes the verification.

\subsection{Setting prices from the new pair laws}
Apply \cref{lem:finish} with
\[
 a_v=\min\left(1,\min_{l,e\ni v}\frac{\alpha'_v}{t c_{l,e}}\right),
\]
using 1 for an empty inner minimum. Specify the sharp exponent there as $J_*$ to be chosen below. On any retained path $\omega$ take $P_l^\omega$ to be the block projections of $P^\omega$, using their actual singleton marginals as new priors. These one-future laws agree on the separating pairs and meet all the original conditions with the stated screens, by \eqref{eq:truepaths}. Write $p=\sum p_\omega\ge1-4\chi$.

Use the new pair kernels $K'_e$ divided by $1+\zeta$ as templates, truncating down to the required caps. They are admissible by the power bound and the layer estimate after \cref{lem:graph}. Use $L_e+C_{\rm m}$ on the arms. By \eqref{eq:mixfinal} the loss in expected log template due to truncation on one arm is at most $\zeta$. On old pairs the sum of these losses over all blocks is at most $\zeta$ by \eqref{eq:oldH}, \eqref{eq:oldfinal} if $B_{\rm o}\ge2C_{\rm o}$. Indeed, for a list of numbers $x_e$ the sum $\sum_e (x_e-B_{\rm o})_+$ is at most $(\sum_e (x_e)_+ -B_{\rm o})_+$.

In a single block abbreviate $P_l^\omega$ by $P'$, its product
of singleton marginals by $q$, and put
\[
 S_l^\omega=P'_O\prod_{a=1}^m P'(dY_a\mid O).
\]
This is our full trial. Its hard conditions hold because they were
imposed on the one-future projection and are identical at every
future. Repeat the new future prior $q_Y$ and each new arm
template $m$ times. The support restriction from a prior always
uses the current prior of that copy. The full divergence from the product of new
priors is $D_0+(m-1)D_1$, where locally in this argument
\[
 D_0=\kl(P'\Vert q),\qquad D_1=\kl(P'\Vert P'_O q_Y).
\]
All singleton divergences vanish. Write
\[
 I^*=\sum_{e\sse O,\ |e|=2} I_{P'}(e)+
                        m\sum_{i\in O} I_{P'}(iY).
\]
At the full trial the optimized ordinary fit in \eqref{eq:fit0}
is at least $I^*-\zeta$. Use all the new pair kernels as its
predictor, including each arm at all $m$ positions. Upper graph
deletion bounds the unshifted normalizer by $1+\zeta/2$ at
sufficient precision. Shift the logs down by the caps to make them
nonpositive, paying $\eta t^2 B'\le\zeta/2$ where $B'$ is the
posterior cap from \cref{lem:finish}(a). Here and below zero
kernels on null events are treated by limits.

Write
\[
 \bar R_0=D_0-\sum_e I_{P'}(e),\qquad
 \bar R_1=D_1-\sum_{e\ \mathrm{mixed}} I_{P'}(e),
 \qquad \bar R=\bar R_0+(m-1)\bar R_1 .
\]
The first sum includes all pairs on this one-future projection.
The price sum is at least
$\beta I^*-g\sum_{e\sse O,\ |e|=2}I_{P'}(e)-O(t^3\zeta)$
by the cap bounds above. Therefore by \eqref{eq:value2}
\[
 \Vcal_l'(S_l^\omega,M_l')
 \le D_0+(m-1)D_1-I^*+g\sum_{e\sse O,\ |e|=2} I_{P'}(e)+O(t^3\zeta).
\]
Write $\bar R^{(l)}$ for the residual $\bar R$ of block $l$. Summing and
using \eqref{eq:oldfinal} on the old pairs gives
\begin{equation}\label{eq:trialexpand}
 \sum_l \Vcal_l'(S_l^\omega,M_l')
 \le\sum_l \bar R^{(l)}+g P^\omega\Big(\sum_l\sum_{e\sse O_l}\log^+ H_e^l\Big)
          +g C_{\rm o}+O(t^4\zeta).
\end{equation}
Here $P^\omega(\log K'_e)=I_{P'}(e)$, and the $H_e^l$ are the
original $K_e$. We next bound $\bar R$ in each block.

\subsection{Following the conditional likelihoods}
For a fixed transcript assign the query likelihood factors to the blocks containing their arguments, assigning each factor just once. Their product on the full system is $\ell_\omega$. Integrate the factors outside block $l$ conditionally on that block in the original source $T$, and multiply by the factors in $l$. Denote the function obtained by $\psi_l^\omega$. It is a product of masks on allowed scopes in $l$. All query masks are extended to the common alphabets with complementary probabilities for their two outcomes. At the centre each external block is integrated separately given its pair. At a neighbour the entire exterior is integrated given its one separating pair. This is true even for adaptive queries since we use the choices specified on the fixed path. On null pairs fix arbitrary exterior conditional probabilities with the same decomposition, common to the paths. In particular
\begin{equation}\label{eq:pathlaw}
 p_\omega P_l^\omega\le h_l Q_l \psi_l^\omega,\qquad
 \sum_\omega \psi_l^\omega\le1
\end{equation}
by \eqref{eq:T}, \eqref{eq:truepaths} and the full likelihood identity including rejected paths. The second inequality holds on the whole local space. The arbitrary point exclusions in \cref{lem:finish} are used only on the left of the first inequality.

Apply \cref{lem:pathent} twice to \eqref{eq:pathlaw} in each
block. Suppress the block index and set
\[
 P=hQ,\qquad A=hA_j
\]
with $j=0$ for no fixed positions, $j=1$ for $O$ fixed.
In the second application collect all masks on old positions only
into the single scope $O$. We have
$A(1)\le1+\zeta$ by (i) and the centre estimates. At the centre
$h=1$ or $h\le1/p_0$ on a single arm, so $A$ has the required form.

At neighbour $i$ on the separating pair $e=XY_i$ write $Y=Y_i$.
Use superscript 0 for the centre, with unmarked symbols belonging
to the neighbour. Wherever $h>0$, by screen (i),
\[
 C(x,y):=\frac{h K_e\nu_X\nu_Y}{\nu_X^0\nu_Y^0}
 =\frac{\widetilde Q_e}{Q_e}\,
   \frac{S_i^{\rm sep}}{\nu_X^0\nu_Y^0}
 \le4e^\Lambda ,
\]
since $S_i^{\rm sep}$ is the centre's actual pair law. Take
$C=0$ where $h=0$. For $hA_0$ use bases $\nu_X^0,\nu_Y^0$
and factor $C$ instead of $K_e$. For $hA_1$ write
\[
 hK_e Q_O\nu_Y
 =C\,\frac{Q_X}{\nu_X}
       \big(\nu_X^0 Q(dB_i\mid X)\big)\nu_Y^0 .
\]
The parenthesized measure is a probability on $O$, using arbitrary
probability conditionals at null arguments. Use $C Q_X/\nu_X$ as
the factor on the separating pair, with $Q_X/\nu_X\le 2$.
Thus the log cap in \cref{lem:pathent} can use
$\Lambda+\log(8/p_0)$ throughout, without a bound on $h$.

In \eqref{eq:spent} the left side for $j$ is the weighted sum
of the residuals $\bar R_j$, and $\log(P/A)=r_j$.
By \eqref{eq:pathlaw} the missing submeasure from $P$ has mass
at most $4\chi$. Restoring it on the right costs at most
$4\chi\log(e/\chi)$ by the negative tail estimate for $r_j$.
Thus
\[
 \sum_\omega p_\omega\bar R_j\le(hQ)(r_j)+
          4\chi\log(e/\chi)+4\chi+3\zeta .
\]
For the nonnegative old log
sum we can restore the original mass directly. Inserting the result
into \eqref{eq:trialexpand} gives
\begin{align}
 \sum_\omega p_\omega\sum_l\Vcal_l'(S_l^\omega,M_l')
 &\le\sum_l(h_lQ_l)(J_{Q_l})\notag\\
 &\quad + O\left(t^4\left[\chi\log(e/\chi)+\zeta+
         g C_{\rm o}\right]\right).\label{eq:maintrans}
\end{align}

For \cref{lem:pathent} each block projection has log cap $B'$
against its product priors by \cref{lem:finish}(a). Take the
precision parameter in \cref{lem:finish} to be $\zeta_f\le\zeta$,
sufficiently small inverse polynomially in $t,1/\zeta$, for both the
upper tests and the price estimates. Keep $\zeta$ as the error allowed
in \cref{lem:pathent}. The required sharp exponent $J_*$
is polynomial in
\[
 t,1/\zeta,B',\Lambda,\log(8/p_0),\log(2+P_*/\min a_v).
\]
Here $B'$ is independent of $J_*$, and $P_*$ is polynomial
in \eqref{eq:stardata} and $J_*$. As $1/a_v\le t^2/\alpha'_v$,
these requirements use at most a polynomial in
\eqref{eq:transferdata} and $\log(2+J_*)$.
Thus we can use $J_*$ polynomial in \eqref{eq:transferdata}.
This also bounds $P_{\rm mix}$ polynomially in the same data.
Since $a_v\ge\alpha'_v/t^2$, taking $P\ge t^2 P_{\rm mix}$
in \eqref{eq:alphaenter} suffices for \eqref{eq:privatepowers}.

Take $\chi,\zeta$ small enough that the first two errors and $4\chi t(D+1)$ are sufficiently small compared to $\epsilon$. The remaining errors can then be paid by the choices of the discounts, in particular \eqref{eq:gchoice}. Divide by $p\ge1-4\chi$, using the assumed upper bounds on the input expectations. This proves \eqref{eq:targetsum} on some retained path.

\subsection{Forcing high-probability pair screens}
\begin{proof}[Completion of the proof of \cref{prop:transfer}]
For part (a) use \eqref{eq:targetsum} with no neighbours and $\epsilon=\epsilon_{\rm one}/3$, using \eqref{eq:Jmean}. For part (c) take $\epsilon=\Delta/4$ and $s_*=\Delta/(10^3t)$. In view of \eqref{eq:Jmean} and the score screens this gives the required sum estimate as long as the total centre screening failure is at most $\chi/10$. Fix the loss tolerance $\chi$ of this latter application first. Put $u_*=\min(u/4,\chi/(10^4 t))$. We explain why a single-block improvement is possible if any designated screen fails too often.

For that block fix a mixed pair $e$. In \eqref{eq:Jmean} take $2t^2g+\epsilon_0\le u_*s_*/32$. If $Q_e(j_e>E+s_*)\ge u_*$, then
\[
 Q_e((E-j_e)_+)\ge 31u_*s_*/32 .
\]
The set $j_e\le E-u_*s_*/4$ has mass at least $u_*s_*/(2(D+1))$, since outside the set the deficit is at most $u_*s_*/4$ and on it the integral of $(j_e)_-$ is at most $u_*s_*/32$. Impose the other screens of the construction, making their total mass loss less than $u_*s_*/(8(D+1))$. Condition $Q$ on the surviving event of this pair, of probability at least $p_0=u_*s_*/(4(D+1))$. Use the conditioned single-block version of \eqref{eq:targetsum} with $\epsilon=u_*s_*/16$. Since $(h Q)(J_Q)\le E-u_*s_*/4$, the improvement can be taken to be $\Delta_0=u_*s_*/8$. This proves part (b) if the high-score event occurs. Otherwise join the score test to the other pair and endpoint tests listed above, whose combined failure mass can be taken below $u_*$. The resulting screen fails with probability at most $2u_*$, which suffices for (c) even after summing over the designated arms. In particular the chosen joint trials satisfy the centre screens on the neighbours' new hard supports.

The order of these choices is important. The last, smaller tolerance $\epsilon=u_*s_*/16$ has its own smaller $\chi$ in the conditioned single-block calculation. There is no requirement to impose the high-probability outgoing screens in that calculation. Use the most stringent conditional failure demands and ratio precisions from the three applications when preparing the preliminary screens and choose $\delta_*$ small enough for their combined allowed cost. All these costs use inverse polynomials in $\mathcal R$ for failure probabilities and multipliers, and ordinary exponents polynomial in \eqref{eq:transferdata} for the input comparisons, by \cref{lem:calibrate}. In \cref{lem:finish} the increment $C_{\rm m}$ is polynomial in $\mathcal R$, whereas $C_{\rm o}$ may additionally pay $L$. Use the largest $C_{\rm m}$ as $C_{\rm inc}$, and take \eqref{eq:gchoice} to cover \eqref{eq:oldH}, $B_{\rm o}\ge 2C_{\rm o}$ and \eqref{eq:maintrans}. This is possible with polynomial $1/g,B_{\rm o}$. The prior shifts are those in \cref{lem:finish}(a). Each $1/a_v$ is at most $t^2/\alpha'_v$. Choose $\eta$ also small enough to pay the shift of the graph predictor at the trial, using $B'$ above. This is permitted in \cref{lem:calibrate}. This proves all assertions.
\end{proof}

\begin{corollary}\label{cor:proximity}
In part (c) independently reoptimize each block with the new priors, prices allowed up to the new caps, hard conditions as specified there, and penalties \eqref{eq:prox} of weight $\omega>0$ on the separating pairs at the first future of that block, centred at the trial pair laws. Write $\widehat E_l$ for the new energies, excluding penalties, and $\widehat Q_l$ for the optimizers. For any $\Delta'>0$, either some $\widehat E_l<E_l-\Delta'$, or
\[
 \widehat E_l\le E_l+\Delta+t\Delta'\quad\text{for all }l,\qquad
 \norm{\widehat Q_{0,e_i}-\widehat Q_{i,e_i}}_1
 \le 2\sqrt{2(\Delta+t\Delta')/\omega}\quad\text{for all }i.
\]
\end{corollary}
\begin{proof}
The trials have zero penalties. Thus the sum of new energies plus penalties is at most $\sum E_l+\Delta$. If no individual decrease exceeds $\Delta'$, the sum of all penalties is at most $\Delta+t\Delta'$. Apply the lower bound after \eqref{eq:prox} and use agreement of the trial pair laws.
\end{proof}

\section{Scores on copies of positions}\label{sec:pressure}

\subsection{Local products and trial costs}
Use an optimizer of \cref{sec:opt}, possibly with a penalty
\eqref{eq:prox}, with unpenalized energy $E\le D$. We again use
$Q$ for the full optimizer. Write $\Pcal_{\rm full}$ for the
product of its smoothed singleton laws, all allowed $K_e$, and
all allowed $F_f$. Absent interactions, including every interaction
using two futures, have weight 1. The count and calibration tolerances
are imposed directly on this optimizer, as specified below.

By \cref{th:product}, $\Pcal_{\rm full}$ has mass close to 1.
Its projections on the allowed scopes of sizes at most three are
close in $L^1$ to the corresponding $Q$ marginals. Indeed by upper
deletion they are dominated, up to small multiplier and additive
errors, by the product on just those positions. These measures
are $\nu_v,\widetilde Q_e,\Gamma_f F_f$, close to the desired
marginals. A one-sided bound and a bound on the difference of
total masses give the two-sided $L^1$ bound. Likewise the projection
onto any subset is close to its own product when that product has
the same near-unit mass estimate. In particular \cref{th:product}
allows triples containing two futures to be omitted.

We reserve the letter $Y$ for the first future. For use with
replication, put
\[
 d\Pcal_j=G(z)\prod_{a=1}^j U(z,y_a)\,d\nu_O(z)
                \prod_{a=1}^j d\nu_Y(y_a),
 \qquad G=G_0^{\rm gr} F_z,\qquad U(z,y)=B(z,y)F_y(z,y).
\]
Here the $j$ future positions are all copies of $Y$,
$G_0^{\rm gr}$ is the old graph product, $B(z,y)$ the product
of the arms, and $F_z,F_y$ the products of the old and mixed triple
factors. The symbol $B$ with arguments is separate from the middle
exponent $B$. We use the same notation on smaller systems and with
factors omitted. In particular $\Pcal_1$ is the induced product on
the old positions and $Y$.

Recall the pair score from \eqref{eq:pairscore} and introduce the triple score. We use
\begin{equation}\label{eq:scores}
 d_e=\beta\log K_e-c_e\log M_e^\dagger,\qquad d_f=\log F_f .
\end{equation}
A sum over actual positions counts each occurrence once.
In a \emph{weighted} score on a single future $Y$ each old term
has weight 1 and each mixed term weight $m$, the number of copies
it represents. We write $h_S$ for this weight on a one-future scope $S$.
Use the scores where defined on positive factors, giving $+\infty$ for zero templates there. Any undefined entries on a zero factor can be given value zero for clipping and tests, requiring positivity separately. In particular $M_e^\dagger>0$ on the $Q_e$ support.

Here is the basic upper comparison for trials. It will also apply with repeated types on distinct positions. Suppose that some positions have been copied, omitting factors that would contain two copies of the same position, and retaining the corresponding factors on the specified pairs and triples. We may omit additional factors, always keeping the host pairs of retained triples. New independent positions with no original interaction use template 1 and factor 1 on their pair. A repeated type uses its original $\nu_v$ and coefficient. We allow a change from $\nu_v$ to $\xi_v\le e^{R_v}\nu_v$ at copies of one type, with $\alpha_v R_v\le1$ and with pair upper tests holding at the changed laws. Different copies may use different changed laws. This includes distinct laws for the two groups of positions in \cref{prop:arrival}. The coefficients of the changed old copies may be increased to any values below $\beta/2$. No retained factor uses two positions of the changed type. This applies in particular to replacing copies of the first future by a new law $\xi$ in each occurrence. Some $b$ of the $m$ future positions may be made old,
leaving $m'=m-b\ge2$ continuing futures. On all these positions
use the original future coefficient, or increase the coefficients to
any values below $\beta/2$, keeping the same coefficient at all
continuing futures. Suppose $g t^2(L+2)\le1$ and $B_{\rm o}\ge L+1$.

\begin{lemma}\label{lem:weightedtrial}
Consider such a product measure with $m$ future positions before
the possible conversion. Let an event have mass at least $e^{-A}$
in it, $A\ge1$, and impose all requested hard conditions. Suppose
the sum of all retained scores on this event, counting each occurrence
once with its original coefficient, is at most $H_0$. Then there is
an admissible trial of energy at most
\begin{equation}\label{eq:weightedtrial}
 H_0+A+10(t+1)^3 .
\end{equation}
The trial uses the indicated priors and the original price caps on
copied pairs, with $B_{\rm o}$ on pairs that have become old and
log allowance zero sufficient on pairs of former futures. Here $t$
bounds the number of positions. Graph test multiplier tolerances are
inverse polynomial in $t$ and sharp exponents may be polynomial
in $t,\Lambda,D_F,A$. It suffices that $\eta t^3(\Lambda+1)\le1$.
\end{lemma}
\begin{proof}
Normalize the restriction to a probability $S$. Its divergence
against the product of new priors is at most $A$ plus the expected
sum under $S$ of the logs of all retained factors, since the density
is their product times the indicator divided by the mass of the event.
Use the retained graph product in \eqref{eq:fit0}, shifting individual
log terms down to be nonpositive. The total shift cost is at most
$\eta t^3(\Lambda+1)$, and the unshifted normalizer is at most 2
by upper deletion. In \eqref{eq:value2} a retained graph factor
therefore contributes $\beta\log K_e$ after the predictor has been
subtracted, whereas a triple contributes $\log F_f$.

Use the templates $M_e^\dagger$ on the copies, lowering their log caps back to the original ones by \eqref{eq:rebase} at cost at most $\sum_{v\in e}(b_{ve}/c_e)\log(1/\gamma)$ in the log of each template. For any further change $\nu_v\to\xi_v$ multiply the template by
$\exp(-(b_{ve}/c_e)\log^+(\xi_v/\nu_v))$ at the changed incidences. This only decreases the template relative to the exact rebasing rule and uses no lower bound on $\xi_v/\nu_v$. The ratios $b_{ve}/c_e$ in these formulas are the original ones. The price condition holds since they can only increase in the target problem. At each incidence the two adjustments cost at most
\[
 c'_e\frac{b_{ve}}{c_e}\big(\log(1/\gamma)+R_v\big)
 \le \frac{\beta+1}{t}
\]
in energy, since $\alpha_v\log(1/\gamma)\le\beta$, $\alpha_v R_v\le1$ and the target price coefficient $c'_e$ is no larger than the original one. In particular their total cost is bounded by $4(t+1)^2$. An arm later counted as old uses coefficient $\beta-g$ in place of $\beta$ per occurrence, with extra cost at most $g(L+2)$ since $\log M_e^\dagger\le L+2$. There is no such change on an original old pair. Drop the nonpositive singleton rebates. The remaining sum inside the expectation is exactly the stated score sum up to these costs, which proves \eqref{eq:weightedtrial}.
\end{proof}

In particular, if an event on the old positions and the first future has mass at least $e^{-A}$, we can require it on $m$ copies of this future. Conditional on the old tuple integrate the incident factors times the event, obtaining $f(z)$. The old base with its old factors has mass at most 2 by upper deletion. Thus Jensen gives integral at least $\exp(-m(A+1))$ for $f^m$ against that base. If the score at each single future with weights $h_S$ is at most $H_0$, the expanded score is the average of these weighted scores and obeys the same bound.

\subsection{An upper mean and a lower comparison}
Take any partition of the old positions into groups and include
one additional group consisting of all $m$ futures. Call these
groups roles in this section, including the future role. Each role $i$ has $a_i$ tags. Positions that are to be kept unchanged can be made separate singleton roles. For a comparison selecting a set $I$ of roles, retain all hard conditions whose scopes contain at most one tag in each role of $I$. Several tags of a role outside $I$ may occur in such a scope. When all roles are selected we call the resulting scopes retained scopes. Whenever a tag is copied, copy its actual unary, pair and triple requirements on retained scopes and its associated branch data. In particular any pair condition specific to an old tag travels
with that tag. The future role has no branch data. A change of
the future types leaves the tag conditions unchanged, since they
are imposed identically against every future.

In this section, retaining previous conditions under copying always means substitution of the copied types on all retained scopes. Discard the requirements specific to a discarded tag. A comparison selecting $I$ uses exactly $a_i$ tags in role $i$. For $i\in I$ all are copied from a single tag of that role. For $i\notin I$ they are kept at their original types. In a comparison we may keep extra factors on scopes meeting every changed role at most once. These impose no additional requirements on later optimizers. The trials use the $\nu$ priors and coefficients of their respective types and no changes of future multiplicity. For a prescribed $A_0\ge1$ put $A_I=A_0$ on nonempty selections and $A_\ve=1$. Call a comparison inexpensive if its energy is strictly less than $E-A_I$. In particular the empty selection keeps all the original conditions.

For a choice of one tag per role at a point of the original system define the \emph{replicated score} as the sum on retained scopes of the scores, using the chosen tag $a_i$ times and all others in role $i$ zero times. Thus a term on two different old roles has the further weight $a_i a_j$, for example. This is an evaluation of a sum at one point. An actual copying trial uses distinct variables and must be justified separately.

\begin{lemma}[Scores under replication]\label{lem:profiles}
Let $0<\theta<1/100$. Either there is an inexpensive comparison trial selecting at most three roles, or, off a set of $\Pcal_{\rm full}$-mass at most $\theta$, \emph{every} replicated score lies in
\begin{equation}\label{eq:replicated}
 [E-A_0-H_1,E-A_0+H_1],\qquad
 H_1=\poly(t,1/\theta)(1+A_0+\log(D+2)).
\end{equation}
On this same good set, all the original hard conditions hold, all the original factors and templates are positive, and
\begin{equation}\label{eq:scorefloors}
 d_e,d_f\ge-J,
 \qquad J=100\log(100t(D+2)/\theta).
\end{equation}
Moreover, on this set every original score using at least two tags in one role is at most
\begin{equation}\label{eq:localZ}
 Z=A_0+\poly(t,1/\theta)(1+\log(D+2)) .
\end{equation}
The required count, test and calibration multiplier tolerances have reciprocals polynomial in $t,D,1/\theta$. The middle exponent is polynomial in the same data and the sharp exponents can also use $\Lambda$. These choices use \cref{lem:face} and the assumptions of \cref{lem:weightedtrial}.
\end{lemma}

\begin{proof}
Starting with \emph{all} allowed pairs and triples, including those within roles, put $d_f^{[J]}=\log\max(F_f,e^{-J})$. Then
\begin{equation}\label{eq:scoremean}
 \sum_e Q(d_e)+\sum_f Q(d_f^{[J]})\le E+3 .
\end{equation}
Indeed, apply the entropy inequality to $D_0$ using the density
of $\Pcal_{\rm full}$ against the original priors with all $F$
factors floored as in $d_f^{[J]}$. Its mass is at most
$2(1+e^{-J})^{t^3}$ by expansion and upper deletion. Therefore
\[
 \sum_f Q(d_f^{[J]})
 \le D_0-Q(\log(\Gamma/\Pi))+\log 2+t^3 e^{-J}
 \le R+2
\]
by \eqref{eq:Gcomp}. Add \eqref{eq:lowerprice} to obtain
\eqref{eq:scoremean}.

The lower tail $d_e<-z$ under $\widetilde Q_e$ has mass at most
$e^{-z/\beta}$ by \eqref{eq:scoretail}, with an extra factor of
at most 2 under $Q_e$. For a triple the mass of $d_f<-z$ under
$\Gamma_f F_f$ is at most $2e^{-z}$ by the graph upper bound.
We also have, as in the proof of \cref{lem:discount},
\[
 \sum_e Q((d_e)_+)\le D+1+2t^2\beta\le D+20t^3.
\]

Here are details of the truncations. Use
\[
 D_1^*=10^6(t+1)^6(D+t^3+10)^3/\theta^2 .
\]
Clip each pair score to $[-J,D_1^*]$ and use $d_f^{[J]}$ at triples. Under $\Pcal_{\rm full}$ their sum has integral at most $E+5$ by \eqref{eq:scoremean} and projection agreement. Indeed clipping the lower pair tails under $Q$ costs at most $2e^{-J}$ per occurrence, and we take the projection $L^1$ errors smaller than $1/(10^4 t^4(D_1^*+D_F+J))$. On all original scopes require the stated positivity, supports and \eqref{eq:scorefloors} and the upper $d_e\le D_1^*$. By Markov on the positive parts, the tail estimates and projection agreement (increased as necessary), the total failure mass under $\Pcal_{\rm full}$ is at most
$\theta/[100(D+2+t^3(J+1))]$. Here we can make all the projection errors and $\delta$ arbitrarily small inverse polynomials in $t,D,1/\theta$, as required by the union bound, and use $(D+20t^3)/D_1^*$ for the upper pair tails. All conditions holding $Q$-almost surely on a given scope can be combined into one indicator on that scope.

For a set $I$ of roles and the choice of a tag in each, define $T_I$ starting from \emph{all} original scores. In every role $i\in I$ omit the scopes using two or more tags there, give its chosen tag multiplicity $a_i$ and the others multiplicity zero. Outside $I$ leave everything unchanged, including terms using two or more tags in such a role. Thus $T_\ve$ is the full score and selecting every role gives the replicated score.

Suppose no comparison in at most three roles is inexpensive. Put
\[
 \tau=\frac{\theta}{100(t+1)^6(D+2+t^3(J+1))},\qquad
 H_2=t^3\log(16/\tau)+11(t+1)^3 .
\]
For each $|I|\le3$ and fixed choice we claim that, except for $\Pcal_{\rm full}$-mass at most $\tau$ on the good set,
\begin{equation}\label{eq:profilelower}
 T_I\ge E-A_I-H_2 .
\end{equation}
If this failed, keep only the chosen tag in each selected role and all positions outside those roles. Test the strict reverse inequality and the good conditions on these surviving positions. The test depends only on them. Delete the factors involving omitted positions, first triples and then pairs. The test meets every deleted scope properly. By upper deletion at total multiplier at most 2 and error at most $\tau/4$, the mass in the remaining system exceeds $\tau/4$.

Duplicate each chosen tag into $a_i$ positions of its type in succession. Keep all copies of its incident factors and require the test on \emph{every} choice of one replica in each selected role. At each duplication the integral changes from $\int f\,d\mu$ to $\int f^{a_i}d\mu$, where $f$ integrates the position being duplicated with its incident factors and tests, and $\mu$ is the remaining product with mass at most 2 by upper deletion. Hence mass $p$ gives at least $p^{a_i}/2^{a_i-1}$. After at most three duplications the mass is at least $(\tau/16)^{t^3}$. The actual score equals the average of $T_I$ over all choices of replicas, since each surviving term uses at most one copy per selected role. This comparison retains every original condition using at most one tag in each selected role. Thus \cref{lem:weightedtrial} gives energy less than $E-A_I$, a contradiction.

There are at most $(t+1)^6$ tests in \eqref{eq:profilelower}. On the remaining set $T_\ve-E+1+H_2$ is nonnegative and has integral at most $12+2H_2$. Indeed the clipped sum has integral at most $E+5$, is at least $-2t^3 J$ everywhere and equals $T_\ve$ there. The omitted mass is at most $2(t+1)^6\tau$ and the total mass can be taken within $\tau$ of 1, with $-1\le E\le D$. By Markov, except on further mass at most $\theta/2$,
\[
 T_\ve\le E+H_3,\qquad H_3=100(2+H_2)/\theta .
\]
For each $|I|\le3$ choose its tags independently and uniformly. The mean of $T_I$ is $T_\ve$ minus the scores of the omitted scopes with repeated selected roles. It is at most $T_\ve+2t^3 J$ by \eqref{eq:scorefloors}. In particular for a single selected role $i$, the sum over all scores involving two or more tags of $i$ is at most $A_0+H_2+H_3$, by \eqref{eq:profilelower} and the identity for the mean. The floors on all other terms give \eqref{eq:localZ} with $Z=A_0+H_2+H_3+2t^3 J$. For a general selection with $|I|\le3$ each atom has probability at least $t^{-3}$. Thus by \eqref{eq:profilelower}, for all these choices,
\[
 |T_I-(E-A_0)|\le t^3(A_0+H_2+H_3+2t^3 J).
\]
Finally fix a choice in every role. As a function of the bits selecting $I$, $T_I-(E-A_0)$ is multilinear of degree at most three, since each summand uses at most three roles. Its value with all bits set is the sum over $|I|\le3$ of
$\sum_{I'\sse I}(-1)^{|I|-|I'|}(T_{I'}-(E-A_0))$ by inclusion--exclusion. This proves \eqref{eq:replicated} at the stated cost, since $\log(1/\tau)$ is bounded by $\poly(t,1/\theta)(1+\log(D+2))$.
\end{proof}

For applications, consider only choices of representatives in which
the first future $Y$ is selected for the future role. The replicated
score bound and the positivity, support and floor tests for the
terms used in these choices can be tested on the old arguments
and $Y$. By the projection
estimate at the start of this section they hold outside
$\Pcal_1$-mass $2\theta$, taking the projection error smaller than $\theta$. In these
assertions the factor $m$ on terms involving $Y$ is exactly $h_S$
in the weighted one-future score. We can project further when fixing
a representative in another role, dropping the other tags of that role.
In this projection only
the conclusions on the retained positions are used.

\subsection{The families of pair weights}\label{sec:weights}

We now define the families used in \cref{lem:split}. Use the
coefficient $\alpha_0$ of ordinary old positions in a post state,
with
\[
 \alpha_{\rm pkt}=10t\alpha_0<\beta/2,\qquad
 \rho_{\rm w}=(100t)^{-5},\qquad
 d_{\rm w}=2\alpha_0/\beta.
\]
Write $\Lambda\ge B_{\rm o}$ for a common graph log cap. Put
$H_{\rm w}=100(t+1)^3(\Lambda+2)$ and require
$d_{\rm w}\le\rho_{\rm w}/(1000H_{\rm w})$. These parameters
are chosen uniformly in \cref{sec:scales}.

For bases $\sigma,\tau$, let $\mathcal W_u(\sigma,\tau)$ consist
of all $0\le w\le e^{B_{\rm o}}$ such that $g\log w\le u$ on
positive entries and, for every rectangle,
\begin{equation}\label{eq:weightform}
 \int_{A\times B} w\,d\sigma d\tau
 \le(1+\rho_{\rm w})\sigma(A)^{1-d_{\rm w}}\tau(B)^{1-d_{\rm w}} .
\end{equation}
These families are increasing in $u$ and contain 1.
They impose no lower bound on the mean.

Such weights obey \eqref{eq:ku} at multiplier $1+2\rho_{\rm w}$
and exponent $H_{\rm w}$. Indeed if either mass is below
$e^{-2H_{\rm w}}$ the right side of \eqref{eq:weightform}
is at most $e^{-H_{\rm w}}$, and otherwise we lose at most
$e^{4H_{\rm w}d_{\rm w}}$ in removing the powers. Also
$M'=w/(1+2\rho_{\rm w})$ is a template with log cap $B_{\rm o}$
for two old positions with coefficients $\alpha_{\rm pkt}$.
The layer estimate after \cref{lem:graph} uses just the rectangular
power bound, and gives \eqref{eq:pricenorm} since
$\alpha_{\rm pkt}/(t(\beta-g))\ge 2d_{\rm w}$.

Consequently in \cref{lem:weightedtrial} we can insert such
weights on old pairs originally having unit factors and templates,
using the specified target priors and $\alpha_{\rm pkt}$ at both
ends. Include them in the measure for the mass hypothesis. Add
$u+1$ per inserted pair to \eqref{eq:weightedtrial}. Indeed we
can use $w$ as a graph factor in the predictor, since the upper
graph estimate still bounds its normalizer by 2 with these
multiplier and sharp tolerances. Use $M'$ directly at the target
priors. The resulting contribution on positive entries is
\begin{equation}\label{eq:weightscore}
 \beta\log w-(\beta-g)\log M'
   =g\log w+(\beta-g)\log(1+2\rho_{\rm w})\le u+1 .
\end{equation}

\subsection{Installing a certificate at one old role}\label{sec:insert}

Here we change a single role with $a$ tags, where no hard condition
uses two of those tags. Regard the other old positions as separate
singleton roles for \cref{lem:profiles}. All their previous
conditions are kept. Fix a designated tag $X$ of the role to be
changed, with coefficient $\alpha_X\le\alpha_0$. We will replace
this role by copies of $X$ with priors $\xi_j\le e^{R_X}\nu_X$,
$\alpha_X R_X\le1$. Let $Y$ be the first future.
Use $b,p_0$ of \eqref{eq:smallconstants}.

\begin{proposition}[Insertion]\label{prop:insert}
Fix $0<\delta_*<1/10$ and $d\ge1$. Either there is a comparison
of energy below $E-1$ keeping the previous conditions and possibly
replacing the chosen role by copies of one tag or the futures by
copies of one future, or both, or there is a set of $X$ values of
$\nu_X$-mass at least $1-\delta_*$ with the following property.

Use any allowed $\xi_1,\ldots,\xi_a$ on this set, and any product
$W'$ of pair weights at $d$ on this list. Write
$\lambda=\bigotimes_j\xi_j$. Let $F$ be a set of tuples
$x=(x_j)_{j=1}^a$ and let $H(y,x_j,x_k)$ be a forbidden event
indicator. Suppose
\begin{align}
 &\int_F W'\,d\lambda\ge e^{-d}/2,\label{eq:cert}\\
 &\int H(y,x_j,x_k)K_{XY}(x_j,y)K_{XY}(x_k,y)\,d\nu_Y(y)
        \le 5p_0\qquad(x\in F,\ 1\le j<k\le a).
 \label{eq:certfail}
\end{align}
Then there is a trial with the previous conditions copied from
$X$, the tuple in $F$ and none of the indicated failures at any
future. Its energy is at most
\begin{equation}\label{eq:insertcost}
 E+\big(1+\tbinom a2\big)d+\poly(t,1/\delta_*)(1+\log(D+2)).
\end{equation}
It uses $\xi_j$ and $\alpha_{\rm pkt}$ on the copies of $X$, the
$\nu$ priors on the other old positions and $\nu_Y$ on all $m$
copies of the first future. Outside the copies of $X$ the
coefficients are unchanged. The price caps are copied by type,
including $B_{\rm o}$ on every old pair. It suffices to take the
multiplier tolerances inverse polynomial in $t,D,1/\delta_*$,
with middle exponent polynomial in these quantities and ordinary
sharp exponents also allowing $\Lambda,d$. We use \cref{lem:face}
and the assumptions of \cref{lem:weightedtrial}.
\end{proposition}

\begin{proof}
Apply \cref{lem:profiles} with $A_0=1$ and
$\theta=b\delta_*/(100t)$. Its inexpensive alternative gives the
first conclusion, since the other old roles are singletons.
Otherwise take the representatives $X,Y$ and write $z$ for all
outside old positions. On $(z,y,x_j)$ let $c_1$ be the indicator
of the replicated score bound \eqref{eq:replicated} and the
conditions, positivity and floors on the terms used. In particular
the score has multiplicity $a$ on $X$ and $m$ on $Y$.

Use \cref{lem:attach} with tuple $(z,y_1,\ldots,y_m)$ where
the $y_k$ are copies of $Y$, and leaves $x_j$ of type $X$.
Take $h=1$ and $c=\prod_k c_1(z,y_k,x_j)$ for one leaf. Use all
original factors on the indicated positions meeting at most one
leaf and at most one future. All the upper tests and means hold
at the original bases for the factors present.

The first mean hypothesis holds by \cref{th:product}. For the
second, before changing the leaf law, consider the product with
one leaf. Its projection onto each $(z,y_k,x_j)$ is within
$\theta$ in $L^1$ of the induced product there, and likewise for
the projection of $\Pcal_{\rm full}$ onto $(z,Y,X)$, by the
projection estimates at the start of this section. So $c_1$
fails on mass at most $3\theta$ for each $k$. The projection of
the one-leaf product onto the leaf alone is within $\theta$ of
$\nu_X$. Thus after inserting $c$, this projection is still
within $4t\theta$ of $\nu_X$. Remove the points where its density
against $\nu_X$ is below $1-b$, at cost at most $4t\theta/b$.
Include also the screen of \cref{lem:face} for changes of the law
of $X$, with loss at most $\delta_*/2$. The upper tests now hold
with any of the allowed leaf laws.

Mark each future with forbidden event $H$ and use exponent
$d+a^2\Lambda+10$ in \cref{lem:attach}. By \eqref{eq:certfail}
we obtain mass at least $1/2$ for all the requirements at fixed
$x\in F$, outside an exceptional set of $\lambda$-mass at most
$e^{-d-a^2\Lambda-10}$. Since $W'\le e^{a^2\Lambda}$,
the nonexceptional part of $F$ has $W'\,d\lambda$ mass at
least $e^{-d}/4$. Thus the trial event with the inserted factors
$W'$ has mass at least $e^{-d}/8$. On this event the
sum of retained scores excluding the inserted pairs is at most
$E-1+H_1$. Indeed average the replicated scores over all choices
of one leaf and one future, cancelling the multiplicities since
each term uses at most one of each. All the previous conditions
survive by the same choices. The added pairs cost at most
$\binom a2(d+1)$ by \eqref{eq:weightscore}. Applying
\cref{lem:weightedtrial} gives \eqref{eq:insertcost}.
\end{proof}

\section{Promoting a new role}\label{sec:activate}

\subsection{Simultaneous responses and scores}\label{sec:promotion}
Use the old positions and first future $Y$ of \cref{sec:pressure}.
In this section roles always refer to the old positions. In applying
\cref{lem:profiles}, include also the role consisting of the $m$
futures and use the conclusions projected onto $Y$ and all old
positions as explained there. We use the test and mean screens of \cref{lem:face}, with one-future incident means as close to one as required. For any allowed change from $\nu_Y$ to a probability $\xi$ on the screen, the pair and triple upper tests hold in that law, with the sharp exponent decreased by at most $\log 2$. Each arm still has integral one by its degree in the old argument.

Take the actual roles of a centre block for the partition in \cref{lem:profiles}. Assume the inexpensive alternative at threshold $A_0$ does not occur. A fixed list of roles can have demands
$H_i(x,y,y')$ taking values 0 and 1, symmetric in the two future values. For some roles all tags are eligible and for others only specified tags are eligible. For a tag $j$ of role $i$ write $r=(i,j)$. It responds at a pair if
\begin{equation}\label{eq:response}
 p_r(y,y')=\int K_{rY}(x,y)K_{rY}(x,y')H_i(x,y,y')\,d\nu_r(x)\ \ge p_0 ,
 \qquad 0<p_0<1/2.
\end{equation}
The same statements apply to demands depending on the tag as well. A pair is active for this list if it belongs to a prescribed symmetric pair set and each role with a demand has an eligible responding tag.

\begin{proposition}[Promotion event]\label{prop:promote}
Fix $0<\delta_*<1/10$ and take $A=100\log(100t)$. There is a screen of $\nu_Y$-mass at least $1-\delta_*$ such that, if $\xi$ on this screen is an allowed change of future law and active pairs have $\xi^2$-probability at least $e^{-A}$, the following holds.

Choose a tag type in each role. Use $a_i$ copies of that type in role $i$, retaining just the factors and conditions meeting a role at most once. Here a type is a position index in the current block. Two distinct indices are separate types even if their data came from copies of the same tag. Write $z$ for these old positions, $\nu_O$ for their product reference, and $G,U$ for their products with no repeated-role interactions. There exist choices of types and a symmetric event $\mathcal E_0(z,x,y)$, of mass
\begin{equation}\label{eq:activation}
 \int\one_{\mathcal E_0}G(z)U(z,x)U(z,y)\,d\nu_O\,d\xi(x)d\xi(y)
           \ \ge e^{-A_3},\qquad A_3=A+\poly(t,1/p_0),
\end{equation}
on which the following hold.
\begin{enumerate}[label=(\roman*)]
\item Both future values satisfy the retained conditions with the old positions. Their pair is active, and every copied position of a role with a demand satisfies that demand on the pair.
\item The retained factor and template positivities and \eqref{eq:scorefloors} hold in both one-future systems. At either future the sum of scores \eqref{eq:scores} on the copied positions with weights $h_S$ is at most $E+H_3^*$, with
\begin{equation}\label{eq:H3}
 H_3^*=\poly(t,1/p_0,1/\delta_*)(1+A_0+\log(D+2)).
\end{equation}
\end{enumerate}
The required multiplier tolerances have reciprocal polynomial in $t,D,1/p_0,1/\delta_*$. The middle exponents can be polynomial in these quantities and $A$ and the sharp exponents also in $\Lambda$. The single exceptional displacement $R_Y$ is paid as in \cref{lem:face}. The same screen works for arbitrary choices of the pair set and demands after it is fixed.
\end{proposition}

\begin{proof}
Write
\[
 p=e^{-A},\quad
 \ell=\left\lceil(10/p_0)\log(100t^2/p)\right\rceil,\quad
 s=2+t+t^2\ell,\quad u=\frac{p}{10^5(s+1)^4}.
\]
In particular $1/u$ is polynomial in $t,1/p_0$. Take $\theta\le u\delta_*/100$ in \cref{lem:profiles}. In addition to the preceding screens, require that at the fixed future value the integral of the failure of the projected conclusions of \cref{lem:profiles} for $Y$ against the original product $GU\,d\nu_O$ be at most $u$. Markov's inequality gives room for this within the allowed loss. This screen is chosen before the demands.

Use two independent future positions $x,y$ with law $\xi$. Keep the original old positions as anchors. For \emph{each} tag $r$ of role $i$, add $a_i$ batches of $\ell$ extra copies of $r$, all with independent base arguments. Use every original factor by type on the enlarged system, omitting all scopes with two occurrences of one type, in particular those with both futures. There are at most $s$ positions. Every nonunit factor has the original tests and means since it uses at most one changed position. No triple mean is required for an omitted factor.
Thus \cref{th:product} gives
total mass at least $1-u$. Use upper deletion onto any set of positions with total multiplier at most $1+u$ and additive error at most $u$. We will strengthen the additive error for the last deletion.

For each tag $r$ of a role with a demand put
\[
 P_r(z,x,y)=K_{rY}(z,x)K_{rY}(z,y),\qquad q_r(x,y)=\int P_r(z,x,y)\,d\nu_r(z).
\]
Discard active pairs with any $q_r>1+p_0/2$. This costs at most $p/100$ in $\xi^2$ by graph deletion against the individual upper tails, taking multiplier at most $1+p_0/4$ and error at most $pp_0/(400t)$. By upper deletion onto $x,y$ against the complement of the remaining active set, its mass in the enlarged system is at least $.99p-3u$.

For each batch belonging to a tag $r$ in a role $i$ with a demand, consider failure of every copy to satisfy $H_i$ on a pair in this set where $r$ responds. Upper-delete onto the batch and $x,y$, keeping this event as a mask. Only the arms from the batch to the two futures remain. Integrating the batch therefore gives
\[
 \left(\int P_r(1-H_i)\,d\nu_r\right)^\ell
          =(q_r-p_r)^\ell\le(1-p_0/2)^\ell\le(p/(100t^2))^5 .
\]
Including deletion costs and summing over at most $t^2$ batches gives lost mass below $p/50$.

For either future, and every configuration obtained by replacing at most three anchors by extra copies of their respective types, require the projected conclusions of \cref{lem:profiles} for $Y$. Each such test fails on mass at most $(1+u)u+u$. Indeed upper-delete onto that future and the positions of the configuration, then use the screen. There are at most $2(1+s)^3$ tests. Hence the remaining simultaneous event has mass at least $p/2$.

At any of these points choose an eligible responding tag $j_i$ for each demanded role and one successful copy from each of its $a_i$ batches. On other roles choose any tag and one copy from each of its batches. There are at most $N_1=((t+1)\ell)^t$ choices. Fix a choice working on mass at least $p/(2N_1)$.

For each role consider any one of its $a_i$ selected copies. At either future consider the replicated score at the chosen tag $j_i$ with multiplicity $a_i$ in each role, using binary choices of the anchor or that extra copy in each role. All retained terms are finite, with all their support tests satisfied, since each term involves at most three roles and its arguments occur in one of the tested configurations. The score is a sum of functions of at most three binary choices. At choices of weight at most three it differs from $E-A_0$ by at most $H_1$ in \eqref{eq:replicated}. Expanding in successive differences from the all-anchor choice, its value at the extra copies differs by at most $(1+2t)^3 H_1$. Indeed the terms of order $j$ are bounded by $2^j H_1$ and orders above three vanish.

Keep just the $a_i$ selected copies of $j_i$ in each role. Average the last bound over independent uniform choices of one of the selected copies per role. The multiplicities cancel the averaging denominators term by term. This gives \eqref{eq:H3} for the ordinary weighted score on these kept positions with repeated-role interactions omitted. The support and positivity statements hold termwise, and every required demand holds by the batch choices.

Upper-delete onto just these positions and $x,y$ against the event of the stated conclusions. The resulting system has exactly the desired factors, since the surviving tags of each role copy a single original position. With additive error at most $p/(100N_1)$ the resulting mass is at least $p/(5N_1)$. This proves \eqref{eq:activation}, since $\log(5N_1)$ is polynomial in $t,1/p_0$. The last loss enters only the additive exponents via its logarithm. The event is symmetric since both one-future tests are imposed and the pair conditions are symmetric.
\end{proof}

\subsection{Pair conditions saved at birth}\label{sec:birth}
Continue with \cref{prop:promote} and use $z$ for the old positions \emph{after} copying. Keep the data of this event. For fixed $x,y$ let $Z_1(x,y)$ be the integral over $z$ in \eqref{eq:activation}. Delete the pairs where $Z_1(x,y)<\delta_b=e^{-A_3}/10$, losing at most $\delta_b$. Denote by $\mathcal E_b$ the resulting symmetric event on positive factors and by $\mathcal D_b$ the surviving set of pairs in the support of $\xi^2$. Thus
\begin{equation}\label{eq:birthcondition}
 \int \one_{\mathcal E_b}G(z)U(z,x)U(z,y)\,d\nu_O=Z_1(x,y)
             \ge\delta_b\qquad ((x,y)\in\mathcal D_b),
\end{equation}
and the total integral with $\xi^2$ is at least $e^{-A_3}/2$.

Let $2\le b\le m-2$, $m'=m-b$. Add a new role of $b$ tags with prior $\xi$ on each and use $\xi$ for each continuing future. With $b$ independent copies $x_j$ and $m'$ independent copies $y_k$, require
$\mathcal E_b(z,x_j,y_k)$ for every $j,k$. Its mass in the expanded product is at least
\[
 \exp(-(t+1)^2(A_3+5)).
\]
Duplicate first $x$ and then $y$ by the Jensen argument of \cref{lem:profiles}. The products with the duplicated position removed have mass at most 2 by upper deletion, using the shifted law. To evaluate the expanded score before changing the multiplicity, average the single-future scores over the $m$ values $x_j,y_k$, each time giving mixed terms weight $m$. Every original old term is then counted once, and every mixed term once for each occurrence. The resulting bound is $E+H_3^*$. By \cref{lem:weightedtrial} there is a trial of energy at most
\begin{equation}\label{eq:promotecost}
 E+H_3^*+(t+1)^2(A_3+5)+10(t+1)^3 .
\end{equation}
Use $\alpha_0$ at every position of the trial, increasing the original future coefficient $\alpha_1$ to $\alpha_0$ on the newly old tags and also on the continuing future. The price and score estimates in \cref{lem:weightedtrial} permit this increase. We assume $\alpha_Y R_Y\le1$. Every new pair $x_j,y$ has the hard support $\mathcal D_b$ and can start with log price allowance zero. For the eventual hard conditions it suffices to keep the original retained requirements, the demands and the pair support, as specified in \cref{sec:assembly}. We need not require the optimizer subsequently to retain all the score inequalities.

\section{Reversing a newly created pair}\label{sec:arrival}

Use the data of \cref{sec:birth}, with $m=b+m'$. At the first passage to a new site, $x$ is the sender's current future and $y$ a particular old tag. Thus $x$ is to be made old and $y$ the future at the receiving site. Symmetry permits this use of the pair. Write $Q^{\rm s}$ for the projection of the sender's unpenalized minimizer onto the old positions and the selected future, $L_{xy}$ for its current mixed log allowance and $\mathcal S$ for its current pair screen of $Q^{\rm s}_{xy}$ probability at least $9/10$. We assume that $Q^{\rm s}_{xy}$ is supported on $\mathcal D_b$.

The rule for choosing the next operation in \cref{sec:assembly} will keep \emph{both} current marginals $\lambda=Q^{\rm s}_x$, $\sigma=Q^{\rm s}_y$ within the allowed change of law at the original future of \cref{prop:promote}, on its screen. At that original optimizer the old coefficients were $\alpha_0$ and the future coefficient was $\alpha_1$. Let $\alpha_{\rm pre}$ bound the sender's coefficients and assume
\begin{equation}\label{eq:alphaarrival}
 2t^2(\alpha_{\rm pre}+\eta)\le\alpha_0 .
\end{equation}

\begin{proposition}[First arrival]\label{prop:arrival}
There is a trial on old positions $(z,x_1,\ldots,x_b)$ and $m'$ future positions $y_1,\ldots,y_{m'}$, satisfying $\mathcal E_b(z,x_j,y_k)$ and $\mathcal S(x_j,y_k)$ for all $j,k$. It has priors $\nu_O$ on $z$, $\lambda$ on each $x_j$ and $\sigma$ on each $y_k$, coefficients $\alpha_0$ throughout, and energy at most
\begin{equation}\label{eq:firstcost}
 E+H_3^*+\poly(t)(1+A_3).
\end{equation}
Use the original mixed allowances on the tags in $z$ and $L_{xy}+C_1$ at each $x_j$, with $C_1=\poly(t,D,1/\beta)$ as in \cref{lem:discount} at failure cost $1/20$. The old cap stays $B_{\rm o}$. The required upper tests are those of \cref{lem:weightedtrial} and upper deletion on at most $t$ positions.
\end{proposition}

\begin{proof}
With $K^0=Q^{\rm s}_{xy}/(\lambda\sigma)$, use the pair weight
\[
 C=K^0\one_{\mathcal S}\one_{\{K^0\le e^{L_{xy}+C_1}\}} .
\]
It has integral at least $4/5$ under $\lambda\sigma$, by \cref{lem:discount}. The raw rectangle powers in \eqref{eq:mixedmask} give \eqref{eq:powers} for $Q^{\rm s}_{xy}$ with deficits at most $(\alpha_{\rm pre}+\eta)/\beta$ and arbitrarily small inverse polynomial multiplier excess, using \eqref{eq:recthyp} at ordinary precision. Thus $C$ satisfies the graph upper test. Also $C/2$ satisfies \eqref{eq:pricenorm} at the target priors and coefficients, by the layer estimate after \cref{lem:graph} and \eqref{eq:alphaarrival}, since $\alpha_0/(t\beta)\ge\alpha_0/(t^2\beta)$.

By \eqref{eq:birthcondition},
\[
 \int G(z)U(z,x)U(z,y) C(x,y)\one_{\mathcal E_b}(z,x,y)
       \,d\nu_O(z)d\lambda(x)d\sigma(y)\ge (4/5)\delta_b .
\]
Duplicate $x$ into $b$ independent positions in the base and then $y$ into $m'$ positions. Keep $G$ once and $U$ at each position, and require the event with factor $C$ on every cross pair. Jensen's inequality gives mass at least
\[
 ((4/5)\delta_b)^{bm'}2^{1-bm'} .
\]
Indeed, the masses of the systems omitting first $x$ and then $y$ are
\[
 \int G(z)U(z,y)\,d\nu_O d\sigma,\qquad
 \int G(z)\Big(\int U(z,x)\,d\lambda(x)\Big)^b d\nu_O ,
\]
both at most 2 by upper deletion. Each original factor uses at most one changed position.

Apply \cref{lem:weightedtrial} with the additional arm factor $C$ and template $C/2$ on each new arm. Explicitly, use $C$ in the product for the divergence and in the full graph predictor, with its log cap paid in the sharp errors and shifts. The proof uses only graph upper tests. The net extra term per occurrence is $\beta\log C-\beta\log(C/2)=\beta\log 2$ on the trial, since the template is already at the target priors. The other scores sum to at most $E+H_3^*$ by averaging the one-future bounds over the $m$ positions as at birth. This gives \eqref{eq:firstcost}.
\end{proof}

\section{Testing the proposed split}\label{sec:block}

We return to the setting of \cref{lem:split}. We give the tests used to decide whether to accept a proposed split of the input classes. They use the \emph{post} optimizers from \cref{cor:proximity}. The original assumptions on the positions are as described in \cref{sec:intro}. We use only the first future at each post optimizer, as in
\cref{cor:proximity}. Write $X$ for this future at the centre $v$. For a tag $i$ of role $I$ in class $E$ write $z_i$ for the variable in that position, and take
\[
 H_i(z_i,x,x')=\one_{\{z_i,x,x'\text{ distinct and their triple is blue}\}} .
\]
Use \eqref{eq:response} with this demand and the constants $p_0,b$ in \eqref{eq:smallconstants}.
The bound $t$ of \cref{lem:split} covers the numbers of positions, roles, classes and lists below, as checked in \cref{sec:assembly}. In particular $t\ge10$.
An eligible tag of a certified role is any of its tags, and an uncertified role has one designated eligible tag. For a split it is enough to use pairs on the centre screen. If the functions are needed outside the support of the centre's smoothed future law $\nu_X^v$, define the responses there by $p_i=0$. In a class $E$ a pair of distinct values in $E$ is active if \emph{every} role of $E$ has an eligible tag responding at this pair. This is automatic when there are no roles of $E$. Otherwise, a pair of $E$ that is not active is assigned to some role of $E$ at which no eligible tag responds, using a fixed tie rule. Only these pairs are assigned. They constitute the child classes. In what follows a pair is called inactive at a role if it belongs to this role's child class. In particular $p_i<p_0$ there for every eligible tag.

\subsection{Certified roles and extension weights}\label{sec:extweights}

Use \cref{lem:profiles} with the actual old roles and the future
role at the centre. Assume no inexpensive comparison exists. We
take
\[
 \delta_*=(1000t)^{-6},\qquad
 \theta\le b^3/100,\qquad Z_+=Z+100\log(1000t)+4 ,
\]
where $Z$ is given by \eqref{eq:localZ}. Take the post
coefficients $\alpha_0$ on old positions and $\alpha_1\le\alpha_0$
on $X$, with $\alpha_1 R_X\le1$. As in \cref{sec:weights}
we use parameters common to the splits. In particular require
\begin{equation}\label{eq:packetloss}
 g B_{\rm o}\ge Z_+,\qquad g(L+C_1)\le1 ,
\end{equation}
where $C_1$ is from \eqref{eq:inputcaps} at $\tau_*=b^3/10$.

\begin{lemma}[Extension]\label{lem:extend}
At a certified role $I$ there is a screen of $\nu_X$-mass at least
$1-\delta_*$ such that part (iv) of \cref{lem:split} holds for
all $\lambda_s\le e^{R_X}\nu_X$ on the screen, with
$\rho_i=\nu_i$ for $i\in I$, provided
\begin{equation}\label{eq:packetpay}
 B_{\rm ext}(d)\ge 2n^3 Z_++\log 2 .
\end{equation}
Besides the preceding profile and weight requirements and those
of \cref{lem:face}, the multiplier tolerances have reciprocal
polynomial in $t,D$, the middle exponent can be polynomial in
$t,D$, and the sharp exponents can also use $\Lambda,H_*$.
\end{lemma}

\begin{proof}
For every pair within $I$ and from $I$ to a leaf of type $X$ take
\[
 w_e=K_e\,\one_{\{K_e\le\exp(Z_+/g)\}} .
\]
These weights belong to the families at $Z_+$, using the leaf
laws $\lambda_s$ and the laws $\nu_i$ within $I$. Indeed the
cap and charge follow from \eqref{eq:packetloss}. The rectangle
power estimate following \eqref{eq:mixedmask} has deficits at
most $(\alpha_0+\eta)/\beta\le d_{\rm w}$, taking $\eta\le\alpha_1$.
Changing the leaf law costs at most
$\exp((\alpha_1+\eta)R_X/\beta)$ in the multiplier. To see this,
layer the restricted density $\one_B\lambda_s/\nu_X$ and apply
concavity on an interval of length $e^{R_X}$ as in
\eqref{eq:powershift}. Including the original multiplier the
result is at most
\[
 \exp\big((u_0+2\eta)/\kappa+(\alpha_1+\eta)R_X/\beta\big)
 \le1+\rho_{\rm w}
\]
by \eqref{eq:recthyp} at $\rho\le\rho_{\rm w}/10$. Restricting
$K_e$ preserves this bound.

The restriction on an internal pair costs at most $2b^3$ in
$\widetilde Q_e$. In fact $d_e\le Z$ off mass $b^3$ there by
\cref{lem:profiles} and projection agreement, since the pair
uses two tags of $I$. On positive entries with positive template,
\[
 g\log K_e=d_e+(\beta-g)\log(M_e^\dagger/K_e).
\]
Use \eqref{eq:scoretail} for the ratio, excluding zero templates
already in the profile test. On an arm the cost is at most $b^3$
in $\widetilde Q_e$ by \eqref{eq:inputcaps}, \eqref{eq:packetloss}
and the smoothing loss. We also impose $F_f\le e^Z$ on every
triple inside $I$ and on every triple with two tags of $I$ and
$X$. Again each failure costs at most $b^3$ in $\Gamma_f F_f$
by \cref{lem:profiles} and projection agreement.

Apply \cref{lem:attach} with tuple $z$ on $I$ and $a$ leaves
of type $X$. In $h(z)$ require a red $E$-clique and all the
internal pair and triple restrictions just given. In $c(z,x)$
require that $x$ is distinct from and joined in $E$ to all the
tags, that it gives a red triple with every two of them and that
all the indicated restrictions involving it hold. These clique
and admission requirements hold in $Q$ by certification, each
on a single pair or triple.

For the two mean conditions of \cref{lem:attach}, use
\cref{th:product} and the projection estimates of
\cref{sec:pressure} on $I$ and $I\cup\{X\}$ at the original
bases, with all errors smaller than $b^3/10$.
The total mass in the first product after imposing $h$ differs
from 1 by at most $10t^3 b^3$. The projection onto $X$ of
the second product after imposing $h,c$ differs from $\nu_X$
in $L^1$ by at most $10t^3 b^3$. These bounds follow by adding
the preceding costs over the pairs and triples and using the
same projections for the hard conditions. Insist that the latter
density against $\nu_X$ be at least $1-b$. This costs at most
$10t^3 b^2$ by Markov. Intersect with the screen of \cref{lem:face}
for the upper tests under changes of the law of $X$, losing at
most $\delta_*/2$ more. This gives the required screen.

Mark every $i\in I$ with its blue demand and use exponent $H_*$
in \cref{lem:attach}. For a red clique in this child class all
leaf pairs are inactive at the role. Thus off the stated
exception we have \eqref{eq:attach}. Every positive contribution
gives a red $E$-clique of size $2a$. The conditions $h,c$ give
all pairs and all triples having at least two tags. Each triple
with one tag and two leaves is red since it is distinct and
avoids the blue demand. All pair weights in the integral are
retained in full by the $w_e$. Removing the triple weights costs
at most $\exp(2n^3 Z)$, since at most $2n^3$ factors occur and
each has log cap $Z$ on this event. This proves (iv) with
\eqref{eq:packetpay}.
\end{proof}

\subsection{Uncertified roles and the shared pair}\label{sec:marker}

For an uncertified role, let the designated tag at the centre
$v$ have position $Y$. A receiver $w$ has future $Y$ and an
uncertified role of the same class and size with a tag $X$
corresponding to $v$. Write, for $l=v,w$,
\[
 P_l(dx,dy)=\nu_X^l(dx)R_l^x(dy),\qquad
 R_l^x(dy)=K_l(x,y)\nu_Y^l(dy)
\]
for the smoothed pair laws and their probability rows. Extend
rows at null points arbitrarily as probabilities. With $H$ the
indicator of a distinct blue triple, write
\[
 p_l(x,x')=\int K_l(x,y)K_l(x',y)H(y,x,x')\,d\nu_Y^l(y).
\]
At $v$ this is the response of the designated tag. At $w$ this
is the test used in \eqref{eq:certfail}.

\begin{proposition}\label{prop:marker}
Suppose \cref{prop:insert} at $w$ with the indicated role gives
its screen at $\delta_*=(1000t)^{-6}$. Put
$\tau_0=(1000t)^{-80}$ and suppose
$\norm{P_v-P_w}_1\le\delta_*\tau_0/100$. We can impose a
screen of loss at most $3\delta_*$ under $\nu_X^v$, including
the receiver's screen. For any $\xi_1,\ldots,\xi_a$ on it with
$\xi_j\le e^{R_X-1}\nu_X^v$ and any product $W'$ of weights
at $d$ on this list, one of the following holds.
\begin{enumerate}[label=(\roman*)]
\item There is an insertion trial at $w$ of the kind in
\cref{prop:insert}, copying $X$ and imposing a certificate for
its role.
\item For the child class $E'$ assigned to this role at $v$,
\begin{equation}\label{eq:sparse}
 \int\one_{\{x\ \mathrm{is\ a\ red}\ E'\text{-clique}\}}
         W'(x)\,d\Big(\bigotimes_{j=1}^a\xi_j\Big)(x)
       \le e^{-d}.
\end{equation}
\end{enumerate}
Use the precision of \cref{prop:insert} with $\alpha_XR_X\le1$
at the receiver, allowing sharp exponents polynomial in
$t,\Lambda,d$ in its shifted pair test.
\end{proposition}

\begin{proof}
Write $B=\{y:\nu_Y^v(y)>2\nu_Y^w(y)\}$. In addition to the
receiver's screen require on the support at $v$ that
\begin{equation}\label{eq:transportrows}
 \nu_X^v(x)\le2\nu_X^w(x),\qquad
 \norm{R_v^x-R_w^x}_1\le\tau_0,\qquad R_w^x(B)\le\tau_0.
\end{equation}
Write $r=\norm{P_v-P_w}_1$. The first requirement costs at most
$2r$. The mean of the second left hand side under $\nu_X^v$ is
at most $2r$ by the triangle inequality. The last quantity has
mean at most $r$ under $\nu_X^w$, since $\nu_Y^w(B)\le r$.
Every loss under $\nu_X^w$ increases by at most $r$ under
$\nu_X^v$. Markov gives the claimed bound. In particular all
$\xi_j$ as in the proposition satisfy
$\xi_j\le e^{R_X}\nu_X^w$ and are supported on the insertion
screen.

For retained $x$ write
\[
 T_x\,d\nu_Y^w=\one_{B^c}\min(R_v^x,R_w^x),\qquad
 L_x=K_w(x,\cdot)-T_x .
\]
Here the minimum is taken pointwise on atoms. Thus
$0\le L_x\le e^\Lambda$ and $\int L_x\,d\nu_Y^w\le2\tau_0$.
For $p_w(x,x')$ the term using $T_xT_{x'}$ is at most
$2p_v(x,x')$ since $\nu_Y^v\le2\nu_Y^w$ on $B^c$. The remaining
integrand is bounded by
\[
 L_x(y)K_w(x',y)+K_w(x,y)L_{x'}(y).
\]
For fixed $x$ and $x'$ drawn from any $\xi_k$, the first term
integrated in $y$ is at most $4\tau_0$, except on $\xi_k$-mass
at most $\exp(-d-a^2\Lambda-10-t)$. Indeed apply the shifted
pair test to $L_x/e^\Lambda$ and the indicator of the violating
set of $x'$. If its mass is $s$, the test with multiplier at most
$3/2$ gives $4\tau_0 s\le3\tau_0 s+2e^{\Lambda-H'}$ with ordinary
sharp exponent $H'$. This proves the bound by the indicated choice
of precision. Repeat in the opposite direction. By a union bound
under $\bigotimes_j\xi_j$ we have simultaneously
\[
 p_w(x_j,x_k)\le2p_v(x_j,x_k)+8\tau_0\quad(j<k)
\]
except on mass at most $\exp(-d-a^2\Lambda-5)$.

If \eqref{eq:sparse} fails, take as $F$ the red child cliques
satisfying these bounds. The loss with $W'$ is at most $e^{-d-5}$
by its cap, proving \eqref{eq:cert}. On $F$ inactivity at the
designated tag gives $p_v(x_j,x_k)<p_0$, so
\eqref{eq:certfail} holds. Apply \cref{prop:insert}. The new
tags form a red $E$-clique because $E'\sse E$. Each is distinct
from and joined in $E$ to every future by the copied conditions.
Avoidance of the forbidden events therefore means that each
future gives a red triple with every two of the new tags.
This is exactly the required certificate.
\end{proof}

\subsection{A split or a change}\label{sec:choice}

Suppose the post optimizers are available with the precision and pair agreement needed above, and the inexpensive comparisons in \cref{lem:profiles,prop:insert} are unavailable. Include all required screens at the centre, using \eqref{eq:transportrows} to include those from the receivers. We can take $\delta_*=(1000t)^{-6}$ as the loss parameter at each test, allowing the factor 3 in \cref{prop:marker}, and keep the total loss below $1/10$ under the centre's smoothed law $\nu_X^v$. The list includes the tests of \cref{prop:promote,lem:extend}. All these screens are fixed before we choose changed laws or any weights for the sparse tests.

Let $\mu$ be $\nu_X^v$ restricted to their intersection and normalized. Use this as the proposed law of \cref{lem:split}. Every admissible $\xi\le e^R\mu$ is then at most $e^{R+1}\nu_X^v$ and at most $e^{R+2}\nu_X^w$ for each consulted receiver $w$. We take $R_X\ge R+3$ in the required post tests, including the payment $\alpha_X R_X\le1$. For the proposed partition use the active pairs and the children defined at the start of this section. The child of a certified role is an extension child and that of an uncertified role is sparse. For the extension children use the laws and weights of \cref{sec:extweights}, which give \cref{lem:split}(iv) subject to \eqref{eq:packetpay}.

For active pairs and sparse children we can now either accept the proposed bounds or obtain a trial as follows.
\begin{itemize}
\item If the active pairs of any class have $\xi^{\otimes2}$-mass at least $e^{-A}$ for some admissible $\xi$, where $A=100\log(100t)$, use \cref{prop:promote,sec:birth} with that $\xi$ and the demands of this class. This gives a promotion trial.
\item If a sparse child fails \cref{lem:split}(iii) for any list of admissible laws and weights, apply \cref{prop:marker} to that list. This gives the insertion trial at the receiver.
\end{itemize}
Only one witness to one failure is ever needed to justify a change. If neither test gives a change, the conclusions hold with the same $\mu$, partition and extension laws for all admissible lists. There is no union bound over sampling laws or weights. This is an existence argument and does not require an algorithm for finding a witness.

\section{Constructing one split and proving termination}\label{sec:assembly}

We now give the construction for \cref{lem:split}. The input classes and size $a$ are fixed throughout this section. The arguments do not require any hypothesis on red cliques. We assume the precision and size bounds collected in \cref{sec:scales} below.

\subsection{Sizes and local conditions}
Recall that $t\ge(100nq)^{10}$ and take
\[
 m_{\rm init}=4+n^2 q.
\]
A local problem has a collection of roles. Each role belongs to a class $E$, has the $a$ tags specified for that class, and is either uncertified or certified. Every tag is an individual old position of a single block. For that block put
\[
 m=m_{\rm init}-\#\{\text{old positions}\}.
\]
In the following hard conditions, assertions about the future
must hold separately at each of the $m$ future positions. The
same condition applies to all of them.
\begin{enumerate}[label=(\roman*)]
\item For each $E$, picking one tag from each role of $E$, together with the future, gives distinct vertices, all pairs in $E$ and all triples blue.
\item The tags of a certified role form a red $E$-clique, with each pair of tags giving a red triple with the future.
\item A specified pair condition between each tag and the future is carried with that tag. These conditions will be the screens at parked vertices or the saved sets $\mathcal D_b$ at new edges, described below.
\end{enumerate}
Condition (i) is a conjunction of pair and triple requirements involving at most one tag per role. The existence of a supported probability implies that no class has more than $n-2$ roles, since there is no blue $n$-set. This bounds $m$ from below by 4, even allowing the construction of one further role in a class before using this observation. Only a promotion increases the number of roles. The number of children generated for each input class is at most the number of its roles, hence at most $n$. There is no condition requiring two tags of the same uncertified role to have distinct values.

To check the size bound $t$, there are at most $n q$ roles and $n^2 q$ tags in one block. A simultaneous transfer uses at most $1+n q$ blocks, each with total number of positions at most $1+m_{\rm init}$. These sizes and the number of individual role and class screens in \cref{sec:choice} are within the bound $t$. Repetitions used internally in estimates, including the batches in \cref{prop:promote}, use their own larger size bounds.

A usual state of a block has priors on the positions, a mixed log price allowance at each tag, and an \emph{unpenalized} minimizing law and templates (the pre state). Its coefficients are $\alpha_{\rm pre}$ on old positions and usually $\alpha_2$ on its future. In a newly made pre state with an unstarted neighbour (defined below), use $\alpha_{\rm mid}$ on the future, where $\alpha_1<\alpha_{\rm mid}<\alpha_{\rm pre}$. A parked site keeps the coefficient of its saved pre state until entered. The same pre and post parameters are used throughout the construction, apart from its varying positions, multiplicities, priors, conditions and individual mixed allowances. We will also use temporary states with the following coefficients.
\begin{itemize}
\item In a joint trial of \cref{prop:transfer}(c), with centre future $X$, use $\alpha_1$ at every centre future and at the tag $X$ in each
receiver, and $\alpha_0$ elsewhere. All future coefficients in one
block are always equal. The temporary post states are penalized optimizers at these coefficients as in \cref{cor:proximity}.
\item A comparison by copying tags takes the coefficients of the copied types, including the future at its post coefficient. At a promotion use $\alpha_0$ on both the new tags and the continuing future. In an insertion increase the coefficient to $\alpha_{\rm pkt}$ on each copy of $X$ that receives the certificate. These increases are allowed by \cref{lem:weightedtrial}. The change of prior to $\xi$ or to the respective $\xi_j$ is paid with the original coefficient $\alpha_1$ in that lemma, before the increase. For a first arrival use $\alpha_0$ at all positions.
\end{itemize}
Any trial or post state to be made permanent first gives an unpenalized minimum at most its stated energy with the indicated coefficients. We can weaken its support requirements to the stated hard conditions. We then use \cref{prop:transfer}(a) on this \emph{unpenalized} minimum to pass to the pre coefficients at cost at most $\epsilon_{\rm one}$ and minimize again. We may omit the transfer when the coefficients already have their pre values. Every committed state thus has the unpenalized estimates. We allow the increases of mixed price caps stated in each comparison. When a shared pair has two allowances we use their maximum as the starting allowance for its output, without altering the saved optimizer on the other side. Caps on old pairs remain $B_{\rm o}$ throughout the construction.

\subsection{The tree and its records}
The state uses a finite tree with one distinguished vertex, called the cursor. These tree vertices index problems on laws of the vertices of the colouring. We call the tree vertices sites to avoid confusing the two kinds of vertices. The tree always means an actual tree with separate copies of subtrees, even if all data on the copies are identical. At a pre state the future for a transfer or first arrival
means the position selected for that site in \cref{sec:transfer}.
At a post state it means the first future. Every site stores just
one branch and one mixed allowance per old tag, common to all the
futures. In a trial that copies a future type $m$ times we use
the copied prior separately at each position, leaving all old
branch data unchanged.

Start at one isolated site with input law $\pi$ from \cref{lem:split}. There are no roles initially. Use this prior at each future.
The minimum energy is zero, since the residual $R$ is nonnegative,
the fitted score $G_0$ vanishes at the product prior and there are
no allowed pairs.

Each tag at a site has its own incident tree edge to another site. The variable of the tag represents the selected future at that other site. Every edge has the same class and role size at its two ends. It connects one particular tag at each end. The other tags of either role, even those with identical data, use other edges. An exception in the description of the tags at one end of a newly created edge is made below. In particular all shared positions in a transfer are compared on the common vertex set of the colouring.

At the cursor we have a pre state. Each off-cursor site $w$ is in one of the following two states, with the edge towards the cursor called its entering edge.
\begin{itemize}
\item It is parked, with the pre state and selected future that it had when sending along its entering edge, and the screen of \cref{prop:transfer} on the sending tag, which belongs to an uncertified role. Its own previous condition (iii) on that tag need only hold for its stored optimizer. It is superseded when $w$ receives along that edge. The sending screen is contained in the support of the sender's optimizer on that pair, hence in that previous condition. As long as the edge survives, each reversal gives a screen contained in the preceding one.
\item It has yet to be entered at a new role. We call it unstarted. It has the record of \cref{sec:birth}, the selected old tag branches and just the one edge towards the cursor for the new role. The other tags of this new role have no positions or laws in use until first arrival.
\end{itemize}

At \emph{every} site, for each edge leading away from the cursor, condition (iii) on its near tag is the screen of the parked site at the far end, or the saved pair support $\mathcal D_b$ for that unstarted site. At an unstarted site the conditions on the tags predating the new role are those in its birth record. A saved pair support is a fixed set of ordered pairs with the indicated identification of arguments. It does not change with newly chosen laws. The screen of a parked site is likewise fixed until entered. The near side of a tree edge cannot change without crossing that edge. Copying a branch leaves the near side at the corresponding copy of the attaching site.

\subsection{Local actions}
Each action makes a new pre state at the site where it is made, except for the additional unstarted sites created on promotion. The cursor continues at the site of that new state. Until a comparison is committed, consultation of other blocks makes no change at any site. If several actions are available we choose just one, discarding all trial changes except those of the chosen block.

Here is the list of actions. The site in the middle column is where the new pre state is installed, with installation deferred on the unstarted copies at promotion. In particular a move to a receiver always spends one of that receiver's actions, even if the branch just crossed is immediately pruned. Clearing in the table refers to erasing certificates at the changed site.

\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xll@{}}
\toprule
\textbf{Reason for acting} & \textbf{Site} & \textbf{Effect on roles}\\
\midrule
Decrease in \cref{prop:transfer}(b) & Centre & None\\
First arrival, \cref{prop:arrival} & Unstarted site & Complete new role\\
Drop in \cref{cor:proximity} & Block with drop & None\\
Inexpensive comparison in \cref{lem:profiles} & Centre & Clear selected roles\\
Inexpensive comparison in \cref{prop:insert} & Receiver & Keep certificates\\
Insertion in \cref{prop:marker}(i) & Receiver & Certify incoming role\\
Promotion in \cref{sec:birth} & Centre and copies & Clear and add role\\
\bottomrule
\end{tabularx}
\end{center}

At the centre $v$, if there is any unstarted neighbour, choose one and apply \cref{prop:transfer}(b) just to its arm. Take the decrease if available. Otherwise cross to this unstarted neighbour immediately, as detailed below. Only when there is no unstarted neighbour may a centre undertake a joint transfer or promote a role. In particular the unstarted neighbours of any site, if present, descend from a single promotion. Such neighbours occur only on tags of an uncertified role. Indeed promotion creates an uncertified role and insertion replaces all the incoming role's branches by parked branches. Copying one type within a role carries its actual branch.

When there is no unstarted neighbour, choose a designated tag for every uncertified role of the centre $v$. Use \cref{prop:transfer}(b) on the centre pre state with these arms specified. The decrease alternative is an action at $v$. Otherwise every designated pair has a current sending screen with failure at most $u<1/100$. Use the actual screens of that proof, so that the total centre exclusion for the joint experiment is also as stated there.

For the crossing to an unstarted neighbour above, proceed as follows. Park $v$ with its current pre and sending screen. The current law at its pair is supported on $\mathcal D_b$ by condition (iii). Use \cref{prop:arrival} with the record at the entered site $w$ to start its full block. For the new role, keep the one edge back to $v$ and make $b-1$ further copies of its incident branch, taking that component after removing the edge $vw$. Thus every new tag at $w$ points to a separate copy of the \emph{current} parked sender and uses its current screen. This action is called the first arrival. The other old branches at $w$ are already present, unchanged from birth. Indeed before the first passage along the unique entering edge the cursor was always on the other side of it, also in any copies. By \cref{prop:arrival} the retained old conditions hold, the demands for the new role hold and every required sending screen holds. The verification for the added role is spelled out below under promotion. In this use of \cref{prop:arrival}, $x$ represents the future of $v$ and the single incoming tag at $w$, and $y$ represents the old tag at $v$ and the future at $w$. The old tuple $z$ comes from the unstarted site's own birth record. The trial gives a new pre state at $w$ by the procedure above. A first arrival never asks another unstarted site to act in order to complete that arrival. See \cref{fig:copies}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
 x=1cm,y=1cm, every node/.style={font=\small},
 site/.style={circle,draw=black!65,line width=.75pt,inner sep=1pt,minimum size=8.6mm,fill=white},
 active/.style={site,draw=deepteal,fill=deepteal,text=white},
 pending/.style={site,densely dashed,draw=black!60},
 branch/.style={->,draw=black!75,line width=.7pt,>=stealth},
 desc/.style={font=\footnotesize\sffamily,text=black!70}
]
\node[desc] at (-3.65,2.62) {After promotion};
\node[active] (v) at (-3.65,1.8) {$v$};
\node[pending] (w1) at (-5,-.05) {$w_1$};
\node[pending] (w2) at (-2.3,-.05) {$w_2$};
\draw[branch] (v) -- node[above left] {$\mathcal D_b$} (w1);
\draw[branch] (v) -- node[above right] {$\mathcal D_b$} (w2);
\node[desc] at (-3.65,-1) {Two separate branches};
\draw[black!18] (-.67,-2.06) -- (-.67,2.74);
\node[desc] at (2.65,2.62) {First arrival at $w_1$};
\node[active] (w) at (2.65,1.8) {$w_1$};
\node[site] (p1) at (1.16,-.05) {$v^{(1)}$};
\node[site] (p2) at (4.14,-.05) {$v^{(2)}$};
\node[pending] (q1) at (1.16,-1.65) {$w_2^{(1)}$};
\node[pending] (q2) at (4.14,-1.65) {$w_2^{(2)}$};
\draw[branch] (w) -- node[above left] {$\mathcal S_v$} (p1);
\draw[branch] (w) -- node[above right] {$\mathcal S_v$} (p2);
\draw[branch] (p1) -- node[left] {$\mathcal D_b$} (q1);
\draw[branch] (p2) -- node[right] {$\mathcal D_b$} (q2);
\end{tikzpicture}
\caption{First arrival with $b=2$ and no intervening role changes. Arrows point away from the cursor (filled circle). Dashed circles are unstarted sites. Edge labels are conditions on the near tag. Upon crossing to $w_1$, we use two copies of the current sender with its sending screen $\mathcal S_v$. Each has its own copy of the remaining branch to $w_2$. Older branches are omitted from the picture.}
\label{fig:copies}
\end{figure}

Suppose now no branch at the centre is unstarted, so each designated branch has a parked receiver $w_i$. Apply \cref{prop:transfer}(c) and \cref{cor:proximity}. The required stored screen holds on each pair by (iii). The bounds \eqref{eq:incoming} are checked in \cref{sec:scales}. If there is a drop by $\Delta'$ at one block, use just that block for an action. For an action at $v$ all receivers remain untouched. For an action at $w_i$ first cross the edge and park $v$ with its pre and sending screen. At $w_i$ replace its previous incoming pair condition with this screen, which holds at every future of the trial and is imposed at every future for the post optimizer. All other pair conditions are inherited at their own tags. This gives the pre state at $w_i$. In the absence of such a drop, the post energies have increased by at most $\Delta+t\Delta'$ individually above their original pre energies and we have the pair agreement estimate in \cref{cor:proximity}. This includes the case of zero neighbours by using the single centre with no penalties.

Next apply the comparison alternatives for the centre in \cref{lem:profiles} and for each receiver in \cref{prop:insert}. Use the former with the actual roles and threshold $A_0$ for nonempty selections, the latter at threshold 1 with just the incoming old role treated
as a nonsingleton among the old positions. In both cases include
the additional role of all futures, permitting replacement by copies
of any one future without changing any old branch. If an inexpensive comparison is available, use it as an action at its block, crossing and parking in the same manner for a receiver. In a centre comparison we clear certificates only in the selected old roles, at most three. The comparison retains all conditions on scopes using at most one position of each selected role, so it keeps the other certificates. For an empty selection the threshold is 1 and all certificates remain. A receiver comparison keeps all current certificates, since the incoming role is uncertified. For any old role whose tag types are replaced by copies of a single tag, replace all the branches of that role by separate copies of the incident branch of that tag, with their attaching edges. In particular a receiver action can remove the branch by which it was entered. Perform the crossing first so that the cursor is on the correct side. Every copied tag has the pair condition for the actual branch copied with it. The remaining conditions in (i) are the same on corresponding scopes of the copied types. Conditions in (ii) are needed only on the roles whose certificates are retained. Comparison trials enforce every necessary scope. Any additional factors in a trial impose no further requirements upon committing the new state.

If there is no such action we have the screens and comparisons for \cref{prop:promote,lem:extend,prop:marker}. For \cref{prop:marker}, the required closeness of the smoothed pair laws follows from \cref{cor:proximity}, paying at most $8\gamma$ for smoothing. Apply the tests of \cref{sec:choice} to the proposed split. We may stop with the split if both tests pass. Otherwise perform one of the following actions, using just one witnessing law for promotion or one witnessing list of laws and weights for insertion.

\subsection{Promotion and insertion}
An insertion alternative gives an action at the indicated receiver. Cross to it and park the centre as before. Make the receiving role certified using \cref{prop:insert} with \eqref{eq:cert} and \eqref{eq:certfail} obtained in \cref{prop:marker}. Replace its branches by copies of the branch back to the current parked sender. The priors $\xi_j$ on the copies need not coincide. All copies use the same sending screen, and each points to its own copy of the same parked block. The extra pair weights in the trial are used only to establish its energy bound. All the other roles and their certificates remain. The old tag conditions of these roles are unchanged. The new certificate holds as shown in \cref{prop:marker} and the trial meets (i) and (iii) as well. Convert it to a pre state and continue there.

It remains to describe the promotion action at the centre. If the active test for a class $E$ succeeds, use \cref{prop:promote} with the roles of $E$ as the roles with a demand. Choose the tag types of that proposition and use the event, record and trial in \cref{sec:birth}. Take $b=a$ for this class. Copy the old branches as specified by the choices of types and erase the certificates, including any in other classes at this site. Add the new uncertified role of $b$ tags. To check (i), the retained one-future conditions at either of the two future values give all pairs and triples with at most one of these values. The pair of future values belongs to $E$ by activity and every triple using that pair and a chosen tag of a role of $E$ is blue by its demand. At a given trial point these conclusions hold for \emph{every} copied tag in such roles. Thus the new transversal conditions hold when either one of the two values is made old. The one-future conditions in classes other than $E$ hold as well. The pair conditions to the old branches hold by the retained old tag requirements at both future values. In the continuing trial of \cref{sec:birth} every new tag paired with any continuing future is supported on $\mathcal D_b$. In the first-arrival trial they obey the then current screen of the sender by \cref{prop:arrival}. These observations check all required conditions in both constructions.

At the continuing site $v$ give the new mixed pairs initial log allowance zero in the promotion trial, then make this trial into a pre state using $\alpha_{\rm mid}$ on its future because it will have unstarted neighbours. Keep any increases of these allowances incurred in that conversion. Form $b$ additional copies of the site with the chosen old branches, omitting the new role edges from the branches being copied. Join the new sites just to $v$ by $b$ fresh edges, one for each new tag at $v$. Each additional site is unstarted, with the data from \cref{sec:birth} before the conversion to a continuing pre state. Its new role has just the one entering edge, and the same logical increment of the number of roles as at $v$. The saved data include the smoothed post laws $\nu_i$ and price allowances of the copied old types, the smoothed post future law, the event $\mathcal E_b$, and all the pair and score data required for first arrival. The unstarted side has no increased allowance of its own. On first crossing the sender's actual current allowance is used. All selected old branches used on different sites or at different tags are separate copies.

This also proves preservation of the tree description by induction. There is only one site initially. New edges are created between copies with the same input classes and role sizes. All other changes copy or prune incident branches with their records, change a block on the cursor side of all its outward edges, or cross a particular edge and install the new screen on that edge at the receiver if it survives. A crossing leaves the near sides of all other edges unchanged. In the joint analysis only the chosen receiver, if any, is changed. In particular other tags of the incoming role do not start referring to the new parked sender unless the branches are actually replaced. These facts verify the assertions about stored states.

\subsection{Local bounds for the number of actions}\label{sec:clocks}
The precision choices will give $0<\Delta,\Delta'<1/100$ with $\Delta+t\Delta'\le1/10$ and $\epsilon_{\rm one}\le\min(\Delta',\Delta_0)/10$. Write
\[
 \sigma_0=\min(\Delta',\Delta_0)/4.
\]
Follow the history at a site, continuing through a single copy whenever the site is copied. Count changes by the following rules. Use $E$ for the pre energy. Let $C_{\rm ins}$ bound the increase for an insertion, and $C_{\rm pr}$ the increase for a promotion, in both cases including post, transfer and pre conversion errors. For an unstarted copy count the promotion increase from its original pre energy to the result of first arrival. This is valid since \eqref{eq:firstcost} refers to the same energy at promotion as \eqref{eq:promotecost}, with the post error already included. There is at most one first arrival for a given birth on a given lineage, and no other local actions there between birth and first arrival. By \eqref{eq:insertcost}, \eqref{eq:H3}, \eqref{eq:promotecost}, \eqref{eq:firstcost}, using the choices solely in terms of $t$ for $p_0,\delta_*,\theta$, we can take
\begin{equation}\label{eq:clockcosts}
 C_{\rm ins}=\big(1+\tbinom a2\big)d+\poly(t)(1+\log(D+2)),\qquad
 C_{\rm pr}=\poly(t)(1+A+A_0+\log(D+2)).
\end{equation}
Choose $A_0\ge20(C_{\rm ins}+1)$, and $D$ so large that
\begin{equation}\label{eq:clockD}
 D\ge 100(t+1)^2(C_{\rm ins}+C_{\rm pr}+A_0+10).
\end{equation}
All other actions decrease $E$ by at least $\sigma_0$. Indeed this includes the unilateral decrease of \cref{prop:transfer}(b), the drop alternative in \cref{cor:proximity}, and the inexpensive receiver comparison. An inexpensive centre comparison on the empty selection is another such decrease. For a nonempty selection it decreases the energy by at least $A_0/2$, paying for clearing at most three certificates. The last comparison and a promotion are the only actions that can clear a certificate.

There are at most $t$ promotions along the local history, by the blue bound. Write $N_c$ for the number of inexpensive centre comparisons on nonempty selections. There are at most $t(t+1)+3N_c$ insertions, since each certifies a currently uncertified role, at most $t$ certificates are present at any time and at most $t$ are erased at a promotion. Thus if $N_c$ is as above and $N_d$ the number of other decreasing actions, then
\begin{equation}\label{eq:clockenergy}
 E\le t C_{\rm pr}+t(t+1) C_{\rm ins}-N_c A_0/4-N_d\sigma_0 .
\end{equation}
Indeed the part over and above $t(t+1) C_{\rm ins}$ is at most $3N_c C_{\rm ins}\le N_c A_0/4$. This counts only the local history, even if other sites have changed between these actions. When a site is parked its pre energy is unchanged. At a copy of a parked branch the history is copied without any extra operation there. The upper budget holds for every prefix. In particular by \eqref{eq:clockD} we have room to apply all bounds at $D$, including to the intermediate unpenalized minima and the post states when their energies are within $\Delta+t\Delta'$ above the pre energies. No estimate on a minimizer of high energy is needed to use a lower trial as comparison.

Since $E\ge-1$ by \cref{lem:discount}, the numbers of all paid actions on a local history, including first arrivals, are bounded by
\begin{equation}\label{eq:nlocal}
 N_{\rm loc}=100(t+1)^3(D+2)/\sigma_0
\end{equation}
rounded up. Explicitly, $N_c+N_d\le(1+t C_{\rm pr}+t(t+1)C_{\rm ins})/\sigma_0\le (D+1)/\sigma_0$ by \eqref{eq:clockD} and \eqref{eq:clockenergy}. Add at most $t(t+1)+3N_c$ insertions and at most $2t$ other actions for promotions and first arrivals. This count allows a birth on a history that currently ends at an unstarted site, even though the corresponding energy bound is needed only when it is entered. The bound also holds up to any point at which the available mixed allowances and prior shift bounds have been respected. In using it to verify these bounds, one can apply it through the last completed action and allow for one more action.

\subsection{Why copying cannot lead to an infinite process}\label{sec:termination}

Write $C=N_{\rm loc}$ for the bound on paid actions along the history of any one site. For a continuing or new site at promotion the action is charged on every one of those copies. Other branches copied at the operation inherit their histories unchanged. Each crossing is followed immediately by a paid action at the destination. Thus along the history of any one edge copied while retaining its endpoints, there can be at most $2C$ crossings. The endpoints here can be copies of earlier endpoints, but the charges already spent on their lineages are inherited. Even when the edge is removed at its last crossing we have the bound. We need a termination assertion because the total number of copies has not been estimated.

Consider the following game on finite rooted trees with nonnegative integer credits at vertices and budgets on edges. A move either crosses an edge, decreasing its budget strictly and moving the root, or spends at least one credit at the root and performs this operation. Replace the root by a tree of at most $b_*$ copies with the decreased credit, using fresh edges of budget at most $D_*$. Choose any of the copies as root. At each copy attach up to $b_*$ copies of each original incident branch, including its attaching edge with inherited budget. Other credits and budgets in the copies are inherited. As part of either move we allow further decreases of the labels, and pruning keeping the root component. We consider these labelled trees up to rooted isomorphism. Here $b_*,D_*$ are any fixed finite bounds. Taking the initial credit $C$ and $D_*=2C+1$, with $b_*$ large enough in terms of $t$, the above actions are covered. For a crossing immediately followed by an action use the two moves in order. An action that copies no branches uses just the single root and keeps its desired branches. A consultation does not change this tree unless an action is taken.

\begin{lemma}[Termination]\label{lem:termination}
Every play of this game from a finite tree terminates.
\end{lemma}
\begin{proof}
Call a rooted state finite in duration if it admits no infinite play. It then has a finite height, the maximum possible length of play, since there are finitely many choices for a move with the stated integer data. Otherwise one could repeatedly choose a successor of unbounded possible duration. Pruning or lowering labels cannot increase the height by direct simulation.

We claim that to any base state of finite duration we may attach any finite list of states of finite duration by edges of budget at most $d$ to their roots, keeping the base root, and the result has finite duration. The attaching edges may be at any base vertices. Induct on $d$, and within it on the pair (height of the base, number of attachments) in lexicographic order. With no attachments the result holds. A first move within the base projects, by erasing the attachments, to a legal move within that base. Even if it copied only attachments, the base root still spent credit. Entire copied base branches project to the corresponding base copies. The remaining attachments are again a finite list of states of finite duration with the same budget bound. The base height has decreased, so induction applies. This proves the case $d=0$ as well. The other possible first move crosses an attaching edge. The base side without this attachment, rooted at its endpoint, has finite duration by the induction on the number of attachments, since that endpoint was the root. The other side has finite duration by hypothesis. After the crossing, these states are joined by an edge of budget at most $d-1$ with the new root on the entered side. Use the induction on $d$. This proves the claim.

A singleton has finite duration by induction on its credit. At zero it has no moves. A paid move gives a finite tree of singletons of smaller credit, each finite in duration by induction. Join them using the attachment claim recursively along that finite tree. The same claim now handles every finite initial tree. This proves termination.
\end{proof}

No probability estimate uses a numerical bound on the global duration.

Consequently, once the precision and density requirements are verified, the construction gives a split. Indeed, under the assumption of no blue $n$-set the number of roles never exceeds its bound. If we could never stop with a split, then at every stage there would be at least one more action, producing an infinite play contrary to \cref{lem:termination}. Equivalently one can argue by induction on the finite height of the labelled tree. The uniform quantifier over admissible laws at a stopping point came from \cref{sec:choice}, since the existence of a single obstruction would permit an action.

\section{Choice of scales and proof of the splitting lemma}\label{sec:scales}

We complete the proof of \cref{lem:split}. The fixed inputs are a colouring with no blue $n$-set, $q,t$ and $d_*,H_*,R_*$. We need families of weights common to all lists of classes with any choice of $a$, all input laws $\pi$, and all $1\le d\le d_*,\ 1\le R\le R_*$. There are three kinds of quantities to control. The first kind includes log caps of pair weights and the bounds for actions at a site. The second includes the sharp exponents in the upper tests. The third includes log densities of the reference laws against earlier ones. We give the order of choices, including the dependence of every iteration on these quantities.

\subsection{Costs determining pair caps}
Put
\[
 S_0=100+t+A+d_*,\qquad A=100\log(100t).
\]
All the following quantities, and reciprocals when specified, may be taken polynomial in $S_0$ with fixed absolute powers, independently of $H_*,R_*,N$. In the first step we keep sharper estimates in terms of the actual $d$ of the split under consideration.
\begin{enumerate}[label=(\arabic*)]
\item Use the split and screen tolerances of \cref{sec:block,sec:choice}, including $p_0,b,\delta_*,\tau_0$ in \eqref{eq:smallconstants} and \cref{prop:marker}. The profile tolerance $\theta$ required in \cref{prop:insert,prop:promote,lem:extend} can be taken inverse polynomial in $t$ alone at these values. Choose the cost bounds and $A_0,D$ of \cref{eq:clockcosts,eq:clockD}. In detail, use an upper bound $(1+\binom a2)d+t^{C_1}(1+\log(D+2))$ for $C_{\rm ins}$ with $C_1$ a sufficiently large absolute constant. Take $A_0=20(C_{\rm ins}+1)$, and use $t^{C_2}(1+A+A_0+\log(D+2))$ for $C_{\rm pr}$. For a sufficiently large absolute $C_D$,
\begin{equation}\label{eq:Dlinear}
 D=t^{C_D}(1+d)
\end{equation}
meets \eqref{eq:clockD}. Indeed $\log(D+2)\le C_D\log t+2+d$ and the other factors multiplying $1+d$ and $\log(D+2)$ are fixed polynomials in $t$. Here we used that the previous energy always enters an increase estimate with coefficient one. The floor $J$ in \eqref{eq:scorefloors} and the quantities $A_3,H_3^*$ of \cref{prop:promote} are also bounded polynomially in $S_0$.
\item Set $D_F=4D+40$ for the actual $D$ in \eqref{eq:Dlinear}. From now on use the worst requirements for $1\le d\le d_*$ when choosing the common tolerances, coefficients and caps. Thus we can use $D_{\max}=t^{C_D}(1+d_*)$ as an upper bound for $D$ in the requirements. Choose a common triple multiplier and mean tolerance $\delta$ for \cref{lem:face} and middle exponent $B$ meeting the demands of \cref{sec:pressure,sec:activate,sec:arrival,sec:block}. They have reciprocal and size, respectively, polynomial in $S_0$. For \cref{lem:extend} this uses the fact that $H_*$ of \cref{lem:split} is needed only in a sharp error. For \cref{prop:promote} both the number of positions with repetitions and the reciprocal of the active probability threshold are polynomial in $t$. The final selection cost enters additive errors through its logarithm alone. For \cref{lem:profiles} we include the deletion precision at the stated inverse polynomial mass threshold. Include the lower requirement on $B$ in \eqref{eq:betareq}. In \cref{lem:attach} the unbounded choice of the exceptional exponent enters only the sharp exponents. Now choose $\beta$ sufficiently small to meet the other inequality of \eqref{eq:betareq} and the size conditions in these arguments. In particular the middle exponent never needs a term proportional to an absolute log price cap.
\item Choose the input post multiplier precision $\rho$ of \eqref{eq:recthyp} small enough for these uses, including $\rho\le\rho_{\rm w}/10$ for \cref{sec:extweights}. The required reciprocal is polynomial in $S_0,1/\beta$ by \cref{lem:calibrate,lem:discount,lem:face}. We need not specify any sharp exponents to do this. Take $\omega>0$ inverse polynomial and small enough that $u_0=20t^2\omega$ meets \eqref{eq:recthyp} at this precision with room for $t\eta$. Next choose $\Delta,\Delta'$ inverse polynomially small for \cref{cor:proximity} to make the required distances in \cref{prop:marker} at most half their thresholds before smoothing. Require also $\Delta+t\Delta'\le1/10$. Use $u=1/200$ in \cref{prop:transfer}. This determines a sufficient $\Delta_0$ with polynomial reciprocal, independently of $\epsilon_{\rm one}$. Take $\epsilon_{\rm one}\le\min(\Delta',\Delta_0)/10$ inverse polynomially. All additional multiplier demands for transfers now apply only to unpenalized minima, for which $u_0=0$. They have polynomial reciprocals also. This order avoids a requirement to take the proximal coefficient small in terms of the decrease that it must detect.
\item We now have a common bound $N_{\rm loc}$ from \eqref{eq:nlocal}, using $D_{\max}$ in that bound. Choose $C_{\rm step}$ to cover the \emph{total} additive increases of an individual mixed allowance during any one action, including intermediate states and consultations. This is polynomial in $S_0$ by \cref{prop:transfer,prop:arrival}. Indeed $C_1$ of \cref{prop:arrival} and $\mathcal R$ of \cref{prop:transfer} are already bounded, and the structural trials of \cref{lem:weightedtrial} keep the indicated mixed allowances. At a promotion any old pair created from a mixed one uses $B_{\rm o}$ instead. Each newly created tree edge starts at zero. Its inherited allowance can increase only at actions of its two endpoints, including first arrival, with the starting maximum convention of \cref{sec:assembly}. Copying an edge copies the actual allowance and the histories of the endpoints, including when that edge is selected as a replacement for another one. Thus at most $2N_{\rm loc}$ actions at the endpoints need to be counted. Uncommitted consultations make no change in this accounting. Therefore we can use
\[
 L=(2N_{\rm loc}+10)(C_{\rm step}+1).
\]
\item Choose $g,B_{\rm o}$ meeting \cref{eq:gchoice}, $g t^2(L+2)\le1$, $g<\beta/2$ and $B_{\rm o}\ge L+1$. Include \eqref{eq:packetloss} at the worst values of $Z_+$ and $C_1$ in \cref{sec:extweights}, both already bounded polynomially in $S_0$ by \eqref{eq:localZ} and \cref{lem:discount}. Use a uniform absolute log cap $\Lambda$ for \cref{sec:opt,sec:weights}, for example
\[
 \Lambda=20(D_{\max}+5+t^3(B_{\rm o}+L+1))/\beta .
\]
We may take $1/g$ and then $g B_{\rm o}$ to be sufficiently large fixed powers of $S_0$. All preceding cap requirements and the input conditions in \cref{prop:transfer,prop:arrival} concerning these prices are then satisfied.
\end{enumerate}
We have used the estimates of \cref{sec:clocks} and the bound on $L$ together. Formally they hold along every history by induction. The bounds through the last completed action leave room for the next comparison and its conversion by the margins in \eqref{eq:clockD} and in the choice of $L$. Thus the energy and allowance bounds continue to hold after that action. The shift bounds used below will be verified by the same prefix argument.

It follows that $\Lambda\le(100+t+d_*)^C$ for an absolute $C$. With $\theta$ inverse polynomial in $t$ alone, \eqref{eq:localZ} and \eqref{eq:Dlinear} give
\[
 Z_+\le 20\big(1+\tbinom a2\big)d+\poly(t)(1+\log(1+d)).
\]
For $w\ge1$ we have $w\log(1+d)\le d+w\log(1+w)$ by concavity. Thus \eqref{eq:packetpay} holds with $B_{\rm ext}(d)=n^Cd+t^C$ for a sufficiently large absolute $C$. Only the actual $D$ in this split entered $Z_+$, through its logarithm. This proves the two required bounds in \eqref{eq:Bext}.

\subsection{Precision and shifts}
For the common choices put
\[
 V=\big(100+t+d_*+H_*+\log(2+R_*)\big)^{C_5}
\]
with $C_5$ a sufficiently large absolute constant. This $V$ is local to the proof of the lemma. With the actual displacement $R$ of the split, use
\begin{equation}\label{eq:alphas}
 \frac1{\alpha_0}=V^{10},\qquad
 \frac1{\alpha_{\rm pre}}=V^{14},\qquad
 \frac1{\alpha_{\rm mid}}=V^{22},\qquad
 \frac1{\alpha_1}=R V^{30},\qquad
 \frac1{\alpha_2}=R V^{50}.
\end{equation}
Use exceptional log density allowances
\begin{equation}\label{eq:R}
 R_{\rm mid}=V^{18},\qquad
 R_{\rm post}=R V^{26},\qquad
 R_{\rm pre}=R V^{38}.
\end{equation}
In post states the specified position is $X$ of the joint experiment (future at the centre, old at a receiver). In pre states it is the selected future at each block. Use $R_{\rm mid}$ if this future has coefficient $\alpha_{\rm mid}$ and $R_{\rm pre}$ if it has coefficient $\alpha_2$. Intermediate unpenalized minima used only for changing coefficients need only ordinary precision.

Here is a verification that all the remaining accuracy costs apart from the explicitly displayed changes of law can be bounded by $V$. Include the sharp requirements for the exponents $H_*$ in \cref{lem:extend} and $d+a^2\Lambda+10+t$ used in \cref{prop:insert,prop:marker}. Use also $H_{\rm w}$ as defined in \cref{sec:weights}, polynomial in $t,\Lambda$. In addition to the costs bounded polynomially in $S_0+H_*$, the data for ordinary exponents in \cref{eq:calpars,eq:transferdata} and \cref{prop:arrival} include only
\begin{equation}\label{eq:logaux}
 \log(1/\alpha_2),\quad
 \log(2+R_{\rm pre}),\quad\log(2+R_{\rm post}).
\end{equation}
In particular the extra exponent $R_X$ in \eqref{eq:ku-shift} is used separately from the ordinary one. In \cref{prop:transfer} only the logarithm of the upper threshold for fields enters the sharp exponents. Take $\eta\le\alpha_2/V^2$ as well. The first-arrival trial uses ordinary exponent bounds for \cref{lem:weightedtrial} and a separate condition \eqref{eq:alphaarrival}. In the structural comparisons only \eqref{eq:recthyp} and its consequences for the special position, and $\alpha_X R_X\le1$, involve the full extra displacement.

Use the smallest required multiplier tolerance of each kind and the largest required ordinary exponents, including the screen demands in \cref{sec:choice}. In \cref{lem:calibrate} take the normalizer discount and smoothing at the joint requirements of these uses, with the choice order there. Bounds on $\log(1/\gamma)$ and $\log(1/\eta)$ are polynomial in $S_0+H_*$ and \eqref{eq:logaux}. These are a fixed number of polynomial compositions. We use the same accuracies at every site. The references passed are probability laws to which the uniform estimates are applied. In particular we may take $C_5$ large enough that the following are each bounded by $V$.
\begin{itemize}
\item All the bounds in the preceding subsection, including $N_{\rm loc}$, inverse multiplier tolerances, $1/\beta$, price log caps and the constants in \eqref{eq:packetloss}.
\item The ordinary exponents, the logs just discussed, and the polynomial factors such as $P$ in the log changes of priors or separations of coefficients, including the constants in \eqref{eq:density}.
\end{itemize}
Indeed the three terms of \eqref{eq:logaux} are at most $100\log V+\log(2+R_*)$. A high enough fixed power $V$ dominates every one of the specified polynomials even with this additional argument. Fixed constants and any fixed polynomial products of the listed ordinary bounds can be included by the same choice.

In \eqref{eq:recthyp} the largest coefficient on an ordinary position is $\alpha_{\rm pkt}=10t\alpha_0\le V^{-8}$, and at the exceptional position all three products $\alpha_1 R_{\rm post}$, $\alpha_{\rm mid} R_{\rm mid}$ and $\alpha_2 R_{\rm pre}$ are at most $V^{-4}$. Include $10^5 t/(\beta\rho)$ and $H$ in the bounds by $V$ at each required multiplier input $\rho$ and ordinary exponent $H$. On an ordinary position the product $(\alpha_v+\eta)(H+1)$ is at most $4V^{-7}$. The exceptional contribution is at most $2V^{-4}$. The required inequalities follow, including $\alpha_v\log(1/\gamma)\le\beta$, with the chosen $\omega$ in post states and zero penalty elsewhere. For \eqref{eq:alphaenter} all centre old positions and each neighbour's private old positions and future have coefficients at most $\alpha_{\rm pre}$. All these positions use $\alpha_0$ in the joint trial. The centre in a joint transfer has no unstarted neighbour, so its future has coefficient $\alpha_2$ before the change to $\alpha_1$. Indeed, after sending by first arrival it must receive an action and get a new pre state before acting as centre again. Since $\alpha_{\rm pre}/\alpha_0=V^{-4}$, $\alpha_2/\alpha_1=V^{-20}$ and $P,1/\beta,t\le V$, the required separation holds, as does \eqref{eq:alphaarrival}.

The parameters of \cref{sec:weights} are now all specified independently of the actual $d,R$ and of the list of classes and input law. In particular $\alpha_0=V^{-10}$ and $\alpha_{\rm pkt}=10t\alpha_0<\beta/2$ are common to all splits. Since $t,H_{\rm w},1/\rho_{\rm w},1/\beta\le V$ and $\alpha_0=V^{-10}$, the bound $d_{\rm w}\le \rho_{\rm w}/(1000H_{\rm w})$ holds. On passing from a local pair to a weight in these families the power bound is preserved even for the shift at the special position, as checked in \cref{sec:extweights}. In the other direction, when making an insertion with weights from these families, both new endpoints of each additional pair use $\alpha_{\rm pkt}$ in \cref{prop:insert}. Hence the same families work for both parts of the argument.

\subsection{Tracking the reference laws}
We spell out the log-density comparisons. An inequality with log cost $b$ between probabilities means domination by $e^b$ times the reference, including support. It adds along a sequence and is preserved by copying. All the costs below are upper bounds in this direction. At a minimum with $E\le D$, \eqref{eq:density} bounds the log cost of $Q_v$ and of $\nu_v$ against its prior by $V/\alpha_v$ with the choices above. The graph transfers bound individual new priors by the same type of cost against their specified input laws, using the \emph{target} coefficient. At a shared position \cref{prop:transfer}(c) uses the centre input on both sides. Structural changes use the indicated smoothed laws, or the changed law $\xi$ or $\xi_j$ at a copy in place of the smoothed law. None of the bounds multiply by the number of copies when following a single position. We use $V^2/\alpha$ as a bound for a fixed finite succession of the ordinary changes in an action at coefficients at least $\alpha$, reserving separately any stated special displacement.

The comparisons on a site's futures are understood simultaneously
for the prior, optimizer marginal and smoothed law of every one of
its $m$ futures. In a single-block transfer the common reference for the new
future priors is the smoothed law of the future selected by
\cref{sec:transfer}. A comparison may also replace
all futures by copies of a single type. In either case use the
maximum preceding cost for that site's futures. At a parked site
the baseline used by an outward tag at the neighbouring site is
always the one selected future law at parking. On a return,
the bound against that law applies to every new future prior by
\cref{prop:transfer}. No averaging over earlier sites is required.

At each proposed split in \cref{sec:choice} the law $\mu$ is the normalized restriction of the post centre's $\nu_X^v$ on a set of mass at least $9/10$. Thus any admissible $\xi$ has log cost at most $R+1$ against $\nu_X^v$, is on the required screen, and has cost at most $R+2$ against the corresponding post $\nu_X^w$ by \eqref{eq:transportrows}. This justifies the displacements by $\xi$ in the post structural comparisons and the choice of the leaves in \cref{lem:extend}.

For first arrival and transfer we check the following estimates. At an old tag each comparison against the stated reference holds for its prior, optimizer marginal and smoothed marginal, by \eqref{eq:density} and smoothing. Follow the lineage of the actual surviving tag through copies, including replacements. Other branches that are pruned incur no obligations.

\begin{enumerate}[label=(\roman*)]
\item At an outward tag with unstarted neighbour the baseline is the original post future law $\nu_Y$ of the promotion. The first prior is $\xi$ of log cost at most $R+1$ on its screen. The new old tags use $\alpha_0$ in the promotion trial and $\alpha_{\rm pre}$ in conversion to a pre state. Until this neighbour is entered the tag cannot be the incoming tag of a transfer. In particular a comparison at a receiver can replace the incoming tag by a copy of this tag. The latter then had coefficient $\alpha_0$ in the post state, even though the discarded incoming tag had coefficient $\alpha_1$. The copy uses the type, branch and reference of the surviving tag. Thus the cost of the old tag against $\nu_Y$ when sending is at most
\[
 R+1+(N_{\rm loc}+3)V^2/\alpha_{\rm pre} .
\]
\item At an outward tag with a parked neighbour the baseline is that neighbour's smoothed pre future law at parking. If parked by an ordinary transfer, its coefficient at parking is $\alpha_2$ because it had no unstarted neighbour. The new old prior towards that neighbour has cost at most $V/\alpha_1$ against the baseline by the joint transfer. If the incoming tag is copied by an insertion, each $\xi_j$ adds at most $R+2$ against the post old smoothed law. Later changes retaining that outward tag, or a copy, use old coefficients at least $\alpha_{\rm pre}$ until crossing that very edge. Indeed the tag is then private in a receiving block and ordinary old in a centre. It can also be retained at the birth of a different role, including subsequent first arrival, with its own smoothed law and coefficient $\alpha_0$. A comparison replacing the tag by another type replaces its branch and baseline as well. Including the initial conversion, we get a cost at most
\[
 R+2+(N_{\rm loc}+3)V^2/\alpha_1 < R_{\rm pre}-10 .
\]
If parked by a first arrival, the saved coefficient is $\alpha_{\rm mid}$, even when the crossing removed the last unstarted neighbour. Here the new old prior is exactly the sending marginal by \cref{prop:arrival}, hence bounded by twice the baseline. Its trial coefficient is $\alpha_0$. There is no insertion in this action. The same tracking of later changes gives cost at most
\[
 \log 2+(N_{\rm loc}+3)V^2/\alpha_{\rm pre}<R_{\rm mid}-10 .
\]
This verifies \eqref{eq:incoming} in both cases.
\item We now bound the \emph{future} of a site with an unstarted neighbour. All such neighbours there descend from the same promotion. From that promotion until the last such branch is lost, no central joint transfer occurs there. The only local changes are unilateral decreases and receiving actions after sending by first arrival. In particular a site with such a branch can be parked only by first arrival. It retains $\alpha_{\rm mid}$ while parked. Its future prior at promotion is $\xi$, with coefficient $\alpha_0$ already at the first trial before converting to $\alpha_{\rm mid}$. A unilateral decrease keeps $\alpha_{\rm mid}$. In each return the opposite tag costs at most $R_{\rm mid}$ against the site's own smoothed future at parking, by (ii). The future uses $\alpha_0$ in the joint trial at the receiver and in any subsequent comparison there, followed by $\alpha_{\rm mid}$ if an unstarted neighbour survives. Therefore, for a send to any unstarted neighbour, the cost of the current future against the post future law $\nu_Y$ of that promotion is at most
\[
 R+1+(N_{\rm loc}+3)(R_{\rm mid}+V^2/\alpha_{\rm mid}) < R_{\rm post}-10 .
\]
The same conclusion for the sending old tag holds by (i). Both laws are on the original screen, so \cref{prop:arrival} applies. This induction charges a return only to the entered site. Time spent in a parked state does not enter the estimate.
\end{enumerate}

We finish by bounding the cost of a site's future against the input law $\pi$. Follow the site's own history, beginning with this prior. Each action costs at most $V^2/\alpha_2$ for the ordinary changes, including consultations and conversion. In a promotion add $R+2$ for using $\xi$. At a receiver the future prior comes from the opposite tag. Pay (ii) against the site's own smoothed future at parking. For first arrival pay (i) instead, since the prior is the sending tag marginal and the site is a copy with the promoting site's history up to the birth. Thus, allowing for one extra action, every future prior, marginal, smoothed law or proposed $\mu$ has log cost against $\pi$ at most
\[
 (N_{\rm loc}+5)\big(2R_{\rm pre}+3V^2/\alpha_2\big).
\]
For old positions, including the extension laws $\rho_i$, add at most $2R_{\rm pre}+3V^2/\alpha_2$ by (i) or (ii), since the referenced site uses the same input law. A parked site's incoming tag keeps its bound at sending. Only a single local history enters a future comparison, regardless of how many actions took place elsewhere. As $N_{\rm loc}\le V$, $R_{\rm pre}=R V^{38}$ and $V^2/\alpha_2=R V^{52}$, we obtain the bound $R V^{60}$ in \cref{lem:split}(i), using \eqref{eq:Blaw} with $C\ge60C_5$.

These dominations preserve screens on individual positions. We impose hard pair supports on the actual laws since refreshing one argument can take a pair outside its screen. The bounds hold by simultaneous induction with \eqref{eq:clockenergy}, starting with no old positions. During a consultation use the preceding local counts with room for one more action. The incident edge and future bounds (i)--(iii) give the shift hypotheses before a transfer or first arrival. Any witness at the proposed split meets the displacement bounds separately for every law in its list. Each action adds the stated costs to the inherited histories, preserving the count and allowance bounds. Copying unchanged records preserves their comparisons.

All actions of \cref{sec:assembly} are therefore available. By \cref{lem:termination} we reach a split with no further action required. The construction of \cref{sec:choice} with \eqref{eq:packetpay} gives (ii)--(iv) of \cref{lem:split}. This completes the proof of the lemma, and hence of \cref{th:main} by \cref{sec:intro}. \hfill$\square$

\end{document}